\documentclass[a4paper,11pt,reqno]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage{xr,booktabs}
\usepackage[hidelinks,pdfdisplaydoctitle]{hyperref}
\hypersetup{pdftitle={Minimax state peaks in adaptive control},
 pdfauthor={Haibo Lu},pdfsubject={Adversarial adaptive control}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{construction}[theorem]{Construction}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\D}{\Delta}
\newcommand{\one}{\mathbf 1}

\newcommand{\Peak}{\Gamma}
\newcommand{\mx}[1]{\lVert #1\rVert_\infty}
\newcommand{\eu}[1]{\lVert #1\rVert_2}
\newcommand{\on}[1]{\lVert #1\rVert_1}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\spanof}{\operatorname{span}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\vseq}{\mathcal V}
\newcommand{\poly}{\mathcal P}

\DeclareMathOperator{\midpt}{mid}
\DeclareMathOperator{\rad}{rad}

\ifdefined\articleonly
  \newcommand{\apref}[1]{\ref{sup-#1}}
  \newcommand{\apeqref}[1]{\eqref{sup-#1}}
\else
  \newcommand{\apref}[1]{\ref{#1}}
  \newcommand{\apeqref}[1]{\eqref{#1}}
\fi
\ifdefined\proofsonly
  \makeatletter
  \@for\level:=-1,0,1,2,3\do{%
    \expandafter\let\csname r@tocindent\level\endcsname\@undefined}
  \makeatother
  \hypersetup{pdftitle={Supporting proofs for Minimax state peaks in adaptive control}}
  \title[Supporting proofs]{Supporting proofs for minimax state peaks in adaptive control}
\else
  \title{Minimax state peaks in adaptive control}
\fi
\author{Haibo Lu}
\address{Shanghai Institute of Technology}
\date{December 27, 2026}

\begin{document}
\begin{abstract}
We study fully actuated discrete-time linear systems from rest.
The unknown matrix is fixed, with entries bounded in modulus by
$\Delta$. Disturbances have maximum norm at most one. We minimize
the worst all-time peak of the state in maximum norm over deterministic
causal feedback laws based on state histories. In the plane we prove
that the value is $1+2\Delta+2\Delta^2$ for every $\Delta\ge0$.
Three transitions suffice for the lower bound. Our controller
attains it for all time using a bounded number of real variables.
The proof uses computer-assisted exact finite coverings. We characterize
the optimal first actions and determine when centering the coefficient
intervals is optimal. Centering each prediction interval gives the
exact peak $1+2\Delta+3\Delta^2$. In every fixed dimension $n$ this
rule matches the minimax growth order $\Delta^n$ as $\Delta\to\infty$.
A horizon depending only on $n$ determines the minimax leading
coefficient, a real algebraic number equal to eight in dimension
three.
\end{abstract}
\maketitle
\section{Introduction}

How much can a controller gain by allowing a larger prediction error
now in order to keep later states small? For a scalar system with
bounded disturbances and a fixed unknown coefficient, Ho
\cite[Definition~1 and Theorem~1]{Ho} proved that centering each
prediction interval is minimax for the peak state. In dimension
two we determine the value left open in \cite[\S9]{Ho}. The
excess peak from centering every prediction equals the square
of the uncertainty radius. In every fixed dimension we also
prove the predicted growth orders.

Consider
\begin{equation}\label{eq:model}
 x_0=0,\qquad x_{t+1}=Ax_t+u_t+w_t,\qquad
 |A_{ij}|\le\D,\qquad \mx{w_t}\le1 .
\end{equation}
All vectors are in $\R^n$, $n\ge1$, and $\D\ge0$. A single real
matrix $A$ governs the entire trajectory. The controller observes
the full state and chooses $u_t=K_t(x_0,\ldots,x_t)$ deterministically,
without a bound on its magnitude. We study
\begin{equation}\label{eq:value}
 \Peak_n(K,\D)=\sup_A\ \sup_{(w_t)_{t\ge0}}\ \sup_{t\ge0}\mx{x_t},
 \qquad \gamma_n(\D)=\inf_K\Peak_n(K,\D).
\end{equation}
Write $V_T=V_T(\D)$ for the minimax peak through $x_T$, inclusive,
with dimension understood. In this notation the scalar answer is
$\gamma_1(\D)=1+\D$, also immediate at $\D=0$.

\subsection{Prediction and control in the plane}
After each transition the controller knows $y_s=x_{s+1}-u_s$.
At time $t$ the possible values of row $i$ are exactly
\begin{equation}\label{eq:row}
 F_{i,t}=\{a\in[-\D,\D]^n: |a x_s-y_{s,i}|\le1\ \ (0\le s<t)\}.
\end{equation}
Write $Fv=\{a v:a\in F\}$, and let $\midpt I,\rad I$ denote the
midpoint and half-length of an interval. One can center a row's
predictions or its coefficients. These operations agree in the
scalar problem.

\begin{definition}\label{def:laws}
The \emph{functional midpoint} $K^{\rm f}$ and the
\emph{coefficient midpoint} $K^{\rm c}$ choose, respectively,
\begin{equation}\label{eq:two}
 u_{t,i}=-\midpt(F_{i,t}x_t),\qquad
 u_{t,i}=-\sum_{j=1}^n x_{t,j}\midpt(F_{i,t}e_j).
\end{equation}
\end{definition}

The first rule minimizes the worst magnitude of each component of
$x_{t+1}$. The second evaluates the center of the smallest coordinate
box containing each row set. Our main result compares both rules
with the unrestricted optimum.

\begin{theorem}\label{thm:plane}
For $n=2$ and every $\D\ge0$,
\begin{align}
 V_3=\gamma_2(\D)&=1+2\D+2\D^2\eqqcolon P(\D),\label{eq:small}\\
 \Peak_2(K^{\rm f},\D)&=1+2\D+3\D^2.\label{eq:bad}
\end{align}
The coefficient midpoint attains $P(\D)$ precisely for
$0\le\D\le D_\star$, where $D_\star\simeq1.233752$ is the
positive root of $2d^3-d^2-d-1=0$.

The optimal first actions for $V_3$ and $\gamma_2$ coincide.
At $\D=0$ only zero is optimal. For $\D>0$ they are
\begin{equation}\label{eq:initial}
 \beta e_i,\qquad i\in\{1,2\},\qquad
 |\beta|\le\min\{2\D,(1-2\D)_+/(3\D)\}.
\end{equation}

There exists an optimal all-time controller using at most ten
half-planes per row and a bounded number of additional real
scalars. For $D_\star<\D\le4/3$ there is an optimal policy
that uses the coefficient midpoint formula except for a correction
to one control component at most once along each trajectory.
The correction time depends on the observed history. All
subsequent row sets use the actions actually taken in \eqref{eq:row}.
\end{theorem}

A family of four-step histories explains the gap between
\eqref{eq:small} and \eqref{eq:bad}. An observation on an
arbitrarily small $x_1$ cuts one row square in half while
leaving a whole diagonal feasible. Centering at $x_2$ moves
$x_3$ in a direction on which the endpoints of that diagonal
disagree. The norm $\mx{x_4}$ approaches the value in
\eqref{eq:bad}. For the matching analytic upper bound we reflect predictions twice and
use a determinant estimate at the third centering action.
Thus $\Peak_2(K^{\rm f},\D)/P(\D)\to3/2$ as $\D\to\infty$.

To attain \eqref{eq:small} at small radii we track the loss of
width of each coefficient interval. For $D_\star<\D\le4/3$
a correction at state $z$ is possible only if $|z_i|\le1.4$
and $3\le|z_j|\le4$ for distinct $i,j$. This singles out
coordinate $i$. Two successive states and the coefficient radii
determine whether to correct it and in which direction.

At larger radii the observed states determine when to start
centering predictions. At state $V$ consider a row set $F$ and
a pair $p\pm d$ still feasible after the next observation.
The estimates use $|pV-\midpt(FV)|$. Keeping only the latest
observation can reduce this distance even if it widens $FV$.
At the switch we either use that observation in both rows or
choose separately in each row between it and the available
history. A restart in the unit square discards the earlier
observations. The finite checks on continuous parameter sets are in
Sections~\apref{sec:highboxes} and \apref{sec:lowboxes} for
the correction, \apref{sec:clipped} and \apref{sec:positive}
for a scalar action, and \apref{sec:interpolate} and
\apref{sec:integer} for the states following a switch.

\subsection{A fixed number of transitions in higher dimensions}
In \eqref{eq:polynomial} a finite game gives a lower bound on
the all-time value, and centering predictions from a short history
gives an upper bound. For $k\ge1$ put
\[
 H_k=\max_{M\in[-1,1]^{k\times k}}|\det M|,\qquad H_0=1 .
\]
A sign matrix attains the maximum by affinity in each entry. Set
$c(D)=1+\mathbf 1_{\{D\ge1\}}$ and
$\poly_n(D)=\sum_{k=0}^n\binom nk H_{k+1}H_k D^k$.

\begin{theorem}\label{thm:fixed}
For $n\ge2$ and $\D\ge0$,
\begin{equation}\label{eq:polynomial}
 1+n\D^n+c(\D)\D^{n-1}\le V_{n+1}\le \gamma_n(\D)
 \le \Peak_n(K^{\rm f},\D)\le\poly_n(\D).
\end{equation}
The upper bound $\poly_n(\D)$ holds also for functional centering
using only the last $n$ completed transitions.
For fixed $n$ the limit
\begin{equation}\label{eq:fixed}
 c_n^*=\lim_{\D\to\infty}\frac{\gamma_n(\D)}{\D^n}
      =\lim_{\D\to\infty}\frac{V_{n(n+1)+3}(\D)}{\D^n}
      \le \frac{H_{n+1}}2
\end{equation}
exists and is real algebraic. In particular
$c_2^*=2$, $c_3^*=8$ and $16\le c_4^*\le24$.
\end{theorem}

Thus both $\gamma_n(\D)$ and $\Peak_n(K^{\rm f},\D)$ have
order $\D^n$ as $\D\to\infty$ for fixed $n$, as conjectured in
\cite[\S9]{Ho}.
For \eqref{eq:polynomial} we bound
a product of determinants, one of states and one of row differences.
For the sharper upper bound in \eqref{eq:fixed} we first
predict by linear combinations of observations with coefficients
bounded according to their age. We switch to functional centering
when consecutive states span a sufficiently large volume after
normalization. For large $\D$ a state of maximum norm at least $\D^n$
can occur only one or two steps after the switch. In the first
case, taking the sum and difference of two rows in an augmented
determinant doubles its modulus and gives two feasible rows.
In the second, a bound uniform over all plants feasible at the
switch gives the coefficient $H_n\le H_{n+1}/2$.

To prove existence of the limit we compare values. For
$N=n(n+1)+3$ and all sufficiently large $\D$,
Theorem~\ref{thm:horizon} gives
\[
 1\le\gamma_n(\D)/V_N(\D)\le 1+4H_{n+1}H_n/\D .
\]
We construct the all-time policy from an optimal $N$-step policy
by switching early, restarting or scaling as needed. The finite
value is semialgebraic in $\D$, so the comparison transfers its
limiting coefficient to $\gamma_n$. For such large $\D$ we have
$\gamma_n=V_N$ if some optimal $N$-step policy satisfies
$\mx{u_0}\notin(1,1+4H_{n+1}H_n/\D)$.
Theorem~\ref{thm:joint} treats the case in which $n$ also varies.

\subsection{Related work}
Ho, Matni and Doyle \cite[preprint, Theorems~V.3--V.4]{HMD}
analyze passive-aggressive learning and control in the scalar
case. Ho and Doyle
\cite[extended version, (16a)--(16b) and Theorems~V.1--V.2]{HD} stabilize unknown
systems by combining past observations without an entrywise
prior. Ho \cite[\S9]{Ho} asks for the multivariate peak under
entrywise uncertainty and singles out the first rule in
\eqref{eq:two}. Equations~\eqref{eq:small} and \eqref{eq:bad}
separate its exact performance from the value of the game.

Chen and Hazan \cite[\S4.1 and Appendix~E, Theorem~27]{CH} use coordinate
excitations for identification and successive orthogonal directions
for a regret lower bound. Here every excitation enters the peak.
The lower constructions start at rest and must allow an arbitrary
first control.

Rantzer \cite{Rantzer} studies an $\ell_2$-gain
criterion for a finite model set. His single-input problem
\cite[Fig.~1 and Theorem~2]{Dual} has known $A$, an uncertain
input vector and a gain bound for an expected quadratic cost.
In his fully actuated problem \cite[(1)--(3)]{Fully}, the unknown
matrices satisfy $AA^{\mathsf T}=\alpha^2 I$ and $B=\pm I$.
The controller may randomize its actions and the criterion is
the expected sum of $\eu{x_t}^2-\gamma^2\eu{w_t}^2$.
In \eqref{eq:model} the input matrix is known to be $I$ and $A$
ranges over a real box. We minimize the worst peak over time
under pointwise disturbance bounds using deterministic feedback.
After each feasible history the possible matrices form the product
of the row polytopes in \eqref{eq:row}.

\noindent\textbf{Organization.}
Section~\ref{sec:plane} determines $V_3$ and restricts the first
action. Section~\ref{sec:reflect} proves \eqref{eq:bad} and gives
a determinant bound used after the controller changes its row sets.
Sections~\ref{sec:coef} and \ref{sec:continue} construct the
infinite-horizon continuation in \eqref{eq:small}.
Section~\ref{sec:minors} uses a common determinant expansion
for the upper bounds in \eqref{eq:polynomial} and \eqref{eq:joint}.
The lower bounds use successive row choices, Gaussian estimates
and groups of coordinates.
Section~\ref{sec:horizon} reduces the leading coefficient to a
finite game. Section~\ref{sec:leading} proves the upper bound in
\eqref{eq:fixed} and obtains the low-dimensional constants.
Appendices~\apref{sec:parity}--\apref{sec:accuracy} contain the
longer case analyses, the covering proofs and two quantitative
finite approximations.

\noindent\textbf{Conventions and notation.}
We write $D=\D$, $R_t=\max(1,\mx{x_t})$, $r_+=\max(r,0)$
and $\sgn(0)=1$. States are columns, $a x$ is the evaluation of
a row, $e_i$ is a coordinate vector and $\one$ has all entries
one. We identify a row with its vector of coefficients. Vector norms
$\|\cdot\|_p$ have their usual meanings.
Empty products and determinants equal one. Logarithms are natural.
Ties in choices over compact sets may be settled lexicographically.

\section{What can be forced in three transitions?}\label{sec:plane}

The main constraint on a lower bound is that all observations must
be possible for one matrix. Fix a controller. We may prescribe an
observation $y_t$ after seeing $u_t$ provided the updated sets
\eqref{eq:row} are nonempty. At the end of a finite history choose
one row from each final set and put $w_s=y_s-Ax_s$ for every step
of the history. These disturbances are admissible. Induction gives
the same states and hence the same controls for this single $A$.
Extending the disturbances by zeros gives a play in \eqref{eq:value}.
For an infinite history the same argument applies by nested
compactness. Signed permutations of state coordinates conjugate
the plant and act on disturbances and controls as on states.
We may therefore use them after observing an action, without any
symmetry assumption on the controller.

\subsection{The ambiguity of a pair of rows}
Two alternatives $m+d,m-d$ belong to $F_{i,t}$ exactly when
\begin{equation}\label{eq:pair}
 |m_j|+|d_j|\le D\quad(1\le j\le n),\qquad
 |y_{s,i}-m x_s|+|d x_s|\le1\quad(s<t).
\end{equation}
For any given $u_{t,i}$ these alternatives and the next disturbance
allow a peak of at least $1+|d x_t|$. Conversely the maximum of
$|d x_t|$ over pairs is $\rad(F_{i,t}x_t)$. Thus a bound on all
such pairs gives a bound on the next state under $K^{\rm f}$.

We first use the same family of pairs to find the planar value
through $x_3$ and the restrictions on actions that meet this value.

\begin{proposition}\label{prop:necessary}
In the plane,
\begin{equation}\label{eq:p3}
 V_3=P(D)\le\gamma_2(D).
\end{equation}
If a policy attains $V_3$ and $D>0$, then $u_0$ satisfies
\eqref{eq:initial}. With $u_0=0$, every corner
$x_1\in\{-1,1\}^2$ requires $u_1$ parallel to $x_1$. For
$x_1=\one$ and $y_1=\pm(1,-1-2D)^{\mathsf T}$ it also requires
$u_{2,1}=0$, with the corresponding conclusion in signed and
permuted coordinates.
\end{proposition}

\begin{proof}
At $D=0$ the zero policy attains one, and the first disturbance
can give $1+\mx{u_0}$. Take $D>0$.

\noindent\textbf{Lower bound and first actions.}
Choose the first disturbance with each entry of magnitude one
and aligned with $u_0$. In signed, ordered coordinates write
$x_1=(s,t)^{\mathsf T}$, $s\ge t\ge1$, and set $L=1+D(s+t)$.
Since $x_0=0$ left both row squares intact, $y_1$ can be
any point of $[-L,L]^2$. Thus $\mx{x_2}$ can reach at least $L$. Hence we can suppose
\begin{equation}\label{eq:firstbudget}
 s+t\le2+2D ,
\end{equation}
as otherwise $P(D)$ has already been exceeded on some history.

For $t/s\le\alpha\le1$ with $D(\alpha s-t)\le1$, put
$d=D(\alpha,-1)$. For either $\sigma=\pm1$ prescribe
\[
 y_1=\sigma(L-2D\alpha s,-L)^{\mathsf T}.
\]
For the second row take $-\sigma D(1,1)$ and noise $-\sigma$. The first row can be
$\sigma D(1-\alpha,0)\pm d$ since the absolute residual at its
center is $1-D(\alpha s-t)$. Choosing $\sigma$ to reinforce the
projection of the action yields
\begin{equation}\label{eq:family}
 |d x_2|=|d u_1|+D F(\alpha),\qquad
 F(\alpha)=(1+\alpha)L-2D\alpha^2s .
\end{equation}
Here $L-2D\alpha s\ge0$. By \eqref{eq:pair} it suffices to
find $F(\alpha)\ge2+2D$.

For $D\ge1/2$ use $\alpha=t/s$. We have
\begin{equation}\label{eq:strictfirst}
 F(t/s)=1+t/s+D(s+2t-t^2/s).
\end{equation}
This increases in $t\in[1,s]$. At $t=1$ its derivative in $s$
is $D+(D-1)/s^2$, positive for $s>1$. Thus the minimum is
$2+2D$, with equality only when $s=t=1$.

For $0<D<1/2$, \eqref{eq:firstbudget} gives $D(s-t)<1$,
so $\alpha=1$ is allowed. Now $F(1)=2+2Dt$. Equality requires
$t=1$, so $u_0$ is on an axis. If $s>1$, every $\alpha$ just
below one is admissible. To keep $F(\alpha)\le F(1)$ we need
$F'(1)=1+D-3Ds\ge0$. Together with \eqref{eq:firstbudget} this
gives \eqref{eq:initial} because $\mx{u_0}=s-1$.

Finally at $s=t=1$, \eqref{eq:family} with $\alpha=1$ requires
$(1,-1)u_1=0$. For either sign the two first rows then give
predictions $\pm(P(D)-1)$ at $x_2$, whence $u_{2,1}=0$.

\noindent\textbf{Matching three-step policy.}
Take $u_0=u_1=0$. The second state has norm at most $1+2D$.
For a pair in row $i$ after observing $x_2$, write $j$ for
the other coordinate and put
\[
 a=|d_i|,\quad b=|d_j|,\qquad s=|x_{1,i}|,\quad t=|x_{1,j}|.
\]
Here $s,t\le1$. By \eqref{eq:pair},
\[
 |x_{2,i}|\le1+D(s+t)-as-bt-|as-bt|
             =1+D(s+t)-2\max(as,bt).
\]
The corresponding bound for $|x_{2,j}|$ is $1+D(s+t)$. Hence
\begin{equation}\label{eq:third}
 |d x_2|\le a+b+D(a+b)(s+t)-2a\max(as,bt)\le2D+2D^2.
\end{equation}
To see the last inequality put $E=D(a+b)$. If $a\ge b$,
use $\max(as,bt)\ge as$ to bound the terms after $a+b$ by
$E+(E-2a^2)_+$. If $a\le b$, use $\max(as,bt)\ge bt$
to get $2E-2ab$ since $E\ge2ab$. Both bounds are at most
$2D^2$ by $E\le2D^2$ and $E-ab=D^2-(D-a)(D-b)$. Centering at $x_2$ proves
\eqref{eq:p3}.
\end{proof}

\subsection{Parity and the third state}
Equality in \eqref{eq:third} is possible at a corner $x_1$ with
half-difference $D\varepsilon$, where $\varepsilon$ is a sign
row perpendicular to $x_1$. Such a sign row exists in every even
dimension. In odd dimension one coefficient
can be reduced to control the projection on $x_1$. The resulting
optimization is a quadratic in that coefficient.

\begin{theorem}\label{thm:third}
For $n\ge2$ put $B=(n-1)D(1+nD)$ and
$p_*=\min\{D,1,(1+D)/4\}$. Then
\[
 V_3=1+B+
 \begin{cases}
 D,& n\ \text{even},\\
 p_*(1+D-2p_*),&n\ \text{odd}.
 \end{cases}
\]
The policy $u_0=u_1=0$ followed by $K^{\rm f}$ at $x_2$ attains
this value.
\end{theorem}

Proposition~\ref{prop:necessary} proves the planar case.
Appendix~\apref{sec:parity} proves the other cases, including
the lower bound for actions that preclude a corner.

\section{The exact cost of one-step prediction}\label{sec:reflect}

The first three actions of $K^{\rm f}$ from rest attain $V_3$.
For $D>0$ the fourth state can come arbitrarily close to the
larger peak in \eqref{eq:bad}. We construct such histories, then
bound every later state using three consecutive centering actions.
The same block estimate, in different row coordinates, will allow
us to return to functional centering in an optimal controller.

\subsection{A fourth-state lower bound}\label{sec:fourth}
Under $K^{\rm f}$ the first two actions vanish for every $D>0$.
For
$0<\epsilon<\min(1,1/(2D),1/(2D^2))$ choose
\[
 x_1=(\epsilon,\epsilon)^{\mathsf T},\qquad
 x_2=(1,1-2D\epsilon)^{\mathsf T}.
\]
Since $y_{1,1}=1$, the first row $a$ must satisfy
$0\le\epsilon(a_1+a_2)\le2$. Thus only the half-square with
nonnegative row sum remains. The second square is unchanged. At the three vertices of the first
set the extreme predictions give the interval
$[-2D^2\epsilon,2D-2D^2\epsilon]$. In particular its midpoint
tends to $D$ although the two coordinate intervals are still
$[-D,D]$. The observation
\[
 y_2=(-1+2D^2\epsilon,1+2D-2D^2\epsilon)^{\mathsf T}
\]
allows both first rows $\pm(D,-D)$ and the second row $(D,D)$.
After centering we have
\[
 x_3=(-1-D+4D^2\epsilon,1+2D-2D^2\epsilon)^{\mathsf T}.
\]
The first pair and the final disturbance give
\begin{equation}\label{eq:loss}
 \mx{x_4}\ge 1+2D+3D^2-6D^3\epsilon
\end{equation}
for a fixed plant by \eqref{eq:pair}. Letting $\epsilon\downarrow0$
gives the lower bound in \eqref{eq:bad}. At $\epsilon=0$ the
first square would remain intact. Thus the posterior $F_{1,2}$
need not vary continuously in Hausdorff distance with the feasible
history through $x_2$.

\subsection{Two reflections in prediction intervals}
Consider compact convex row sets containing the true rows. At each
time $j$ center their predictions as in \eqref{eq:two} and update by
\begin{equation}\label{eq:updates}
 A_{i,\cdot}\in F_{i,j+1}\subseteq
 \{a\in F_{i,j}:|a x_j-y_{j,i}|\le1\}.
\end{equation}
Here $F_{i,j}$ may begin with a selection of the data. We can reflect
any feasible evaluation about its midpoint and realize the result
by another row. The first reflection will bound the combination
$2(lX_1-kX_2)$ in \eqref{eq:tworows}, where $X_1,X_2$ are the
components of the first successor and $k,l$ are planar determinants.
To eliminate the two prediction midpoints, we augment each row
by the disturbance explaining the first observation. The determinants
then occur as the last components of the following cross products.
For planar rows write $[p,q]=p_1q_2-p_2q_1$.

\begin{lemma}\label{lem:reflection}
Let $P=(p,\alpha)$, $B=(d,r)$, $U=(u,\beta)$, $Q=(q,g)$
and $V=(v,h)$, with $r\ge0$ and $P\pm B,U,Q,V\in[-1,1]^3$.
Put
\begin{align*}
 (K,k)&=(P-U)\times B/2,\qquad (L,l)=(Q-V)\times B/2,\\
 T&=(L,l)\cdot U-(K,k)\cdot Q+l(\alpha-r\beta)-kg .
\end{align*}
Then $|T|+\on K+\on L\le6$.
\end{lemma}
\begin{proof}
Set $a=|d_1|$, $b=|d_2|$. We have $|p_i|\le1-|d_i|$ and
$|\alpha|\le1-r$. Expanding the cross products gives
\begin{align*}
 2T={}&r([p,q]-[u,v])+(g+h)[u,d]-2g[p,d]\\
      &+(2\alpha-r\beta)[q,d]-(\alpha+(1-r)\beta)[v,d],\\
 2\on K={}&\on{r(p-u)-(\alpha-\beta)d},\\
 2\on L={}&\on{r(q-v)-(g-h)d}.
\end{align*}
Substitute $\alpha=(1-r)\alpha_0$ with $|\alpha_0|\le1$.
The sum of the three absolute-value bounds is convex in $r$.
For $r=0$ use $|[p,d]|\le a+b-2ab$ and
$|g+h|+|g-h|\le2$ and the same inequality for $\alpha,\beta$.
We obtain
\[
 2(|T|+\on K+\on L)\le6(a+b)+2(a+b-2ab)\le12 .
\]

For $r=1$, $\alpha=0$. Put $A_i=p_i+\beta d_i$, so $|A_i|\le1$.
In $2T$ the terms for an ordered pair $i\ne j$ are, up to a common
sign,
\[
 A_i q_j-u_i v_j+d_j\big((g+h)u_i-2g p_i\big).
\]
Including the terms for indices $i$ of $2\on K$ and $j$ of $2\on L$
gives an upper bound of
\begin{align*}
 &|A_i q_j-u_i v_j|+|A_i-u_i|+|q_j-v_j|\\
 &\qquad+|d_j|\big(|g+h|+2|p_i|+|g-h|\big)
 \le 4+|d_j|(4-2|d_i|).
\end{align*}
For the first three terms separate convexity reduces the test to
the $16$ choices $(A_i,q_j,u_i,v_j)\in\{-1,1\}^4$.
If both differences are nonzero the two products agree.
Otherwise the sum is at most four as well. Summing over the two
orders gives $8+4(a+b)-4ab\le12$.
\end{proof}

We apply Lemma~\ref{lem:reflection} in coordinates obtained from
a parallelogram enclosing each row set. A previous observation on
a large state allows us to use a parallelogram of smaller area.

\begin{proposition}\label{prop:reflect}
In the plane let $D>0$ and use \eqref{eq:updates} for three
centering actions starting at $t$. Suppose each coordinate
projection of $F_{i,t}$ has length at most $2D$ and
$F_{i,t}\subseteq c_i+[-1,1]^2 M$ for a common invertible $M$.
Then
\begin{equation}\label{eq:reflected}
 \mx{x_{t+3}}\le1+3|\det M|+3D .
\end{equation}
One may take $|\det M|=D^2$. If both sets retain the observation
on $x_s$, $s<t$, with $R=\mx{x_s}>0$, one may take
$|\det M|=D/R$.
\end{proposition}

\begin{proof}
Use row coordinates $a$ for a physical row $c_i+aM$ and put
$z=Mx_t$, $x=x_{t+1}=(X_1,X_2)^{\mathsf T}$, $y=x_{t+2}$.
If $m_i$ is the midpoint of $a z$ in row $i$ at $t$, every row
at $t+1$ satisfies $a z+w_{t,i}=X_i+m_i$ for some admissible
disturbance.

\noindent\textbf{First reflection.}
In the normalized row sets at $t+1$, take $p\pm d,u$ in row one
and $q,v$ in row two. Order the pair so that $r=-dz\ge0$.
Denote the disturbances at $t$ for $p\pm d,u$ by $\alpha\pm r,\beta$
and those for $q,v$ by $g,h$. In the notation of
Lemma~\ref{lem:reflection}, for $\widehat z=(z_1,z_2,1)^{\mathsf T}$,
\[
 P\widehat z=U\widehat z=X_1+m_1,\qquad
 Q\widehat z=V\widehat z=X_2+m_2,\qquad B\widehat z=0 .
\]
Thus both cross products are parallel to $\widehat z$ or zero,
so $K=k z^{\mathsf T}$ and $L=l z^{\mathsf T}$.
The combination $p-\beta d$ has disturbance $\alpha-r\beta$.
Reflecting its evaluation and that of $q$ at $t$ gives
$f_1,f_2\in[-1,1]^2$ with
\[
 2m_1=(p-\beta d+f_1)z,\qquad 2m_2=(q+f_2)z .
\]
Substitution in Lemma~\ref{lem:reflection} yields
\begin{equation}\label{eq:tworows}
 2(lX_1-kX_2)=T-Lf_1^{\mathsf T}+Kf_2^{\mathsf T},
 \qquad |lX_1-kX_2|\le3 .
\end{equation}
This holds for all the rows just chosen, before imposing the
observation of $y$.

\noindent\textbf{Second reflection.}
Now take $p\pm d,q$ still feasible at $t+2$. At $t+1$ choose
$u,v$ by reflecting the evaluations of $p,q$ in their respective
prediction intervals. In physical coordinates put
\[
 d'=dM,\qquad E=\tfrac12\begin{pmatrix}p-u\\ q-v\end{pmatrix}M,
 \qquad s=d'x .
\]
Then $y=Ex+w'$ where $|w'_1|\le1-|s|$ and $|w'_2|\le1$,
because both first rows explain $y$. All entries of $E,d'$ are
bounded in modulus by $D$. For the rows $E_i$ of $E$ we have
\[
 d'E-(\tr E)d'=([E_2,d'],-[E_1,d'])=(\det M)(l,-k).
\]
Hence by \eqref{eq:tworows},
\[
 |d'y|\le3|\det M|+2D|s|+|d'_1|(1-|s|)+|d'_2|
 \le3|\det M|+3D .
\]
Permuting the two coordinates and the columns of $M$ gives the
other row bound. Centering at $y$ proves \eqref{eq:reflected}.

For the first choice take $M=DI$ with each $c_i$ the coordinate
midpoint. For the second suppose $|x_{s,1}|=R$. Keep $c_{i,2}$
at its midpoint and take $c_{i,1}$ so that $c_i x_s=y_{s,i}$.
Then for $b\in F_{i,t}$ the coordinates of $(b-c_i)M^{-1}$
are bounded by one for $M^{-1}=[x_s,e_2/D]$. This gives
$|\det M|=D/R$.
\end{proof}

\subsection{The sharp linear term}
With $M=DI$, \eqref{eq:reflected} leaves an excess $D$ over the
limit in \eqref{eq:loss}. We recover it by comparing the center of
the surviving pair with the opposite endpoint at $t+1$. If this
comparison alone is insufficient, we use the first observation to
bound the first component of the response in the chosen coordinates.

\begin{proposition}\label{prop:passive}
Under the assumptions of Proposition~\ref{prop:reflect},
$\mx{x_{t+3}}\le 1+2D+3D^2$. Consequently \eqref{eq:bad} holds.
\end{proposition}
\begin{proof}
Use $M=DI$ and the notation of Proposition~\ref{prop:reflect},
with $z=D x_t$, $x=(X,Y)^{\mathsf T}=x_{t+1}$ and $y=x_{t+2}$.

\noindent\textbf{Step 1. The opposite endpoint.}
For a first-row pair $p\pm d$ and a second row $q$ consistent
through $y$, sign the axes so $d=(a,b)\ge0$. We may suppose
$dy\ge0$ by reversing $z,x,y$ and the disturbances. We may also
take $s=dx\ge0$. Indeed negating all normalized rows and $x$
together reverses the disturbances explaining $x$ and preserves
every evaluation on $x$. Reordering the pair keeps $d$ unchanged.
These transformations apply to the two centered transitions
within the block.

At $t+1$ choose $u,v$ anew to minimize their respective row
evaluations on $x$. For this choice use $s=dx$ and $E$ in
normalized coordinates, so the corresponding physical quantities
in the second reflection of Proposition~\ref{prop:reflect} are
$Ds$ and $DE$. Thus
\[
 E=\tfrac12\begin{pmatrix}p-u\\q-v\end{pmatrix}
   =\begin{pmatrix}h&m\\e&f\end{pmatrix},\qquad
 k=bh-am,\quad l=be-af,\quad g=dEx .
\]
In row one the upper endpoint is at least $px+s$, so $px$
exceeds the midpoint by at most $E_1x-s/2$. In row two the
corresponding bound is $E_2x$. The disturbance explaining $y$
for $p$ has modulus at most $1-Ds$. It follows that
\[
 Ddy\le D^2(g-3as/2)+D(a+b),\qquad 0\le s\le1/D.
\]
Since $D^2(2-a-b)s\le D(2-a-b)$, it suffices to prove
\begin{equation}\label{eq:passivegoal}
 g\le3+cs,\qquad c=2-b+a/2 .
\end{equation}

\noindent\textbf{Step 2. Reduction to a positive first component.}
We have $g=(h+f)s+lX-kY$ and $|lX-kY|\le3$ by \eqref{eq:tworows},
which allows any $u,v$ surviving at $t+1$ and either sign of $d$.
We also have $|lX|\le3$. In fact we can repeat the first reflection
with the second prior equal to the unit square and second response
zero. The second rows $E_2,-E_2$ are possible with disturbances
$-E_2z,E_2z$ because $q,v$ both explain $x$. Their half-difference
and hence $l$ stay unchanged.

If $\tau=h+f-c\le0$, the bound $|lX-kY|\le3$ gives
\eqref{eq:passivegoal} since $s\ge0$. Suppose $\tau>0$. From
$|h|\le1-a/2$, $|m|\le1-b/2$, $|e|,|f|\le1$ we get
\[
 b>a,\quad h>1-b+a/2,\quad f>1-b+a,
\]
and hence
\[
 k-b\tau=b(c-f)-am\ge(b-a)(1-b)\ge0.
\]
If $X\le0$, then $Y\ge0$ and
$g-cs=(l+a\tau)X-(k-b\tau)Y\le lX\le3$.
For $X>0$ put
\[
 A_0=a/b,\qquad F=f+A_0m,\qquad B=l+A_0 k=b(e+A_0h-A_0F).
\]
Here $(1-b)(1-A_0)+a/2\le F\le c$ and $g=BX+Fs$.
We need only prove $BX\le3$ when $B>0$.

\noindent\textbf{Step 3. Bounding the first response.}
Let $Z=|z_1|$, $T=|z_2|$, $\sigma=\sgn z_1$,
$r=\sigma dz$, $\rho=|r|$, $U=\sigma E_1 z$ and $W=\sigma E_2 z$.
The rows explaining $x$ give
\begin{equation}\label{eq:passivereg}
 \begin{aligned}
 T&\le A_0 Z+\rho/b,\qquad B Z=bW+aU-Fr,\\
 \rho&\le1,\qquad |U|\le1-\rho/2,\qquad |W|\le1 .
 \end{aligned}
\end{equation}
Indeed if $p$ uses disturbance $\alpha$, then $p\pm d,u$ use
$\alpha\mp dz,\alpha+2\sigma U$. Thus
$\alpha\le1-\max(\rho,2\sigma U)$. The upper prediction endpoint
at $z$ is at least $pz+\max(\rho,-2\sigma U)$ and the lower
endpoint is at least $-Z-T$. With $J=1+A_0(1-b)$ we get
\begin{align}
 X=pz+\alpha-m_1
 &\le 1+(pz+Z+T)/2-\rho-\max(\rho/2,|U|)\notag\\
 &\le 1+JZ+(1/b-3/2)\rho-\max(\rho/2,|U|).
 \label{eq:passiveX}
\end{align}
We used
$\max(\rho,2\sigma U)+\max(\rho,-2\sigma U)/2
\ge\rho+\max(\rho/2,|U|)$, followed by
$pz\le(1-a)Z+(1-b)T$ and \eqref{eq:passivereg}.
Since $p_1\ge2h-1$ and $p_2\ge2m-1$, we can subtract
$(h-a/2)_+Z$ for $z_1<0$ and $(m-b/2)_+T$ for $z_2<0$.

\noindent\textbf{Step 4. Endpoint tests.}
Multiply \eqref{eq:passiveX} by $B$ and substitute for $BZ$
from \eqref{eq:passivereg} with $W\le1$. For either sign of $r$
we have an affine function of $\rho,U$ minus $B\max(\rho/2,|U|)$.
The affine coefficient of $U$ is nonnegative. Its maximum after
the subtraction therefore occurs at $U=\rho/2$ or $1-\rho/2$.
Both tests are affine in $\rho$. For $r<0$ we use the
deductions after \eqref{eq:passiveX}, subtracting $(1-b)Z$ if
$z_1<0$ and $(m-b/2)_+T$ otherwise. In both cases the new
coefficient $J'$ of $Z$ is nonnegative, so the coefficient of
$U$ remains nonnegative and the same endpoint test applies.
At $\rho=0$ the unreduced bound is
\[
 BX\le\max\{B+Jb,J(b+a)\}\le3,
\]
since $B\le b(1+A_0)$, $b(1+A_0+J)\le b(4-b)$ and
$J(b+a)\le2b(2-b)$. At $\rho=1$ it suffices to take $U=1/2$.

If $r\ge0$, we obtain
\[
 J(b+a/2-F)+(1/b-1)B
 \le(2-b)3b/2+2(1-b)\le3 .
\]
If $r<0$ and $\sigma=-1$, subtract $(1-b)Z$ since
$h-a/2>1-b$. With $J'=J-(1-b)$ we obtain, using
$F\le1+A_0(1-b/2)$,
\begin{align*}
 J'(b+a/2+F)+(1/b-1)B
 &\le J'(b+a/2)+(1-b)(1+A_0(1-a/2))\\
 &\qquad+b(1+A_0(1-b/2))\\
 &=1+b^2+A_0(1+b-b^2)\le3 .
\end{align*}

If $r<0$ and $\sigma=1$, then $z_2=-T$ and $T=A_0Z+\rho/b$.
Set $C=1-b-(m-b/2)_+$ and $J'=1+A_0 C$. Subtracting
$(m-b/2)_+T$ gives
\[
 X\le1+J'Z+(C/b-1/2)\rho-\max(\rho/2,|U|).
\]
Since $0\le C\le1-b$ and $m\le1-b/2-C$, the test at $\rho=1$ is
\begin{align}
 J'(b+a/2+F)+(C/b)B
 &\le J'(b+a/2)+1+A_0(1-b/2-C)\notag\\
 &\qquad+C(1+A_0(1-a/2))\notag\\
 &=1+b+A_0+C(1+a).\label{eq:passiveend}
\end{align}
If this exceeds three, then $1-A_0<aC\le b(1-b)\le1/4$.
Set $H=1-a/2-h$, $P=1-f$. We have $H+P<b(1-A_0)$ by
$\tau>0$, and $A_0C\ge b(1-A_0)$. Consequently
\begin{align*}
 h-A_0m&\ge1-A_0-H+A_0 C>(1-A_0)(1-b)+P+A_0 C\\
       &\ge1-A_0+A_0 P\ge e-A_0 f .
\end{align*}
Also $m\le1-b/2<f$ since $A_0>3/4$. Hence throughout this case
\[
 W=(e-A_0 f)Z-f\rho/b\le (h-A_0m)Z-m\rho/b=U .
\]
Using $W\le U$ in the endpoint tests decreases the bound at
$\rho=1$ by $J'b/2\ge aC$ (as $A_0 C\le1$).
Thus \eqref{eq:passiveend} reduces to $1+b+A_0+C\le3$.
This proves \eqref{eq:passivegoal}.

The second row has the same estimate. The action at $y$ now
bounds $x_{t+3}$. Under $K^{\rm f}$ from rest we have $\mx{x_1},\mx{x_2}\le1+2D$,
and each $x_j$ with $j\ge3$ ends a block of three actions. Together with
\eqref{eq:loss} and the immediate case $D=0$, this proves
\eqref{eq:bad}.
\end{proof}

\section{Coefficient centering and a single correction}\label{sec:coef}

The half-square in Section~\ref{sec:fourth} suggests a way to
avoid the loss in \eqref{eq:loss}. Both coefficient intervals
remain full, so $K^{\rm c}$ takes zero action at $x_2$. We
determine when this rule attains $P(D)$ and extend that range
by allowing one correction per trajectory. For larger radii
we select observations in Section~\ref{sec:continue}.

For reference, the following table specifies one optimal policy
from rest for each $D$. Each starts with $u_0=0$. The rules on
either side of $4/3$ or $2$ are both valid at the shared endpoint.
\begin{center}
\begin{tabular}{ll}
\toprule
Entry bound & Feedback after the first action\\
\midrule
$0\le D\le D_\star$ & Coefficient midpoint in \eqref{eq:two}\\
$D_\star<D\le4/3$ & At most one correction per path (Construction~\ref{con:correction})\\
$4/3<D<2$ & Wait with zero input (Construction~\ref{con:intermediate})\\
$D\ge2$ & Test at exit from the unit square (Construction~\ref{con:large})\\
\bottomrule
\end{tabular}
\end{center}
Proposition~\ref{prop:start} treats every other optimal first
action. Proposition~\ref{prop:storage} gives the storage bound.

\subsection{A fourth-state test for the coefficient midpoint}
The polynomial $2x^3-x^2-x-1$ has one sign change in its
coefficients and opposite signs at $1.233$ and $1.234$. Write
$d=D_\star$ for its unique positive root. In the next example
one observation determines an entire row, and the resulting
lower bound for $\Peak_2(K^{\rm c},d)$ equals $P(d)$.

\begin{proposition}\label{prop:cbad}
For $D>1$ put $q=\min(D,(1+\sqrt3)/2)$. Then
\[
 \Peak_2(K^{\rm c},D)\ge P(D)+
 D\frac{(4q^2-2q)D-2q-2}{1+4q}.
\]
The right side exceeds $P(D)$ for $D>d$. For
$D\ge(1+\sqrt3)/2$ it is $1+(3-\sqrt3)D+(1+\sqrt3)D^2$.
\end{proposition}

\begin{proof}
Put $h=q/D$, $L=1+2q$ and $c=(2q-1)L/(1+4q)\in(0,1]$.
The upper bound on $q$ ensures $c\le1$. Since $u_0=u_1=0$, choose $x_1=(h,h)^{\mathsf T}$ and $x_2=(c,L)^{\mathsf T}$.
The second row is now $(D,D)$. In row one the alternatives
$\pm(D,-D)$ remain, so both coefficient intervals are full and
$u_{2,1}=0$. Consider the other pair
\[
 (-D,D),\qquad (D,D-2Dc/L).
\]
Both explain $c$ since $2q(1-c/L)=1+c$, and both give $D(L-c)$
on $x_2$. With $w_2=(1,-1)^{\mathsf T}$ we get
$x_3=(1+D(L-c),-1)^{\mathsf T}$. The half-difference
$(D,-Dc/L)$ therefore gives a fourth peak of at least
$1+D+D^2(L-c)+Dc/L$. Substituting $c$ and $L$ gives the stated
expression. For $q=D$ the numerator of the fraction is
$2(2D^3-D^2-D-1)$.
\end{proof}

\subsection{Width lost at an observation}
We first estimate the successor under coefficient centering,
even for radii where this rule can fail. We will use the estimate
to detect a possible violation before choosing the input and to
bound the excess a correction must remove.
For $0<D\le4/3$ put
$q_D=1/D$, $\rho=1/d$ and $T_D=2+2D$, so $P(D)=1+DT_D$.
Let $z^-,z,x$ be the preceding state, the current state and its
uncorrected successor under $K^{\rm c}$, respectively. Use zero
for a missing state. For either order $i,j$ of the coordinates
write
\[
 (m',n')=D(z^-_i,z^-_j),\quad (s,t)=(|z_i|,|z_j|),\quad
 (U,V)=(|x_i|,|x_j|)/D.
\]
Put $m=|m'|$, $n=|n'|$. Here $n$ denotes a magnitude.
Divide all coefficient radii by $D$. In row $i$ denote the two
radii in the order $i,j$ by $f,e$ before the transition and
$a,b$ afterwards. Thus $a\le f\le1$ and $b\le e\le1$.
In row $j$ use the order $j,i$, with radii $G,H$ before the
transition. For its row set $F_j$ with box center $p_j$ put
\[
 r=\max_{v\in F_j}|(v-p_j)z|/D\le Gt+Hs .
\]
The desired invariant at $z$ is
\begin{equation}\label{eq:invariant}
 fs+et\le T_D,\qquad Gt+Hs\le T_D .
\end{equation}
It implies $\mx{x}\le P(D)$, since the two left sides bound the
respective prediction errors divided by $D$ before the disturbance.

For row $i$, the prediction interval of the new row set extends
at least $D|as-bt|$ on either side of the prediction of its new
box center. Indeed if $as\ge bt$, take rows attaining the two
endpoints of the first coordinate interval. In each case the
second coordinate can offset at most $Dbt$. For $bt\ge as$ use
the other interval. Each of these predictions must be within one
of the same observation. The displacement of each coefficient
midpoint is at most the decrease of its radius. It follows that
$|as-bt|\le q_D$ and
\begin{align}
 U&\le q_D+(f-a)s+(e-b)t-|as-bt|\notag\\
  &=q_D+fs+et-2\max(as,bt),\qquad V\le q_D+r .\label{eq:clip}
\end{align}
In particular the next test for row $i$ is $aU+bV\le2+2q_D$.

A subscript zero denotes the radii before the transition from
$z^-$ to $z$. Applying \eqref{eq:clip} to that transition gives
\begin{align}
 s&\le1+f_0m+e_0n-2\max(fm,en),\notag\\
 t&\le1+G_0n+H_0m-2\max(Gn,Hm).\label{eq:previous}
\end{align}
When the transverse radius $e$ is large, \eqref{eq:previous}
also controls how large $s$ can be. Put
$\phi(u)=1+u+(u-1)_+^2/4$ for $u\ge0$.

\begin{lemma}
For\label{lem:aux} coefficient centering from rest, if the preceding states have
maximum norm at most $P(D)$, then
\begin{align}
 s&\le\phi(D(1/e-f)) &&(e\ge1/2),\label{eq:aux}\\
 s&\le\phi(D(2-f))+DP(D)(1-2e)
                    &&(e<1/2,\ f\ge1/2).\label{eq:aux2}
\end{align}
\end{lemma}
\begin{proof}
We induct on time. At rest both bounds are immediate. For $e\ge1/2$
the maximum in $n$ of the first bound in \eqref{eq:previous}
occurs at $en=fm$, since $e_0\le2e$. Put $h=1/e-f$,
$h_0=1/e_0-f_0$. Using $fe_0\le1$ gives
\begin{equation}\label{eq:hm}
 s\le1+[f_0-f+(e_0-e)f/e]m\le1+(h-h_0)m .
\end{equation}
For $0\le u\le x\le3$,
\begin{equation}\label{eq:phi}
 1+(x-u)\phi(u)\le\phi(x).
\end{equation}
For $u\le1$ the left side is $1+x+(x-1)u-u^2$.
For $u\ge1$ its derivative in $u$ is nonpositive by
$(3-u)\phi'(u)\le\phi(u)$. Now $m\le D\phi(Dh_0)$ by
induction and $Dh\le8/3$, giving \eqref{eq:aux}.

If $e<1/2\le e_0$, replacing $e$ by $1/2$ costs at most
$(1-2e)n$ in \eqref{eq:previous}. The preceding argument then
gives \eqref{eq:aux2}. For $e\le e_0<1/2$ and $f\ge1/2$
use $s\le1+(f_0-f)m+(e_0-e)n$ and \eqref{eq:aux2} at the
previous state. Apply \eqref{eq:phi} with $x=D(2-f)$ and
$u=D(2-f_0)$. The remaining contribution divided by $DP(D)$
is at most $D(f_0-f)(1-2e_0)+e_0-e\le1-2e$, since
$D(f_0-f)\le2/3$.
\end{proof}

\subsection{Continuation from each admissible first action}
When $0<D<1/2$ a first action in \eqref{eq:initial} may move
$x_1$ outside the unit square. In this range the two inequalities
on that action suffice for a direct proof of \eqref{eq:invariant}.

\begin{proposition}\label{prop:start}
For $0<D<1/2$, every first action in \eqref{eq:initial} followed
by coefficient centering attains $V_3=\gamma_2(D)=P(D)$.
\end{proposition}
\begin{proof}
Let $H_*=1+\mx{u_0}$, $T=T_D$, $P=P(D)$. We have
\[
 H_*\le1+2D,\qquad 3DH_*\le1+D,\qquad P\le T .
\]
At $z=x_k$, $k\ge1$, write $u=|x_i|$, $v=|x_j|$ for the
successor magnitudes. Assuming \eqref{eq:invariant} through $z$,
we have $\mx{x}\le P$ and
\begin{equation}\label{eq:startclip}
 u\le1+D(fs+et)-2D\max(as,bt),\qquad
 v\le\min\{P,1+D(s+t)\}.
\end{equation}
We must prove $au+bv\le T$ in either order.

\noindent\textbf{The observation on $x_1$.}
At this state $\mx{z}\le H_*\le P$, $s+t\le H_*+1\le T$ and
$\min(s,t)\le1$. Thus \eqref{eq:invariant} holds initially.
For $t\le1$ we get
\[
 au+bv\le(1+a)(1+D(s+1))-2Da^2s
       \le(1+a)(1+D(H_*+1))-2Da^2H_*
\]
by $1+a-2a^2\ge0$. The derivative of the last expression in $a$
is at least $1+D-3DH_*\ge0$. Its value at $a=1$ is $T$.
For $s\le1$ we have
\[
 au+bv\le(a+b)(1+D(s+t))-2Dabt .
\]
This increases in $a,b$ since $Dt\le DH_*\le1$, and at
$a=b=1$ it is $2+2Ds\le T$.

\noindent\textbf{Later observations.}
At $k\ge2$ and $e\ge1/2$ we first claim
\begin{equation}\label{eq:initialaux}
 s\le1+DH_*h,\qquad h=1/e-f .
\end{equation}
With $h_0$ as in \eqref{eq:hm}, $0\le Dh_0\le Dh\le1$.
The preceding magnitude is at most $H_*(1+Dh_0)$ by the
bound at $x_1$ or by induction. Equation \eqref{eq:hm} thus gives
$s\le1+D(h-h_0)H_*(1+Dh_0)\le1+DH_*h$.

If $v\le2Dat$, \eqref{eq:startclip} gives $au+bv\le aP\le T$.
Otherwise its bound increases in $b$ up to $e$. When $e<1/2$,
$2\max(as,et)\ge as+et$ gives
\[
 au+bv\le a+aD(f-a)s+ev\le1+DP/4+P/2\le T .
\]
When $e\ge1/2$ we use $au+bv\le a(1+Dfs-Det)+ev$.
This is affine in $a$. At $a=0$ it is at most $P$.
At $a=f$, after substituting
the bound on $v$ from \eqref{eq:startclip}, the slopes in $t$
are $De(1-f)$ and $-Dfe$. The maximum at $t=T-s\ge0$ is
$J=f+eP-DfeT+Df(f+e)s$. With $p=1-f$, $r'=1-e$,
\begin{align*}
 J-T={}&-(1-2D^2)(p+r')-2D(1+2D)pr'\\
       &+Df\big[(f+e)(s-1)-p-(1+2D)r'\big].
\end{align*}
By \eqref{eq:initialaux}, $s-1\le DH_*(p+r'/e)$. Since
$DH_*(f+e)\le 2DH_*\le1$ and $DH_*(f+e)/e\le3DH_*\le1+D$,
we get $J\le T$. This proves the induction. Apply \eqref{eq:p3}
to conclude.
\end{proof}

\subsection{Deciding when to correct one component}
For the rest of this section the first action is zero. A possible
failure of \eqref{eq:invariant} can be detected before choosing
the action at $z$. The test uses the preceding signed components
$m',n'$ and the radii available before and after observing $z$.
All terminating decimals in the tests stand for exact rationals.

\begin{construction}\label{con:correction}
For $0\le D\le4/3$ start with $K^{\rm c}$. When $D>d$, test
both orders $i,j$ at every state $z$ until the first correction.
For a correction require
\begin{align}
 &z_i z_j m'n'>0,\quad s\le1.4,\quad 3\le t\le4,\quad
 mt\ge ns,\quad \max(G,H)\le.16,\label{eq:orientation}\\
 &J_*\coloneqq .20+\frac{(1+f_0m+e_0n-s)t}{2n}\le4.466,
       \label{eq:rangej}\\
 &\max_{0\le c\le1}c\left(.812+J_*+.53s-c\,mt/n\right)\le3.5 .
       \label{eq:trigger}
\end{align}
Evaluate \eqref{eq:rangej} and \eqref{eq:trigger} only after
\eqref{eq:orientation} holds. When all tests pass, subtract
$D\theta/5$ from the usual control in coordinate $i$, where
$\theta=\sgn(z_i z_j n')$. Use $K^{\rm c}$ at every subsequent
step, updating with the actual action in \eqref{eq:row}.
\end{construction}

The ranges $s\le1.4$ and $3\le t\le4$ allow at most one order
in \eqref{eq:orientation}. As the next lemma shows, a violation
by the uncorrected successor $x$ requires all three tests to pass.
We must decide before seeing the disturbance, so we correct
whenever they pass.

\begin{lemma}\label{lem:interval}
Suppose $0<D\le4/3$. Under $K^{\rm c}$ from rest assume that
\eqref{eq:invariant} holds at every state through $z$. If
$aU+bV>2+2q_D$, then $D>d$, all three tests
\eqref{eq:orientation}--\eqref{eq:trigger} hold in this order and
\[
 aU+bV\le 2+2q_D+a/5 .
\]
\end{lemma}

Appendix~\apref{sec:interval} proves the lemma. By \eqref{eq:clip},
\[
 aU+bV\le a\big(q_D+fs+et-2\max(as,bt)\big)+b(q_D+r).
\]
With the other parameters fixed, the slopes in $b$ on the branches
$bt\le as$ and $bt\ge as$ are $q_D+r$ and $q_D+r-2at$.
If $q_D+r\ge2at$, both are nonnegative and one can use an
upper bound on $b$. Otherwise the sign of the first
response matters. We derive the signed estimate used both in
Appendix~\apref{sec:interval} and for the correction itself.

Write $h=x_i/D$, $L_0=f_0m+e_0n$ and
$\theta=\sgn(z_i z_j n')$. For $n,t>0$ and $\sigma=\pm1$,
if $a\ge1/2$ or \eqref{eq:orientation} holds, then
\begin{equation}\label{eq:signed}
 \sigma h\le q_D+\frac{(1+L_0-2am+\sigma\theta s)t}{2n}
                  -(bt-as)_+ .
\end{equation}
When $a\ge1/2$ and $z_i z_j m'n'<0$ we can further subtract
$(2a-1)s$.

Indeed let $(\alpha,\beta)$ denote a new row relative to the box
center at $z$, divided by $D$, and $(\delta_1,\delta_2)$ the
change of that center from the preceding one, divided by $D$.
The last two observations require
\[
 |z_i-(\alpha+\delta_1)m'-(\beta+\delta_2)n'|\le1,
 \qquad |h-\alpha z_i-\beta z_j|\le q_D .
\]
The possible $\alpha$ form an interval of radius $a$ in $[-f,f]$.
After eliminating $\beta$, the coefficient of $\alpha$ in the
bound on $\sigma h$ is $\sigma(z_i-m'z_j/n')$. Take the endpoint
minimizing its contribution. Since $|\delta_1|\le f_0-f$ and
$|\delta_2|\le e_0-e$, this gives
\[
 \sigma h\le q_D+(1+\sigma\theta s+L_0-fm-en)t/n
                    +(f-2a)|z_i-m'z_j/n'|.
\]
If $2a\ge f$, then $|z_i-m'z_j/n'|\ge mt/n-s$ gives an upper
bound $(f-2a)(mt/n-s)$ on the last term. Under
\eqref{eq:orientation} we have $|z_i-m'z_j/n'|=mt/n-s$.
For $a\ge1/2$ and $z_i z_j m'n'<0$
the gain over this bound is $2(2a-f)s$. Averaging with
\eqref{eq:clip} proves \eqref{eq:signed} and its refinement.

\subsection{Why one correction suffices}
The observation $y$ after subtracting the action is unchanged by
the correction for a given plant and disturbance. The two candidate
successors therefore give the same new row sets and the same radii
$a,b$. This lets us use Lemma~\ref{lem:interval} for the actual
decision.

\begin{proof}[Proof of \eqref{eq:small} for $0\le D\le4/3$]
The zero policy suffices at $D=0$. Otherwise \eqref{eq:invariant}
holds at rest, and at each unmodified step before the correction
it propagates by Lemma~\ref{lem:interval}. This covers all time
for $D\le d$. At a correction the lemma bounds the excess in the
weighted sum, but we must check the two signs separately.

\noindent\textbf{The corrected state.}
Let $\widehat x_j=x_j$ and $\widehat x_i/D=h-\theta/5$.
By \eqref{eq:invariant} we have $\mx x\le P(D)$. Together
with Lemma~\ref{lem:interval} this gives
\[
 \theta\widehat x_i\le P(D),\qquad
 a\theta\widehat x_i/D+bV\le2+2q_D .
\]
For the opposite sign use \eqref{eq:signed} to get
$-\theta\widehat x_i/D\le q_D+J_*\le q_D+T_D$, since
$D>d>1.233$. Also
\[
 V\le.812+.16(t+s)\le1.676,\qquad V/t\le.53.
\]
If $a\ge.6$, then $bV-a(bt-as)_+\le a(V/t)s$ by $V/t\le a$.
Equations \eqref{eq:signed} and \eqref{eq:trigger} give
\[
 -a\theta\widehat x_i/D+bV
 \le a(.812+J_*+.53s-a\,mt/n)\le3.5\le2+2q_D.
\]
If $a<.6$ and $V\le2at$, \eqref{eq:clip} gives the upper bound
$a(q_D+T_D+.20)<3.5$. Otherwise for $a<.6$ we have $a<.265$,
and $.265(.812+14/3+.20)+1.676<3.5$ suffices. We conclude that
\begin{equation}\label{eq:after}
 \mx{\widehat x}\le P(D),\qquad |\widehat x_j|\le3.25,\qquad
 a|\widehat x_i|+b|\widehat x_j|\le T_D .
\end{equation}

\noindent\textbf{Later states.}
At the correction the inequality $|as-bt|\le q_D$ proved
before \eqref{eq:clip} gives $b\le(as+q_D)/t\le(1.4+.812)/3$. In the same
order $i,j$ we now have $e\le(1.4+.812)/3$ and $G,H\le.16$
by nesting. Suppose \eqref{eq:after} holds at $z$ with its current
radii $f,e$. Then $|x_i|\le P(D)$ and
\[
 |x_j|\le1+.16D(P(D)+3.25)\le3.25,\qquad
 et\le2.4,\qquad eV\le2.4q_D.
\]
For $a\ge1/2$, replace $f$ by one in \eqref{eq:clip} and
maximize in $s$ at $as=bt$. The resulting bound is affine in $b$.
At the endpoints $0,e$ this yields
\begin{align*}
 aU+bV&\le\max\{a(q_D+et),\,a q_D+(1-a)et+eV\}\\
      &\le\max\{q_D+2.4,\,(q_D+2.4)/2+2.4q_D\}\le2+2q_D .
\end{align*}
For $a\le1/2$ use $(f-2a)s\le(1-2a)(T_D-et)$ to obtain
\[
 aU+bV\le a(q_D+T_D)-2a^2(T_D-2.4)+2.4q_D .
\]
The right side increases up to $a=1/2$, where it equals
$(q_D+2.4)/2+2.4q_D$. This proves \eqref{eq:after} at the
next state and completes the induction.
\end{proof}

Together with Proposition~\ref{prop:cbad}, the argument proves
optimality of $K^{\rm c}$ up to $d$ and a strict excess over
$P(D)$ for every $D>d$. To conclude suboptimality for $D>4/3$
we still need a continuation attaining $P(D)$ there.

\section{Which observations should the controller keep?}\label{sec:continue}

For $D\ge4/3$ we begin with zero input. We switch to functional
centering only when the state tests below call for it. Some paths,
including the zero trajectory, never switch. Using every observation
minimizes the width of the prediction interval, but the midpoint
may then be far from the predictions of a pair of rows that also
explains the next state. With one observation, we can estimate
both endpoints of the interval obtained by projecting the remaining
part of the row square onto the current state.

\subsection{Selecting a row set}
Throughout this section put $q=1/D$, $T=2+2D$ and
$C=DT=P(D)-1$. A \emph{restart} at a state in the unit square
discards the prior observations and treats this state as $x_1$
after a virtual zero action at rest. This step is legitimate for
every fixed plant since $x_1=w_0$ imposes no condition on $A$.

Write $Z=D x_{t-1}$, $V=x_t$, and define
\begin{equation}\label{eq:oneobs}
 B_i(Z,V)=\{f\in[-1,1]^2:|fZ-V_i|\le1\},\qquad M=\mx Z.
\end{equation}
If $u_{t-1}=0$, the normalized true row belongs to $B_i$.
More generally we will know rows $c_i$ such that
$A_{i,\cdot}/D\in c_i+B_i$. These rows are zero unless
explicitly specified. Let $F_i^{\rm all}$ be the set in
\eqref{eq:row} from the original box using all observations
since the most recent start. When a switch may require this
history, we choose
\begin{equation}\label{eq:selection}
 F_{i,t}=
 \begin{cases}
 D(c_i+B_i(Z,V)),&\rad(B_i(Z,V)V)\le T,\\
 F_i^{\rm all},&\rad(B_i(Z,V)V)>T .
 \end{cases}
\end{equation}
From a switch onwards we center predictions in these sets and
intersect them with each new observation until a restart.

For medium radii the test for continuing with zero input uses the
two most recent states. When $M\le1$, the threshold on
$\on V$ for another zero input increases from $2$ to $T$.

\begin{construction}\label{con:intermediate}
Let $4/3\le D\le2$. Starting with $u_0=0$, at each $t\ge1$
continue with zero input if
\begin{equation}\label{eq:wait}
 \mx V\le1+q/2\quad\text{or}\quad\on V\le2
 \quad\text{or}\quad (M\le1\text{ and }\on V\le T).
\end{equation}
At the first failure of \eqref{eq:wait} switch at $V$ using
\eqref{eq:selection} with $c_i=0$. At the first return to the
unit square after the switch, restart.
\end{construction}

For $D\ge2$, we decide at the first exit from the unit square
whether to switch or to delay one step. In the latter case a scalar
action permits a translation of the row squares. Write
$\operatorname{clip}(v)=\max(-1,\min(1,v))$.

\begin{construction}\label{con:large}
Let $D\ge2$. Take $u_0=u_1=0$ and restart at each subsequent visit
to the unit square. At the first exit $V=x_t$ after a start we have
$M\le D$. Put $\delta=\big||Z_1|-|Z_2|\big|$.

\noindent\textbf{Immediate switch.}
Switch at $V$ with $F_{i,t}=D B_i(Z,V)$ in both rows if either
of the following tests holds,
\begin{align}
 &\on V>T,\label{eq:sum}\\
 &M>2,\quad \delta<1,\quad\mx V\le\on Z-1.\label{eq:capx}
\end{align}

\noindent\textbf{One scalar action.}
If both tests fail take $u_t=-D\lambda V$. Let $j$ be the first
index attaining $|Z_j|=M$. Use $\lambda=0$ except in the following
two cases.
\begin{itemize}
\item For $M>1$ and $\delta\ge1$ take
$\lambda=\operatorname{clip}(V_j/Z_j)$.
\item For $1<M\le2$ and $\delta<1$, if the ratios $V_i/Z_i$ have
the same strict sign, take
\begin{equation}\label{eq:gain}
 \lambda=\operatorname{clip}\left(\frac{V_j}{Z_j}
       \left(1-\frac{1-\delta}{\min_i|V_i|}\right)_+\right).
\end{equation}
\end{itemize}

\noindent\textbf{Delayed switch.}
Put $G=0$ if $\lambda=0$. Otherwise let column $j$ of $G$ be
$\lambda V/V_j$ and the other column zero. If $W=x_{t+1}$ is
outside the unit square, switch at $W$ using \eqref{eq:selection}
with $(Z,V)$ replaced by $(DV,W)$ and $c_i=G_{i,\cdot}$.
\end{construction}

The ratios in \eqref{eq:gain} are well defined when the sign test
passes, since $\min_i|Z_i|=M-\delta>0$ there. To verify the
translation take any normalized plant $H=A/D$ consistent with
$V=HZ+w$. For $V_i\ne0$ and a nonzero gain we have
\[
 \sgn(V_i/Z_j)H_{ij}\ge -1+\frac{|V_i|-1+\delta}{M}.
\]
The sign of $G_{ij}$ is $\sgn(V_i/Z_j)$. Its modulus is at most
$|V_i|/M$ for $\delta\ge1$, and at most
$(|V_i|-1+\delta)/M$ in \eqref{eq:gain}. Thus every entry of
$H-G$ has modulus at most one, also when $V_i=0$. Since
$GV=\lambda V$,
\begin{equation}\label{eq:shifted}
 W=(H-G)DV+w',\qquad \mx W\le1+D\on V\le P(D).
\end{equation}
In particular, when \eqref{eq:selection} at $(DV,W)$ selects
$F_i^{\rm all}$, we have
$F_i^{\rm all}\subseteq D(G_{i,\cdot}+B_i(DV,W))$.

\subsection{Prediction after a zero or scalar action}
The state bound \eqref{eq:shifted} leaves a second requirement.
If the next action uses the whole history, its prediction radius
must be at most $C$. We test this on two consecutive transitions,
the first with zero action, of the form
\begin{align}
 z&=D x_{t-1},\qquad x=x_t=Hz+w,\qquad H=A/D,\label{eq:scale}\\
 u_t&=-D\lambda x,\qquad y=x_{t+1}=D(Hx-\lambda x)+w'.\label{eq:scalar}
\end{align}
In the row under consideration, placed first, take $H$ to have
the center of a normalized pair consistent with both observations.
In the other row take any consistent choice. The disturbances in
\eqref{eq:scale}--\eqref{eq:scalar} are for this $H$. Write
\[
 H=\begin{pmatrix}h&m\\e&f\end{pmatrix},\qquad
 z=(z_1,z_2)^{\mathsf T},\qquad x=(X,Y)^{\mathsf T}.
\]
By signing the axes the half-difference can be taken as
$d=(a,b)\ge0$. This preserves the gain rules. Thus
$|h|\le1-a$, $|m|\le1-b$ and, writing $r=dz$, $s=dx$, $g=dHx$,
\begin{equation}\label{eq:survive}
 |r|\le1,\quad |s|\le q,\quad |w_1|\le1-|r|,\quad
 |w'_1|\le1-D|s|.
\end{equation}
A sufficient bound for the radius at $y$ is
\begin{equation}\label{eq:aim}
 |g-\lambda s|\le2+(2-b)|s|.
\end{equation}
Indeed, it implies
$|D d y|\le2D^2+D^2(2-a-b)|s|+D(a+b)\le C$.

By Cayley--Hamilton,
$g=(\tr H)s-(\det H)r-d(\adj H)w$. We will use
\begin{align}
 g-\lambda s&=(h+f-\lambda)s-L,\notag\\
 L&=(\det H)r+(af-be)w_1+(bh-am)w_2,\label{eq:L}\\
 |L|&\le |r|L_1+(1-|r|)L_2,\notag\\
 L_1&=|\det H|+|bh-am|\le2-2ab,\notag\\
 L_2&=|af-be|+|bh-am|\le2-2(1-a)(1-b).\notag
\end{align}
Here $|\det H|\le2-a-b$, $|af-be|\le a+b$ and
$|bh-am|\le a+b-2ab$. Consequently a violation of
\eqref{eq:aim} requires
\begin{equation}\label{eq:defect}
 0\le K\coloneqq2-|L|<(|h+f-\lambda|-2+b)|s|.
\end{equation}
For zero gain the following bound on just one coordinate of $z$
rules out such a violation.

\begin{lemma}\label{lem:zero}
Under \eqref{eq:scale}--\eqref{eq:survive}, $|z_1|\le1$ implies
\eqref{eq:aim} with $\lambda=0$.
\end{lemma}
\begin{proof}
To bound $g$ from above we may take $s\ge0$ by replacing
$(x,H,w)$ by $(-x,-H,-w)$, which preserves $g$. Negating
$z,x,w$ together gives the other sign. Let $c=2-b$ and
$\tau=h+f-c$. If $\tau\le0$ apply \eqref{eq:L}. Otherwise
$b>a$, $h>1-b$, $f>1+a-b$ and $0<\tau\le b-a$. Put
\[
 u=c-f,\quad v=c-h,\quad \xi=be-av,\quad \eta=am-bu,\quad
 B=\xi-a\eta/b .
\]
Then $\eta\le0$, $B=be+a(h-f)-a^2m/b$ and $|B|\le b+a$
by $|h-f|\le b$. Substituting $z_2=(r-a z_1)/b$ gives
\begin{align*}
 g-cs&=\xi X+\eta Y=\tau B z_1+(\xi m+\eta f)r/b+\xi w_1+\eta w_2\\
 &\le\tau |B|-\eta+\max\{|\xi|,|\xi m+\eta f|/b\}.
\end{align*}
For the first term of the maximum we use $u+v=c-\tau$,
$v\ge1-b+a$ and $\tau\le b-a$ to obtain
\begin{align*}
 \tau |B|-\eta+|\xi|
 &\le(1+\tau)(b+av)+(1+\tau a/b)(bu+a(1-b))\\
 &=b(1+c)+(a-b)v+a(1-b)+\tau a(c-\tau+a(1-b)/b)\\
 &\le b(3-b)-(b-a)(1-b+a)+a(1-b)+(b-a)a(3-2b)\\
 &=2-2(1-b)(1-a-ab+a^2)\le2 .
\end{align*}
For the second, $(\xi m+\eta f)/b=(e+a\tau/b)m-fu$ gives
\begin{align*}
 \tau |B|-\eta+|\xi m+\eta f|/b
 &\le(1-b)(1+a)+(f+b)(c-f)\\
 &\qquad+\tau[b+a+(1-b)a/b]\\
 &\le(1-b)(1+a)+1+(b-a)(1+a)\le2 ,
\end{align*}
since $(f+b)(c-f)\le1$.
\end{proof}

\subsection{Bounds up to the switch}
For Construction~\ref{con:intermediate} the last test in
\eqref{eq:wait} is covered by Lemma~\ref{lem:zero}.
The other two tests use a weaker inequality than \eqref{eq:aim},
which keeps the dependence on $q$.

\begin{lemma}\label{lem:wait}
For $4/3\le D\le2$, consider any segment of
Construction~\ref{con:intermediate} from rest or a restart.
After each zero input before the switch, including the one
at rest and all such inputs if there is no switch, the next
state has norm at most $P(D)$. Its two prediction radii
computed from the history of the segment are at most $C$.
\end{lemma}
\begin{proof}
The action at rest gives norm at most one and radii at most $2D$.
In all other cases \eqref{eq:wait} implies $\on V\le T$, since
$2+q\le T$. The successor $y$ therefore has norm at most $P(D)$.

In \eqref{eq:scale}--\eqref{eq:survive} use $z=Z$, $x=V$ and
$\lambda=0$. We may take $g\ge0$ by reversing $Z,V,w$ and
then $s\ge0$ by reversing $H,V,w$. The absolute projections and
\eqref{eq:wait} are preserved. If $|D d y|>C$, then
\begin{equation}\label{eq:waitbad}
 g>2+(2-a-b)q+as .
\end{equation}
As $s\le q$, this contradicts Lemma~\ref{lem:zero} if $\mx Z\le1$.
Also $g\le2+(h+f)s$ by \eqref{eq:L}, so $s>0$ and
\[
 2-a\ge h+f>a+(2-a-b)q/s\ge2-b.
\]
Thus $b>a$, $f>1+a-b$, $h>1-b$ and $s>q/2$. The last inequality
follows from $2-a-b\ge1-a$. Write $v=|X|$, $w_*=|Y|$,
$L_*=v+w_*$ and $c=a+b$.

\noindent\textbf{Case 1. $L_*\le2$.}
Since $cw_*\ge aL_*-s$ and $b>a$,
\begin{align*}
 g-as&\le cL_*-a(av+bw_*+s)\\
 &\le(c-2a^2b/c)L_*-2a^2s/c
 \le2(c-2a^2b/c)-qa^2/c .
\end{align*}
Subtract $(2-c)q$. The result increases with $b$ because
$\partial_b(c-2a^2b/c)=1-2a^3/c^2\ge1/2$. At $b=1$ it is
$2(4-c-2/c)-q/c\le2$ by $2(c-3/2)^2+q-1/2\ge0$.
This contradicts \eqref{eq:waitbad}.

\noindent\textbf{Case 2. $\mx V\le1+q/2$.}
Eliminating $Y$ gives
\[
 g=\big(be+a(h-f)-a^2m/b\big)X+(f+am/b)s .
\]
The coefficient of $s$ is at most $2-b$. That of $X$ is at most
\[
 b+a(b-2a)+(a^2/b)(1-b)\le1+a-2a^2\le9/8 .
\]
As $\mx V\le11/8$ and $(9/8)(11/8)<2$, \eqref{eq:waitbad}
requires $X=-v<0$ and hence $Y=w_*>0$. Let $\tau=q/s-1\in[0,1)$.
Using $h>1-b+(2-a-b)\tau$ yields
\begin{align*}
 g&\le bL_*+a(1-b)(w_*-v)-a(2-a-b)\tau v,\\
 g-as&\le L_*-aq+a\tau\big(s-(2-a-b)v\big)
       \le2\max(v,w_*)-aq .
\end{align*}
Indeed $s-(2-a-b)v=bw_*-(2-b)v\le w_*-v$. Since
$2\max(v,w_*)\le2+q\le2+(2-b)q$, this again contradicts
\eqref{eq:waitbad}. The other row follows by interchange.
\end{proof}

For Construction~\ref{con:large} the analogous assertion uses
the gain selected at the exit. For $M>1$ this gain lies between
zero and the signed value $\operatorname{clip}(V_j/Z_j)$,
including the endpoints. The expression inside the absolute
value in \eqref{eq:aim} is affine in $\lambda$. Once we have
the bound at the clipped ratio, any violation on the segment
therefore implies a violation at zero.
Appendix~\apref{sec:scalars} uses \eqref{eq:defect} to
restrict the remaining signs and proves the following statement.

\begin{lemma}\label{lem:scalar}
Under the scalar action of Construction~\ref{con:large},
\eqref{eq:aim} holds for either ambiguous row with $z=Z$ and $x=V$.
Both radii at $W$ using the history since the last start are
therefore at most $C$ in the original units.
\end{lemma}

These estimates cover the first successor of every switch.
Indeed, at an immediate switch of Construction~\ref{con:large}
we may use \eqref{eq:third} with $x_1=Z/D$, $x_2=V$ since
$\mx{Z/D}\le1$. At all other switches \eqref{eq:selection}
uses the one-observation set when its radius is small enough
and otherwise uses Lemma~\ref{lem:wait} or \ref{lem:scalar}.

\subsection{From the second successor to all later times}
Suppose the switch takes place at $V=x_t$ with $Z=D x_{t-1}$.
Thus for a delayed switch the current symbols $Z,V$ represent
$DV,W$ from \eqref{eq:shifted}. Both selected sets retain the
observation on $x_{t-1}$ and lie in translates of $[-D,D]^2$.
At each later time until the next restart we retain that
observation. Proposition~\ref{prop:reflect} gives
\begin{equation}\label{eq:late}
 \mx{x_j}\le 1+3D^2/M+3D\le P(D)
 \qquad (j\ge t+3,\ M\ge3/(2-q)).
\end{equation}
It remains to bound the second successor and the later states
with smaller $M$. We state precisely the three estimates whose
proofs require the coverings in Appendices~\apref{sec:sections}
and \apref{sec:terminal}.

For $4/3\le D\le2$ the threshold in \eqref{eq:late} may exceed
$D$. We use the widths at two successive observations. An
observation close to one endpoint of a prediction interval leaves
little room for two different evaluations there.

\begin{lemma}\label{lem:terminal}
Let $4/3\le D\le2$ and suppose Construction~\ref{con:intermediate}
switches at $t$. If the next restart is at $t'$ (possibly
infinite), then $\mx{x_j}\le P(D)$ for $t+2\le j\le t'$.
\end{lemma}

For $D\ge2$ the threshold is at most two. An observation made
outside the unit square therefore suffices for \eqref{eq:late}.
To bound the second successor we estimate how much the
predictions of a pair consistent with the next observation must
fall short of the endpoints of $B_i(Z,V)V$.

\begin{lemma}\label{lem:sections}
Let $D\ge2$ and $V=x_t$, $Z=D x_{t-1}$, $M=\mx Z$ at the
switch. Use compact convex row sets $D(c_i+E_i)$ containing
the true rows. Suppose one of the following holds.
\begin{itemize}
\item $M\le D$ and either \eqref{eq:sum} or \eqref{eq:capx}
holds with $\delta=\big||Z_1|-|Z_2|\big|$. Both $E_i=B_i(Z,V)$.
\item $M\ge D$ and $E_i\subseteq B_i(Z,V)$, with equality
whenever $\rad(B_i(Z,V)V)\le T$.
\end{itemize}
After centering at $V$ and imposing the new observation,
both prediction radii at $x_{t+1}$ are at most $C$.
\end{lemma}

At an immediate switch with $M<2$, only \eqref{eq:sum} can hold.
Then $2+2D<\on V\le2+4M$, so $2\le D<4$. This bounded range
allows one additional application of the width estimates.

\begin{lemma}\label{lem:departure}
At an immediate switch of Construction~\ref{con:large} with
$M<2$, $\mx{x_{t+3}}\le P(D)$ if no restart has occurred
strictly between the switch and that state.
\end{lemma}

Appendix~\apref{sec:sections} proves Lemma~\ref{lem:sections}.
Appendix~\apref{sec:terminal} proves Lemmas~\ref{lem:terminal}
and \ref{lem:departure}. The table lists the estimates through
the next restart, with $t$ the time of the first centering
action in each case. The last three rows concern
Construction~\ref{con:large}. In the four state columns,
unparenthesized references to Section~\ref{sec:continue}
denote lemmas.
\begin{center}
\begin{tabular}{@{}lllll@{}}
\toprule
Switch & $x_{t+1}$ & $x_{t+2}$ & $x_{t+3}$ & $x_{t+4},\ldots$\\
\midrule
Construction~\ref{con:intermediate} &
 \ref{lem:wait} & \apeqref{eq:mixedgoal} &
 \multicolumn{2}{l@{}}{\ref{lem:terminal}, domains 1--3 and \eqref{eq:late}}\\
Immediate, $M\ge2$ & \eqref{eq:third} & \ref{lem:sections} &
 \eqref{eq:late} & \eqref{eq:late}\\
Immediate, $M<2$ & \eqref{eq:third} & \ref{lem:sections} &
 \ref{lem:departure}, domain 4 & \eqref{eq:late} at $t+1$\\
Delayed & \ref{lem:scalar} & \ref{lem:sections} &
 \eqref{eq:late} & \eqref{eq:late}\\
\bottomrule
\end{tabular}
\end{center}
Domains 1--4 refer to \apeqref{eq:terminalgoal}. The first
column of bounds uses \eqref{eq:selection} whenever the controller
chooses between one observation and a longer history.

\begin{proof}[Proof of \eqref{eq:small} for $D\ge4/3$]
With Construction~\ref{con:intermediate} the bounds up to the
switch and on the first successor follow from Lemma~\ref{lem:wait}
and \eqref{eq:selection}. Lemma~\ref{lem:terminal} covers the
remaining times through the next restart.

With Construction~\ref{con:large} the exit state has norm at most
$1+2D$. If we delay, \eqref{eq:shifted} controls the next state
even if it requires a restart. For the first successor use
\eqref{eq:third} at an immediate switch, and \eqref{eq:selection}
with Lemma~\ref{lem:scalar} at a delayed switch. By
\eqref{eq:shifted} and \eqref{eq:selection} the two cases of
Lemma~\ref{lem:sections} apply respectively to the immediate
and delayed switches. They give the second
successor bound on centering. For $M\ge2$ use \eqref{eq:late}.
Otherwise the switch is immediate. Lemma~\ref{lem:departure}
covers $x_{t+3}$, and \eqref{eq:late} applies starting at $t+1$
for all states from $x_{t+4}$ since $D\mx{x_t}>D\ge2$.

Each argument applies for as long as the stated segment lasts.
The restarting state lies in the unit square, so the same proof
applies after any number of restarts, including a last segment of
infinite length. A segment that never switches is covered by the
initial bounds. This proves the all-time upper bound. The lower
bound is \eqref{eq:p3}.
\end{proof}

\subsection{A controller with bounded storage}
Discarding an observation can enlarge a prediction interval and
change its midpoint. For the block estimate \eqref{eq:reflected}
we must know that later rows are consistent with each interval
used to compute the earlier actions. Storing that interval along
with the observation suffices.

\begin{proposition}\label{prop:storage}
There is an optimal planar controller with at most ten half-planes
per row and a bounded number of additional real scalars. A version
of functional centering with the same storage bound has the peak
in \eqref{eq:bad}.
\end{proposition}

\begin{proof}
A strip for a row $a$ is a constraint $a x_j\in I$ with $I$ a
closed interval. The observation strip uses
$I=[y_{j,i}-1,y_{j,i}+1]$ in row $i$.

\noindent\textbf{Coefficient intervals.}
In Construction~\ref{con:correction} start with the entry box.
After each observation intersect the coordinate bounding box of
the current row set with the newest observation strip and, when
available, the preceding one. Use the resulting set for the next
action and the tests. The coordinate intervals are nested and
retain the true coefficients.

The bound \eqref{eq:clip} uses only that nesting and the newest
strip. Hence \eqref{eq:previous} and Lemma~\ref{lem:aux} apply.
The derivation of \eqref{eq:signed} uses both strips. In
\apeqref{eq:aligned} the support at $z$ uses the preceding
observation, and in \apeqref{eq:opposite} the two new endpoints
satisfy both observations. The remaining bounds of
Appendix~\apref{sec:interval} use the resulting inequalities
and radius bounds. Thus the same induction applies. Store the
preceding state and radii as well for \eqref{eq:orientation}--%
\eqref{eq:trigger}. In Proposition~\ref{prop:start} the only
estimates needed are \eqref{eq:clip} and \eqref{eq:hm}.
For $0<D<1/2$ one strip therefore suffices, including after a
nonzero optimal first action.

\noindent\textbf{At the switch.}
In Constructions~\ref{con:intermediate} and \ref{con:large}
keep at most the two latest observation strips per row before
the switch. Use these with the entry box whenever the selection
calls for the whole history. The pairs in Lemmas~\ref{lem:wait}
and \ref{lem:scalar} need explain only \eqref{eq:scale} and
\eqref{eq:scalar}, and the translation in \eqref{eq:shifted}
holds for every such pair. If one observation is selected, keep
its strip and its specified box, possibly translated. The chosen
box in each row stays fixed until a restart.

\noindent\textbf{Recording a prediction.}
Write $P_{i,j}$ for the row set at a centering action. On observing
$x_{j+1}$ append a strip on $x_j$ with interval
\begin{equation}\label{eq:stored}
 (P_{i,j}x_j)\cap[y_{j,i}-1,y_{j,i}+1].
\end{equation}
The strips kept at the switch enter the same chronological
list as the new strips. Whenever a fourth strip is appended,
discard the oldest one. Intersect the remaining strips with
the box fixed at the switch. The true row satisfies
\eqref{eq:stored}. At a restart discard the strips and restore
the original box.

For a block of at most four consecutive centering actions ending
at $l$ before a restart put, for each $k$ in the block,
\[
 \widehat P_{i,k}=\operatorname{conv}\bigcup_{j=k}^l P_{i,j}.
\]
Every set with $j>k$ in this union retains the strip recorded
at $k$, because $l-k\le3$. Thus
$\widehat P_{i,k}x_k=P_{i,k}x_k$. These enlarged row sets
are nested, lie in the fixed box and satisfy \eqref{eq:updates}.
On the block they give exactly the actions used.

At the switch time $t$, $P_{i,t+1}$ is the ordinary intersection
with the next observation since at most two strips were present.
This proves the estimates through $x_{t+2}$. For $x_{j+3}$ with
$j\ge t$ use the block $j,\ldots,j+2$ and include $j-1$ if
$j>t$. All sets at $j,j+1,j+2$ retain the observation on
$x_{j-1}$ as required in \eqref{eq:late}. For $j>t$ we also
have the centered prediction at $j-1$ needed in
Appendix~\apref{sec:terminal}. For $j=t$ the hull at $t$ still
satisfies the most recent observation. If only this observation
was selected in a row, the hull equals the selected set there.
These are precisely the alternatives used for
\apeqref{eq:terminalgoal}. Hence the estimates hold through
each restart. The box and the three strips require four and six
half-planes, respectively.

Finally, one may use \eqref{eq:stored} from rest with no switches
or restarts. The hull argument for blocks of three actions gives
Proposition~\ref{prop:passive}, and through time three the history
in \eqref{eq:loss} has lost no strip.
\end{proof}

The storage bound counts real numbers. Exact rational endpoints
may require increasing bit lengths. Propositions~\ref{prop:necessary}
and \ref{prop:start} give the asserted set of first actions since
all remaining optimal constructions start at zero. Together with
Sections~\ref{sec:reflect}--\ref{sec:coef} and the two switch
constructions this proves Theorem~\ref{thm:plane}.

\section{Peaks and determinants of consecutive states}\label{sec:minors}

A planar pair can be large in a direction transverse to the last
state. In dimension $n$ we can reserve a new row for each of $n$
successive directions. We prove the lower bound in
\eqref{eq:polynomial} this way. For the upper bound we choose a
row $d_t$ at each time with $d_t x_t=R_{t+1}-1$ and small
evaluations on earlier states. A determinant identity
then bounds the magnitude of the last state in each window of
$n+1$ transitions. With a different predictor, the same identity
gives a peak bound independent of $n$ when $a=nD$ is fixed.

\subsection{Prescribing one more row of the plant}\label{sec:cofactors}
We maximize the modulus of a minor over two families of index sets.
The unrestricted maximum controls the evaluation of a new row.
For the second maximum the index set must include every row already
assigned, so a row outside it is available for the next choice.

\begin{proof}[Proof of the lower bound in \eqref{eq:polynomial}]
Fix a controller. The outward first disturbance gives
$|x_{1,j}|\ge1$ in every coordinate. Write $X_t=[x_1,\ldots,x_t]$,
and let $B_t$ be its largest absolute minor of order $t$, with
$B_0=1$. At time $t$ let $I$ consist of the $t-1$ row indices of
$A$ already assigned. Every unassigned row will vanish on
$x_1,\ldots,x_{t-1}$. Let $M_t$ be the largest absolute $t$-row
minor of $X_t$ whose index set contains $I$. Initially $M_1=B_1$.
For $t<n$ each index outside a minor attaining $M_t$ is
available for assignment.

For $t>1$ and $B_{t-1}>0$, expand a minor attaining $B_t$ in its
last column. The cofactors, signed to give a positive determinant
and divided by $B_{t-1}$, give a row $v$ supported on those indices
with
\[
 \mx v\le1,\qquad v x_j=0\ (j<t),\qquad v x_t=B_t/B_{t-1}.
\]
At $t=1$ use $v_j=\sgn(x_{1,j})$, so $v x_1=\on{x_1}\ge B_1$.

If $t<n$, add an index $k$ outside a minor attaining $M_t$ and
choose row $k$ of $A$ to be $\pm Dv$. The coefficient of
$x_{t+1,k}$ in the enlarged determinant has magnitude $M_t$.
With the other unused rows zero on $x_t$, all other contributions
before noise are fixed by the action and the assigned rows.
Choose the row sign and the signs of $w_t$ to add to their
absolute contribution. Adding $k$ to $I$ gives
\begin{equation}\label{eq:grow}
 M_{t+1}\ge(1+D v x_t)M_t,\qquad
 M_{t+1}/B_t\ge D M_t/B_{t-1}.
\end{equation}
This also proves positivity of the minors used at each step.
At $t=1$ the other disturbance in the two-row determinant contributes
$|x_{1,k}|$, so
\[
 M_2/B_1\ge D\on{x_1}+1+1/B_1\ge nD+c(D).
\]
For $D\ge1$ use $\on{x_1}-n\ge B_1-1$ and
$D(B_1-1)+1/B_1\ge1$. Finally $M_n=B_n$. The last unused row
$\pm Dv$ and one disturbance give
$\mx{x_{n+1}}\ge1+D B_n/B_{n-1}$. Iteration of \eqref{eq:grow}
gives \eqref{eq:polynomial} on the lower side. Each assigned
row vanishes on all regressors on which zero had been prescribed,
so the completed matrix gives exactly this history.
\end{proof}

\subsection{An identity for a window of observations}
The next lemma isolates the linear algebra needed for two different
upper bounds. All indices are local to a window. In particular
$x_0$ can be any regressor.

\begin{lemma}\label{lem:window}
For rows $d_i\in\R^{1\times n}$ and columns $x_i\in\R^n$,
$0\le i\le n$, let $R_1,\ldots,R_{n+1}>0$. For $0\le j\le n$
let $W_j$ have rows $d_j,\ldots,d_n$ and set
\[
 Z_j=[x_{j+1}/R_{j+1},\ldots,x_n/R_n],\qquad
 p_j=(R_{j+1}\mathbf1_{\{i=j\}}-d_i x_j)_{i=j}^n .
\]
Then, with $Z_n$ empty,
\begin{equation}\label{eq:window}
 R_{n+1}=\sum_{j=0}^n\det[p_j,W_j Z_j].
\end{equation}
\end{lemma}
\begin{proof}
The square matrix $(d_i x_j)_{i,j=0}^n$ has rank at most $n$.
Change its columns in increasing order of $j$, replacing the
diagonal element in column $j$ by $R_{j+1}$ and all entries below
it by zero. The determinant change in this column is
\[
 (R_1\cdots R_j)\det[p_j,W_j[x_{j+1},\ldots,x_n]],
\]
since the preceding columns are already triangular. The initial
determinant is zero and the final one is $R_1\cdots R_{n+1}$.
Division by $R_1\cdots R_n$ gives \eqref{eq:window}.
\end{proof}

For the functional midpoint, the entries of $p_j$ are small by
consistency. A single extra observation can improve the term
with $j=0$. In Section~\ref{sec:horizon} we use this improvement
after switching from a finite policy to functional centering.

\begin{proof}[Proof of the upper bound in \eqref{eq:polynomial}]
Return to $R_t=\max(1,\mx{x_t})$. Choose a coordinate attaining
$\mx{x_{t+1}}$ and two feasible rows attaining the endpoints of
its prediction interval at $x_t$. Orient and scale their
half-difference to get $d_t$ with
\begin{equation}\label{eq:wits}
 \mx{d_t}\le D,\qquad d_t x_t=R_{t+1}-1,\qquad
 |d_t x_s|\le1\quad(t-n\le s<t).
\end{equation}
Here $F_{i,t}$ is the row set used for centering, with
\eqref{eq:row} restricted to the last $n$ completed transitions
in the short version. In the chosen coordinate $i$, \eqref{eq:two} gives
$0\le R_{t+1}-1\le\rad(F_{i,t}x_t)$. The right side is the
absolute evaluation of the unscaled half-difference.
Thus a scale in $[0,1]$ suffices,
including zero when the radius vanishes. The last inequalities
follow from \eqref{eq:pair} in either version.
For initial windows pad the history with zero states and rows.

Relabel any $n+1$ consecutive transitions as $0,\ldots,n$.
In \eqref{eq:window} we have $\mx{p_j}\le1$. With $k=n-j$,
factor
\[
 [p_j,W_j Z_j]=[p_j,W_j]\begin{pmatrix}1&0\\0&Z_j\end{pmatrix}.
\]
In the Cauchy--Binet expansion every nonzero term uses the first
index. The other $k$ indices can be chosen in $\binom nk$ ways.
The two minors have moduli at most $H_{k+1}D^k$ and $H_k$,
respectively. Summing proves the claimed polynomial bound.

In the term of order $n$, the determinant factors as
$\det[p_0,W_0]\det Z_0$. If for some nonzero $v$ all the rows
satisfy $|d_i v|\le1$, replace a column of $W_0$ corresponding
to a largest coordinate of $v$ by $W_0v$. The first determinant
changes in modulus by the factor $\mx v$. Now two columns are
bounded by one, giving the additional estimate
\begin{equation}\label{eq:reduced}
 |\det[p_0,W_0 Z_0]|\le H_{n+1}H_n D^{n-1}/\mx v .
\end{equation}
\end{proof}

\subsection{A bound with absolute comparison constants}
The bounds in \eqref{eq:polynomial} answer the fixed-dimensional question.
When $D=a/n$ with fixed $a>1$, the prior still allows unstable
plants in every dimension. The next result gives a bound on their
minimax peak independent of $n$ and locates the change of growth
when $a$ increases.

\begin{theorem}\label{thm:joint}
Put $a=nD$. For all $n\ge1$ and $D\ge0$, with absolute comparison
constants,
\begin{equation}\label{eq:joint}
 \log\gamma_n(D)\asymp
 \begin{cases}
 a,&0\le a\le1,\\
 a^2,&1\le a\le\sqrt n,\\
 n(1+\log(a/\sqrt n)),&a\ge\sqrt n .
 \end{cases}
\end{equation}
In particular for $a\ge\sqrt{en}$,
\begin{equation}\label{eq:largejoint}
 1+e^{-3n}\sqrt{n!}\,D^n\le\gamma_n(D)
 \le\sqrt n\,(n+1)^2(\sqrt n\,D)^n .
\end{equation}
\end{theorem}

To prove the upper bound we use the matrix of least Frobenius
norm consistent with the data. The sum of squared changes of
this matrix is bounded. In the expansion \eqref{eq:window} we
can use this information in every term. For $k\ge1$ put
$b_k(a)=(a/\sqrt k)^k$, $b_0(a)=1$ and
\[
 \mathcal B_n(a)=\sum_{k=0}^n(2k+1)b_k(a),\qquad
 \mathcal B_\infty(a)=\sum_{k=0}^\infty b_k(a).
\]
The infinite sum converges for all $a$ by the root test.

\begin{proposition}\label{prop:energy}
Let $M_t$ minimize the squared Frobenius norm among matrices with
rows in \eqref{eq:row}. The policy $u_t=-M_t x_t$ guarantees
\begin{equation}\label{eq:energy}
 \sup_t\mx{x_t}\le
 \min\{\sqrt n\,\mathcal B_n(a),\ 1+a \mathcal B_n(a),\ 1+a \mathcal B_\infty(a)\}.
\end{equation}
\end{proposition}
\begin{proof}
The minimizer is unique by strict convexity. Differentiating
along the segment from $M_t$ to any feasible $M$ gives
$\|M-M_t\|_F^2\le\|M\|_F^2-\|M_t\|_F^2$. Thus
\begin{equation}\label{eq:budget}
 r_t=\|M_{t+1}-M_t\|_F,\qquad \sum_{t\ge0}r_t^2\le\|A\|_F^2\le a^2.
\end{equation}
Row by row this also gives $\eu{A_i-M_{t,i}}\le\eu{A_i}\le a/\sqrt n$.
Let $z_t=x_t/\sqrt n$, $S_t=\eu{z_t}$ and $Q_t=\max(1,S_t)$.
Since $M_{t+1}$ explains the last observation,
\[
 z_{t+1}=(M_{t+1}-M_t)z_t+e_t,\qquad \eu{e_t}\le1 .
\]
Hence $S_{t+1}\le1+r_t S_t$ and $\mx{x_{t+1}}\le1+aS_t$.
The product of any $k$ distinct increments $r_t$ is at most
$b_k(a)$ by \eqref{eq:budget} and the arithmetic-geometric mean
inequality. Iteration gives $S_t\le \mathcal B_\infty(a)$.

To truncate at $n$ take $d_t=z_{t+1}^{\mathsf T}(M_{t+1}-M_t)/S_{t+1}$
for $S_{t+1}>1$ and $d_t=0$ otherwise. Then
\[
 \eu{d_t}\le r_t,\qquad |d_t z_t-Q_{t+1}|\le1,\qquad
 |d_t z_s|\le2\quad(s<t).
\]
The last bound holds because both estimates satisfy all earlier
slabs. Apply \eqref{eq:window} to $z_t,Q_t$ on a window, padding
by zeros as needed. For $k=n-j$ the first column has absolute
sum at most $2k+1$. In its cofactor expansion, each $k$-row minor
of the remaining product is bounded by the product of the $k$
row norms and $k$ normalized column norms. This follows from
Cauchy--Binet and Cauchy--Schwarz on the minors of the factors,
then the Gram determinant bound. The column norms are at most
one, so each cofactor is bounded by $b_k(a)$. This gives
$Q_{n+1}\le \mathcal B_n(a)$ in local indices and proves \eqref{eq:energy}.
\end{proof}

\subsection{Lower bounds at the appropriate dimension}
For the converse, the analogue of having a budget for the squared
increments is to retain many possible matrix completions. We use
Gaussian measure on a subspace of matrices to quantify the choices
left after specifying their action on successive orthogonal
directions. The proof in Appendix~\apref{sec:dimension} uses
log-concavity of Gaussian marginals on convex sets
\cite[Theorem~6]{Prekopa}. We fix the feedback first and use
Gaussian measure only to select a deterministic matrix.

\begin{proposition}\label{prop:gauss}
For every $n\ge1$ and $D\ge0$,
\begin{equation}\label{eq:gauss}
 \gamma_n(D)\ge1+e^{-3n}\sqrt{n!}\,D^n .
\end{equation}
\end{proposition}

For $a$ appreciably smaller than $\sqrt n$, it is more effective to
use \eqref{eq:gauss} on averages of groups of coordinates. Their
dynamics have a larger entry bound with the same disturbance bound.

\begin{lemma}\label{lem:group}
If $1\le k\le n$ and $m=\lfloor n/k\rfloor$, then
$\gamma_n(D)\ge\gamma_k(mD)$.
\end{lemma}
\begin{proof}
Choose disjoint groups $G_1,\ldots,G_k$ of $m$ coordinates.
For a plant $B$ with entry bound $mD$ in dimension $k$, put
\[
 A_{G_i,G_j}=(B_{ij}/m)\one\one^{\mathsf T},\qquad
 w_{t,r}=\bar w_{t,i}\quad(r\in G_i),
\]
where $\bar w_t$ is the disturbance in dimension $k$. Set all
other entries and disturbances to zero. The group averages satisfy
\begin{align*}
 \bar x_{t+1}&=B\bar x_t+\bar u_t+\bar w_t,\\
 x_{t+1,r}-\bar x_{t+1,i}&=u_{t,r}-\bar u_{t,i}\quad(r\in G_i).
\end{align*}
Unused coordinates satisfy $x_{t+1,r}=u_{t,r}$.
From rest the controller can thus reconstruct the full history
from the average history and its own past actions.
It induces a causal policy in dimension $k$. Taking worst cases
and then infima gives the claim since $\mx{\bar x_t}\le\mx{x_t}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:joint}]
Lemma~\ref{lem:group} with $k=1$ and $m=n$ gives
$\gamma_n(D)\ge\gamma_1(nD)=1+a$.
For general $k$, Lemma~\ref{lem:group}, \eqref{eq:gauss},
$m\ge n/(2k)$ and $k!\ge(k/e)^k$ give
\begin{equation}\label{eq:envelope}
 \gamma_n(D)\ge1+\max_{1\le k\le n} b_k(ca),\qquad
 c=e^{-7/2}/2 .
\end{equation}
For $a\le1$ the upper bound $1+a\mathcal B_\infty(1)$ suffices.
For $1\le a\le\sqrt n$ choose $k=\lfloor c^2a^2/e\rfloor$
if $c^2a^2/e\ge2$. Then $\log b_k(ca)\ge k/2\ge c^2a^2/(4e)$.
In the remaining bounded interval use $\gamma_n(D)\ge1+a$.
For the upper estimate, the maximum of $t\log(a/\sqrt t)$ over
$t>0$ is $a^2/(2e)$, and $b_k(a)\le e^{-k/2}$ for $k\ge ea^2$.
By \eqref{eq:energy},
\begin{equation}\label{eq:infinite}
 \log\gamma_n(D)\le a^2/(2e)+O(\log(1+a))\qquad(a\ge1).
\end{equation}

For $a\ge\sqrt n$ the result at $\sqrt n$ and monotonicity in
$D$ give a lower bound of order $n$ for the logarithm. Also
\eqref{eq:gauss} gives $n\log(a/\sqrt n)-7n/2$. Together they
give the lower bound in \eqref{eq:joint}. For the upper bound
use \eqref{eq:infinite} through $\sqrt{en}$. Beyond that point
$b_k(a)$ increases for $0\le k\le n$, so
$\gamma_n(D)\le\sqrt n\,(n+1)^2(a/\sqrt n)^n$ by
\eqref{eq:energy}. This proves \eqref{eq:largejoint} as well.
\end{proof}

\section{A finite game for the leading coefficient}\label{sec:horizon}

For a fixed dimension the bounds in \eqref{eq:polynomial} do not
yet imply that $\gamma_n(D)/D^n$ has a limit. We compare
$\gamma_n(D)$ to the value for $n(n+1)+3$ transitions. Our
all-time controller can leave the finite policy before its
horizon. It switches permanently once the current prediction
uncertainty is small and an earlier state is large enough to use
\eqref{eq:reduced} in every later window.

\subsection{Attainment and the information state}\label{sec:value}
We first justify the use of an optimal finite policy and describe
the corresponding all-time choice. Let $F=\prod_i F_i$ be a
product of nonempty compact convex row sets inside the prior,
and let $x$ be the observed state. The information state is
$(F,x)$. For the next observation $y$ put
\[
 Y(F,x)=\prod_i(F_i x+[-1,1]),\qquad
 F(y,x)=\prod_i\{a\in F_i:|a x-y_i|\le1\}.
\]
The controller chooses $u$ before observing $y\in Y(F,x)$.
The successor is $(F(y,x),u+y)$. For a finite history from rest
with the full prior, choose one row per final set in \eqref{eq:row}.
For an infinite history use the nested intersections as in
Section~\ref{sec:plane}. In either case the resulting matrix $A$
and $w_s=y_s-Ax_s$ realize the history. Define
\begin{align}
 \vseq_0(F,x)&=\mx x,\notag\\
 \vseq_{k+1}(F,x)&=\max\left\{\mx x,\
  \min_{u\in\R^n}\ \max_{y\in Y(F,x)}
        \vseq_k(F(y,x),u+y)\right\}.\label{eq:bellman}
\end{align}
The posterior $F(y,x)$ can be discontinuous even along feasible
histories, as in Section~\ref{sec:fourth}. To prove continuity of
the finite values we can vary the observation in the inner maximum
when a slab is tangent to a row set.

\begin{theorem}\label{thm:selector}
The extrema in \eqref{eq:bellman} are attained. The $k$-transition
values $\vseq_k$ are continuous in $x$ and in the row sets with
their Hausdorff metric. They increase to the finite all-time value
$\vseq_\infty$ from $(F,x)$. For $L\ge\vseq_\infty(F,x)$ the
actions admitting a continuation with peak at most $L$ form the
nonempty compact set
\begin{equation}\label{eq:choices}
 \bigcap_{k\ge0}
 \left\{u:\ \max_{y\in Y(F,x)}\vseq_k(F(y,x),u+y)\le L\right\}.
\end{equation}
Taking its lexicographically least action at
$L=\vseq_\infty(F,x)$ gives stationary optimal feedback in
the information state.
\end{theorem}

\begin{proof}
The finite values are monotone in $k$ and in each row set under
inclusion, by inclusion of possible plays. We justify the recursion
by induction, starting with $\vseq_0$. Suppose $\vseq_k$ is
continuous and consider the inner maximum in \eqref{eq:bellman}
as a function of $(F,x,u)$.

\noindent\textbf{Upper limit.}
Along a convergent sequence of arguments the observations are
locally bounded. We can take a subsequence on which the observations
and all posterior row sets converge. Indeed, nonempty compact
subsets of a compact box form a compact space for the Hausdorff
metric, as follows by taking uniformly convergent subsequences of
their distance functions. The limiting sets are convex and lie
inside the limiting observation's posterior by closedness of the
slab inequalities. By continuity and monotonicity of $\vseq_k$
the limiting cost is at most the cost at that posterior. This
gives both attainment and upper semicontinuity.

\noindent\textbf{Lower limit.}
Fix $y\in Y(F,x)$ and suppose $F^{(j)}\to F$, $x^{(j)}\to x$.
We choose $y^{(j)}\to y$ so the posteriors converge, row by row.
If $|a_0x-y_i|<1$ for some $a_0\in F_i$, keep $y_i$ fixed.
Mixing every point of the limiting posterior with $a_0$ by the
same small positive weight gives uniform slack. Approximation
in $F_i^{(j)}$ preserves the slab inequality for large $j$, and
the weight can be arbitrarily small. Otherwise convexity implies
that all posterior evaluations equal $y_i+\sigma$ for the same
$\sigma\in\{1,-1\}$. Use $y_i^{(j)}=y_i+\sigma\epsilon_j$ where
$\epsilon_j\downarrow0$ dominates the evaluation error from
nearest-point approximation and replacement of $x$ by $x^{(j)}$.
Every such approximant then satisfies the new slab inequality
for large $j$. In both cases the reverse inclusion in the limit
follows from closedness. Thus the inner maximum is continuous.

\noindent\textbf{Optimal actions.}
The cost at $u=0$ is locally bounded and the cost at $u$ is
at least $\mx u-\mx y$ for every attainable $y$. We can therefore
minimize locally over a fixed compact ball. This proves attainment
and continuity at the next horizon. Backward induction gives the
game values, in particular $V_k$ at rest with the full prior.

For finiteness put $b=\max(1,\mx x)$. Treat $x/b$ as a first
disturbance from rest with the full prior and scale the resulting
functional midpoint actions by $b$. Future divided disturbances
are admissible. By the upper bound of \eqref{eq:polynomial} this
gives an all-time bound $b\poly_n(D)$, also for $n=1$ by the same
expansion. The sets in \eqref{eq:choices} are nonempty, compact
and nested by \eqref{eq:bellman}. Every action in their intersection
has successors with limiting value at most $L$. Taking the action
at each state's own limiting value therefore keeps that value
nonincreasing. This proves optimality since each finite value is
a lower bound. An action outside \eqref{eq:choices} fails a finite
constraint, proving the characterization.
\end{proof}

For arbitrary $D$ the convergence has a quantitative estimate.
For integers $m\ge1$ one has
\begin{equation}\label{eq:modulus}
 0\le V_{m^n}^{-1}-\gamma_n(D)^{-1}\le2nD/m .
\end{equation}
Appendix~\apref{sec:accuracy} proves \eqref{eq:modulus} by reusing
a finite history when the state returns to a previously visited
cell. Theorem~\apref{thm:grid} compares $\gamma_n(D)$ with
a lattice game for every real $D\ge0$ and mesh $h>0$, retaining
the entire box of real matrices. A peak cap leaves only finitely
many states, actions and observation slabs to consider. For
rational $D,h$ the resulting finite game is solvable by rational
operations.

\subsection{Comparing a fixed horizon with all time}
In the limit $D\to\infty$ the horizon in \eqref{eq:modulus}
would have to grow for that estimate to give small relative
error. Instead we keep the horizon fixed and change the feedback
as soon as the observed states allow a permanent switch.

\begin{theorem}\label{thm:horizon}
Fix $n\ge2$, $N=n(n+1)+3$ and $K=4H_{n+1}H_n$. For every
sufficiently large $D$,
\begin{equation}\label{eq:horizon}
 V_N(D)\le\gamma_n(D)\le(1+K/D)V_N(D).
\end{equation}
If at this $D$ some optimal $N$-step policy starts with
$\mx{u_0}\le1$ or $\mx{u_0}\ge1+K/D$, then
$\gamma_n(D)=V_N(D)$. Unconditionally the common limit
\begin{equation}\label{eq:algebraic}
 c_n^*=\lim_{D\to\infty}V_N(D)/D^n
      =\lim_{D\to\infty}\gamma_n(D)/D^n
\end{equation}
exists and is a real algebraic number computable in principle
from $n$.
\end{theorem}

Even when $\gamma_n=V_N$, a given optimal finite policy may
have to be changed before time $N$. For example, take $n=2$,
$D\ge2$ and $N=9$. Follow Construction~\ref{con:large} except
on the all-zero history through $x_{N-1}$, where we set
$u_{N-1}=(P(D)-1)e_1$. This policy still guarantees $P(D)$
through $x_N$, hence is optimal by \eqref{eq:small}. But it
allows $x_N=P(D)e_1$ with the entire prior still feasible.
For every next action the worst next norm is then at least
$1+DP(D)>P(D)$.

The switch requires two estimates. The current regressor controls
the first $n$ successors. A single older one will control the
remaining infinite sequence of windows.

\begin{lemma}\label{lem:stop}
With $K$ as in Theorem~\ref{thm:horizon} and $D$ sufficiently
large, consider a feasible history through $x_s$, indexed from
the start of the current segment. Suppose $\mx{x_t}\ge K/D$
for some $t<s$ and
\begin{equation}\label{eq:rstar}
 r_s=\max\{|d x_s|:\mx d\le D,\ |d x_j|\le1\ (j<s)\}
       \le\eta D,\qquad \eta=1/(4n^{n-1}).
\end{equation}
At each $i\ge s$ center predictions using \eqref{eq:row} for
all $0\le j<i$ in this segment, with its initial transition and
the actual states and actions thereafter. Use the unit disturbance
bound throughout. Then $\mx{x_i}\le D^n$ for every $i>s$.
\end{lemma}
\begin{proof}
By \eqref{eq:pair} the first successor has norm at most $1+r_s$.
For the next $n-1$ transitions use $R_{i+1}\le1+nD R_i$.
The bound through $x_{s+n}$ after the switch is therefore at most
$\eta n^{n-1}D^n+O_n(D^{n-1})$. In any window of $n+1$
transitions beginning at or after $s$, the two rows defining
each witness in \eqref{eq:wits} still explain the same observation
on $x_t$. Thus $|d_i x_t|\le1$ however far back $t$ lies.
By \eqref{eq:reduced}
the term of degree $n$ in the window bound is at most
$H_{n+1}H_n D^{n-1}/\mx{x_t}\le D^n/4$. The other terms in
\eqref{eq:window} total $O_n(D^{n-1})$ in modulus, uniformly
over windows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:horizon}]
We show that the switch must become available quickly once a state
of norm at least $K/D$ has occurred. The size of the first
action determines whether we need the factor $1+K/D$.

\noindent\textbf{Step 1. Waiting time.}
On a history through $x_N$ of peak at most $2\poly_n(D)$, let $B_s$
be the largest absolute determinant of $n$ columns chosen from
the $x_j$ for $j<s$ and the $e_i/D$. In a maximizing basis,
Cramer's rule bounds each coordinate of $x_s$ by $B_{s+1}/B_s$
in modulus. Every row in \eqref{eq:rstar} evaluates these basis
vectors within $[-1,1]$. Thus
\[
 r_s\le n B_{s+1}/B_s,\qquad
 D^{-n}\le B_s\le n!(2\poly_n(D))^n\quad(s\le N+1).
\]
If $r_s>\eta D$ for $m=n(n+1)+1$ consecutive indices through $N$,
then
\[
 D^{-n}(\eta D/n)^m\le n!(2\poly_n(D))^n .
\]
The exponents of $D$ are $n^2+1$ and $n^2$. This is impossible
for large $D$. In particular if $t=1$ or $2$ is a time with
$\mx{x_t}\ge K/D$, there is a first $t<s\le N$ satisfying
\eqref{eq:rstar}. The test uses only states through $x_s$.

\noindent\textbf{Step 2. The first action.}
By Theorem~\ref{thm:selector} take an optimal $N$-step policy
with first action $u_0$. We have $D^n\le V_N(D)\le\poly_n(D)$
by \eqref{eq:polynomial}. Once a local time $t=1$ or $2$ qualifies,
we follow the current policy only until the first $s>t$ passing
\eqref{eq:rstar}. From $s$ onwards we use Lemma~\ref{lem:stop}.
Step~1 applies to the prefix since we can complete it to time
$N$ under the current policy.

If $\mx{u_0}\ge1+K/D$, then $\mx{x_1}\ge K/D$. We use the given
policy until the switch, keeping the peak at most $V_N(D)$.

For $\mx{u_0}\le1$, every vector of norm below $K/D\le1$ can
play the role of $x_1$ after signing its components to agree
with $u_0$. Indeed in these coordinates $\mx{x_1-u_0}\le1$.
Start with $u_0$. Until a state first reaches the threshold $K/D$,
restart at each new state below it. For a restart at $v$ choose
a diagonal sign matrix $S$ with $\mx{Sv-u_0}\le1$. Use
$(0,Sv)$ as the initial history, with the virtual action $u_0$.
This transition imposes no restriction on the plant. In these
coordinates the plant is $SAS$ and the disturbances are $Sw_j$.
Transform each prescribed action back by $S$.

If the threshold is never reached, the peak is at most $K/D$.
Otherwise the first crossing occurs at local time one or two.
From then on keep these coordinates and this segment's data,
including after the switch, with no further restarts. The peak is
again at most $V_N(D)$.

For $1<\mx{u_0}<1+K/D$, scale the finite policy by $\rho=1+K/D$.
Until the switch feed it $x_j/\rho$ and multiply its actions by
$\rho$, including the first. Then
$\mx{x_1}\ge\rho\mx{u_0}-1>K/D$. Since the divided disturbances
are admissible, a full run of this scaled policy through $N$
would have peak at most $\rho V_N(D)\le2\poly_n(D)$.
Use the actual states for \eqref{eq:rstar}. From the switch
on, use the undivided observations and unit noise bound, including
for the pre-switch data. This gives \eqref{eq:horizon}.
If either of the first two cases is available for some optimal
finite policy, we have proved $\gamma_n(D)=V_N(D)$.

\noindent\textbf{Step 3. A real algebraic limit.}
For $D,L\ge0$ and $x_0=0$ let $\mathcal H(A)$ abbreviate
$|A_{ij}|\le D$ for all entries and
$\mx{x_{t+1}-u_t-Ax_t}\le1$ for $0\le t<N$.
The assertion $V_N(D)\le L$ is equivalent to
\begin{equation}\label{eq:quantifiers}
 \exists u_0\,\forall x_1\ \cdots\
 \exists u_{N-1}\,\forall x_N\,\forall A\quad
 \left(\mathcal H(A)\ \Longrightarrow\
 \max_{1\le j\le N}\mx{x_j}\le L\right).
\end{equation}
Each action depends on the previous states. The plant is tested
against the entire path and is hidden from those choices.
Infeasible paths impose no condition. On a feasible path the
same $A$ explains every transition, with $w_t=x_{t+1}-Ax_t-u_t$.
Attainment justifies the weak inequality.

Effective real quantifier elimination
\cite[Theorems~2.1 and~2.27]{Basu} converts a first-order
formula of polynomial sign conditions into a quantifier-free
formula over the same rational coefficient field. Applied to
\eqref{eq:quantifiers} and minimality of $L$, it gives a
semialgebraic graph for $V_N(D)/D^n$ on $D>0$.
This function is bounded for $D\ge1$ by \eqref{eq:polynomial}.
Its superlevel sets at rational levels are finite unions of points
and intervals by univariate sign tests. Distinct upper and lower
limits at infinity would contradict this at an intermediate
rational level. The unique limit is definable over the rationals
by the definition of convergence. An isolated point of a
univariate sign condition has to be a root of a nonzero polynomial
in that condition. This proves algebraicity and effective
specifiability. Equation \eqref{eq:horizon} gives
\eqref{eq:algebraic} without any first-action assumption.
\end{proof}

\section{The leading term from a single determinant}\label{sec:leading}

For functional centering we bounded the $j=0$ term of
\eqref{eq:window} by $H_{n+1}H_n D^n$. The rows and states
used there belong to
the same trajectory. We now exploit this dependence. The resulting
upper bound matches a lower construction in dimension three.

\begin{proposition}\label{prop:augment}
For each fixed $n\ge2$,
\begin{equation}\label{eq:sharpupper}
 \gamma_n(D)\le\tfrac12 H_{n+1}D^n+O_n(D^{n-1})
 \qquad(D\to\infty).
\end{equation}
\end{proposition}

The controller has two phases. It first predicts using linear
combinations of observations with individual coefficient bounds.
Once $n$ successive normalized regressors have determinant bounded
away from zero it switches permanently to functional centering.
For sufficiently large $D$ we need only consider windows of
$n+1$ transitions with $R_{n+1}\ge D^n$ in local indices.
Lemma~\ref{lem:where} locates the switch at time $n$ or $n-1$
in each such window. The two times give different ways of
bounding the determinant in \eqref{eq:augment}.

\subsection{Prediction with bounded coefficients}
Write $p_t=-u_t$, so $y_t=x_{t+1}+p_t$. The following constants
depend only on $n$. We use them for sufficiently large $D$ and
all implied constants below depend only on $n$.
\begin{align*}
 L&=n+1,\quad U=L^n,\quad B=n!\,U^n,\quad J=4(n+1)(n!)^2,\quad K_0=2J,\\
 \alpha&=\max\{8nB,2JL^{n+2}\},\qquad
 \delta=\min\left\{\frac1{2(1+nK_0)n!},\frac1{4(n+1)n!}\right\}.
\end{align*}

\begin{construction}\label{con:pred}
Pad the past by zero states, controls and disturbances. At the first time $t$
at which
\[
 \big|\det[x_{t-n+1}/R_{t-n+1},\ldots,x_t/R_t]\big|\ge\delta
\]
switch to $K^{\rm f}$ at $t$ using all past data, and continue
with this rule forever.

Before the switch, call a time with $\mx{x_t}\le K_0/D$ a reset
and take $p_t=0$ there. Otherwise let $I_t$ consist of the indices
$t-n-1\le j<t$ strictly after the latest reset. Take a minimizer
of
\begin{equation}\label{eq:cap}
 \min_{|\lambda_j|\le\alpha D^{t-j}}
 \left\{D\left\|x_t-\sum_{j\in I_t}\lambda_jx_j\right\|_1
              +\sum_{j\in I_t}|\lambda_j|\right\},
\end{equation}
and set $p_t=\sum_{j\in I_t}\lambda_j y_j$.
\end{construction}

The minimum exists on a compact box and bounds $\mx{Ax_t-p_t}$
by \eqref{eq:model}. Compare with zero coefficients before the
switch. From the switch onwards, \eqref{eq:two} and \eqref{eq:pair}
bound the prediction error by the radius, at most $nD\mx{x_t}$.
Thus at all times
\begin{equation}\label{eq:growth}
 R_{t+1}\le1+nD\mx{x_t}\le LD R_t .
\end{equation}
The dual of \eqref{eq:cap} gives a replacement for
\eqref{eq:wits} before the switch. We use $I_i=\varnothing$
at resets.

\begin{lemma}\label{lem:capped}
There are rows $d_i$ with $\mx{d_i}\le D$, $d_i x_i=R_{i+1}-1$
and, before the switch,
\begin{equation}\label{eq:capwit}
 |d_i x_j|\le1+\frac{R_{i+1}}{\alpha D^{i-j}}
 \qquad (j\in I_i).
\end{equation}
From the switch onwards $d_i$ can be taken as a scaled
half-difference of feasible rows with $|d_i x_j|\le1$ for
every $j<i$.
\end{lemma}
\begin{proof}
After switching apply \eqref{eq:wits} with full history.
At a reset use $R_{i+1}-1\le D\on{x_i}$ and scale a maximizing
row. At other times linear programming duality gives the value
of \eqref{eq:cap} as
\[
 \max_{\mx d\le D}\left\{
 d x_i-\sum_{j\in I_i}\alpha D^{i-j}(|d x_j|-1)_+\right\}.
\]
Indeed $D\|\cdot\|_1$ is the support of the row box, and minimizing
$|\lambda_j|-\lambda_j d x_j$ over the allowed interval gives the
negative penalty. The primal is feasible and bounded below.
At a maximizer $d x_i$ dominates both $R_{i+1}-1$ and the sum
of penalties. Scale down to equality in the first bound, using
zero if $R_{i+1}=1$. By convexity each penalty decreases at
least proportionally, proving \eqref{eq:capwit}.
\end{proof}

\subsection{Locating the switch}
Relabel any $n+1$ consecutive transitions as $0,\ldots,n$.
Here $x_0$ is local to the window. We will need to control the
dependence of the early predictions on states outside it.

\begin{lemma}\label{lem:where}
For all sufficiently large $D$ depending only on $n$, if
$R_{n+1}\ge D^n$, then the switch in Construction~\ref{con:pred}
occurs at local time $n-1$ or $n$. Every prediction from time
zero strictly before this switch uses only indices $j\ge0$,
and $p_0=0$.
\end{lemma}
\begin{proof}
We will first locate a large minor, then a small preceding
regressor. Together they determine the possible switch times.

\noindent\textbf{Step 1. The normalized minors.}
By \eqref{eq:growth},
\begin{equation}\label{eq:back}
 R_{i+1}\ge D^i/L^{n-i}\qquad(0\le i\le n).
\end{equation}
Thus $\mx{x_j}>K_0/D$ for $1\le j\le n$ when $D$ is large.
For $j=1$ use $R_2\le1+nD\mx{x_1}$. Write $W$ for the matrix
with rows $d_0,\ldots,d_n$ from Lemma~\ref{lem:capped}, and put
\[
 V=[x_1/R_1,\ldots,x_n/R_n],\qquad
 T_{ij}=D^{i-j}\frac{d_i x_j}{R_{i+1}}
 \quad(0\le i\le n,\ 1\le j\le n).
\]
For $i<j$, \eqref{eq:growth} gives
$|T_{ij}|\le nL^{j-i-1}\le U$. The diagonal entries differ from
one by at most $U/D$. For $1\le j<i\le n$ before the switch,
$j\in I_i$ since the window contains no reset from $1$ to $i$.
Thus \eqref{eq:capwit} applies. At and after the switch the full
history gives $|d_i x_j|\le1$ instead. In either case
\eqref{eq:back} gives $|T_{ij}|\le U D^{-j}+1/\alpha$.

Use $T^i,W^i$ for the matrices obtained by deleting row $i$.
Compare $T^0$ with the unit upper triangular matrix having the
same entries above the diagonal. Telescoping the products in
the determinant gives
\[
 |\det T^0-1|\le n\,n!\,U^{n-1}(U/D+1/\alpha)<1/2.
\]
All maximal minors of $T$ have modulus at most $B$. Factoring
the row and column scalings gives
\[
 |\det T^i|=D^{-i}|\det W^i|\,|\det V|\,R_{i+1}/R_{n+1}.
\]
In particular
\begin{equation}\label{eq:ratios}
 |\det W^0|\,|\det V| R_1\ge R_{n+1}/2,\qquad
 |\det W^i|\le 2B D^i\frac{R_1}{R_{i+1}}|\det W^0|.
\end{equation}

\noindent\textbf{Step 2. A small preceding state.}
If $\mx{x_0}\le K_0/D$, then $R_1\le1+nK_0$. Since
$|\det V|\le n!$ and $|\det W^i|\le n!D^n$, \eqref{eq:ratios}
implies
\begin{equation}\label{eq:big}
 |\det V|\ge\delta,\qquad\max_i|\det W^i|\ge\delta D^n .
\end{equation}
Otherwise consider $1\le i\le n$. Before the switch we have
$0\in I_i$ since there is no reset from $0$ through $i$.
At and after the switch, $|d_i x_0|\le1$ by the full history.
Expand the zero determinant of $[Wx_0,W]$ on its first column.
Its first entry is $R_1-1$. Using \eqref{eq:capwit} for the
pre-switch indices and applying \eqref{eq:ratios} gives
\[
 R_1|\det W^0|\le\sum_i|\det W^i|+
      (2nB/\alpha)R_1|\det W^0|.
\]
It follows that $\max_i|\det W^i|\,|\det V|\ge D^n/[4(n+1)]$,
again giving \eqref{eq:big}.

In this latter case we claim $\mx{x_{-1}}\le K_0/D$. If this fails,
then $-1\in I_i$ at every pre-switch time $0\le i\le n$,
since $i+1\le n+1$ and there is no intervening reset.
For the other indices $|d_i x_{-1}|\le1$ by the full history.
With $R_0\le LD\mx{x_{-1}}$, \eqref{eq:growth} and
\eqref{eq:capwit} we obtain
\[
 \mx{Wx_{-1}}\le1+(L^{n+2}/\alpha)D\mx{x_{-1}} .
\]
Choose $i$ maximizing $|\det W^i|$. By cofactors and
$|\det(W^i/D)|\ge1/[4(n+1)n!]$, the maximum absolute row sum
of $(W^i/D)^{-1}$ is at most $J$. Consequently
$D\mx{x_{-1}}\le J+\tfrac12D\mx{x_{-1}}$, contrary to $K_0=2J$.

\noindent\textbf{Step 3. Timing.}
By \eqref{eq:big} the switch occurs by time $n$. Every witness
strictly after it evaluates the $n$ normalized columns used at
the switch within $[-1,1]$. Its maximum norm is therefore at
most $n!/\delta$ by cofactors. If two such rows occurred among
the $n+1$ rows of $W$, every maximal minor would contain at
least one bounded row, giving $\max_i|\det W^i|=O_n(D^{n-1})$.
This contradicts \eqref{eq:big}. The switch thus occurs at
$n-1$ or $n$. Step~2 now gives a reset at $0$ or $-1$.
In the latter case $I_0$ is empty, which also gives $p_0=0$.
\end{proof}

\subsection{Two bounds from an augmented determinant}
In the window of Lemma~\ref{lem:where}, the final row $d_n$
of $W$ is a scaled half-difference by Lemma~\ref{lem:capped}.
Projection on $d_n$ reduces the order of every earlier control term.
The remaining terms involve one disturbance and the characteristic
polynomial of a single feasible matrix.

\begin{proof}[Proof of Proposition~\ref{prop:augment}]
The switch time determines which plants we must consider
when expanding the state recursion. Suppose $R_{n+1}\ge D^n$
and put $d=d_n$. We have
$|d x_j|\le1$ for $0\le j<n$. If the switch occurs at $n$,
let $A$ be any plant consistent through $x_n$ and put
$\widetilde x_n=x_n$. If the switch occurs at $n-1$, take any
plant consistent through $x_{n-1}$ and use
$\widetilde x_n=A x_{n-1}$. In this auxiliary last transition
alone set $p_{n-1}=w_{n-1}=0$. All earlier noises explain the
actual observations for the chosen $A$.

\noindent\textbf{Step 1. Projected controls.}
By Lemma~\ref{lem:where} the recursion for the predictions in
\eqref{eq:cap} starts with $p_0=0$ and has the form
\[
 p_s=\sum_{j=0}^{s-1}\lambda_{s,j}(x_{j+1}+p_j)
     =\sum_{l=1}^s c_{s,l}x_l,\qquad
 |c_{s,l}|=O_n(D^{s+1-l}).
\]
This follows by induction from $|\lambda_{s,j}|\le\alpha D^{s-j}$,
with unused coefficients zero. For $l\ge1$, $k\ge0$,
$k+l\le n-1$, we have
\begin{equation}\label{eq:low}
 d A^k x_l=O_n(D^{k+l-1}).
\end{equation}
For $k=0$ use $|d x_l|\le1$. In the induction substitute
$A x_l=x_{l+1}+p_l-w_l$. The first term satisfies the bound
at $k-1,l+1$, every term $c_{l,j}d A^{k-1}x_j$ has order at
most $D^{l+1-j+k-1+j-1}$, and the noise term is $O_n(D^k)$.
This proves \eqref{eq:low}, whence
\[
 d A^k p_s=O_n(D^{k+s})\qquad(k+s\le n-1).
\]

\noindent\textbf{Step 2. The term of degree $n$.}
Write $\det(tI-A)=\sum_{q=0}^n b_qt^{n-q}$ with $b_0=1$
and put $B_m=\sum_{q=0}^m b_q A^{m-q}$. Expanding the state
recursion and cancelling the coefficient of $x_0$ by
Cayley--Hamilton gives
\[
 \widetilde x_n+\sum_{q=1}^n b_q x_{n-q}
      =\sum_{s=0}^{n-1}B_{n-1-s}(w_s-p_s).
\]
The adjugate identity for $tI-A$ gives
$B_{n-1}=(-1)^{n-1}\adj A$. Since $b_q=O_n(D^q)$,
multiplication by $d$ leaves terms of order at most $D^{n-1}$
from $1\le q<n$ on the left, all controls on the right by
Step~1, and all noises with $s\ge1$. Hence
\begin{equation}\label{eq:augment}
 d\widetilde x_n=(-1)^n
 \det\begin{pmatrix} A&w_0\\ d&-d x_0\end{pmatrix}
            +O_n(D^{n-1}).
\end{equation}
Indeed the determinant equals
$-(\det A)d x_0-d(\adj A)w_0$. The estimate is uniform over
the indicated plants and histories.

\noindent\textbf{Step 3. The two switch times.}
At a switch at $n$, take the pair in row $i$ from which
$d=d_n$ was obtained. Choose its midpoint as row $A_i$ and
choose the other rows independently from their feasible sets.
Convexity gives feasibility of both $A_i\pm d$, since the
scaling lies in $[0,1]$. Replace row $i$ and the last row of
\eqref{eq:augment} by their sum and difference.
The absolute determinant doubles. Each of the first $n$ columns
is still bounded entrywise by $D$. The last column is bounded by
one since $w_{0,i}\mp d x_0$ are admissible disturbances. Thus
\[
 R_{n+1}-1=d x_n\le(H_{n+1}/2)D^n+O_n(D^{n-1}).
\]

At a switch at $n-1$, $d_n$ occurs strictly after the switch.
Thus $\mx d\le n!/\delta$ by the cofactor estimate in Step~3
of the proof of Lemma~\ref{lem:where}. The adjugate term in
\eqref{eq:augment} is now $O_n(D^{n-1})$, and $|d x_0|\le1$.
Every plant consistent through $x_{n-1}$ therefore satisfies
$|d A x_{n-1}|\le H_n D^n+O_n(D^{n-1})$. The set of predictions
$A x_{n-1}$ is a product of intervals. After centering, its
projection on $d$ has the same radius as before, bounded by
this same quantity. The last noise adds only $O_n(1)$.
Finally $H_{n+1}\ge2H_n$ by repeating one row of a maximizing
sign matrix and appending a sign column with opposite entries
in the identical rows. This proves the required bound also at
the earlier switch and covers windows with $R_{n+1}<D^n$.
\end{proof}

\subsection{Matching the coefficient in dimension three}
For $x_1=\one$, a row with sum $-D$ ranges over a triangle with
vertices $D(-\one+2e_j)$. We can vary two rows in that triangle.
One produces a large third state while the other retains ambiguity
for the fourth. We also need to allow first actions that exclude
a corner.

\begin{proposition}\label{prop:three}
In dimension three, for every $D\ge0$,
\[
 V_4\ge1+8D^3+c(D)D^2+D.
\]
For each policy with $\mx{u_0}\le2$ the worst peak through
$x_4$ is at least $1+8D^3+4D^2+2D$.
\end{proposition}
\begin{proof}
Suppose $D>0$, since a first disturbance suffices at zero.
Sign the coordinates so $u_0$ is nonnegative and call a component
large when $u_{0,j}>2$. Each other component of $x_1$ can equal
one. In the first three cases we find a row $d$ with $\mx d=1$
and $d x_1=d x_2=0$. A pair separated by $2Dd$ then contributes
radius at least $D|d x_3|$ at time three. We may choose the signs of $w_2$ to add $D\on d$ to
the absolute projection. A final disturbance adds one.

\noindent\textbf{Case 1. No large component.}
Take $x_1=\one$. Choose $\sigma=\pm1$ and order $k,l,m$ with
$\sigma u_{1,k}\ge\sigma u_{1,l}\ge\sigma u_{1,m}$ and the
first gap $g$ at least the second gap $h$. Reversing the sign
and order interchanges the gaps. Fix row $k$ as $\sigma D\one$
and use for the other two rows
\[
 r(p)=\sigma D(-\one+2p),\qquad p_j\ge0,\quad\sum_j p_j=1 ,
\]
identifying rows with coordinate vectors. Take $w_{1,k}=\sigma$
and $w_{1,l}=w_{1,m}=-\sigma$. The consecutive gaps of
$z=\sigma x_2$ are $H=4D+2+g$ and $h$. Put
\[
 \alpha=h/(H+h),\qquad p'=\alpha e_k+(1-\alpha)e_m,\qquad d=e_l-p'.
\]
Since $p'z=z_l$, rows $r(e_l),r(p')$ agree on both states.
In one continuation retain both choices in row $l$ and use
$r(e_k)$ in row $m$. In the other interchange the roles of $l,m$.
The action $u_2$ is the same in both continuations. Before $w_2$
the values of $D d x_3$ are separated by $2D^2H(2-\alpha)$,
since changing $r(e_l)$ to $r(e_k)$ changes the evaluation by
$2DH$. As $H\alpha\le h\le g$, the larger modulus is at least
$D^2H(2-\alpha)\ge8D^3+4D^2$. Since $\on d=2$, the two
disturbances add $2D+1$, proving the stronger bound for
$\mx{u_0}\le2$.

\noindent\textbf{Case 2. One large component.}
Write $x_1=(a,1,1)^{\mathsf T}$ with $a=u_{0,1}+1>3$.
Choose $\sigma$ so that
$\sigma u_{1,1}/a\le\sigma(u_{1,2}+u_{1,3})/2$, and label the
other two indices $k,l$ with $\sigma u_{1,k}\ge\sigma u_{1,l}$.
Use $\sigma D\one$ in row $k$, either $r(e_k)$ or $r(e_l)$
from Case~1 in row $l$, and evaluation zero on $x_1$ in row one.
Take $w_1=\sigma(e_k-e_l)$. Then for $z=\sigma x_2$, $t=z_1/a$,
\[
 z_k-z_l\ge2(a+1)D+2,\qquad t\le(z_k+z_l)/2,
\]
because $z_k=\sigma u_{1,k}+(a+2)D+1$ and
$z_l=\sigma u_{1,l}-aD-1$. Set
\[
 d_l=1,\qquad d_k=\frac{t-z_l}{z_k-t},\qquad d_1=-\frac{1+d_k}{a}.
\]
Thus $|d_k|\le1$, $\mx d=1$ and $d$ annihilates both states.
Keep $\pm Dd$ in row one. The two choices in row $l$ give
projections $D d x_3$ separated by $2D^2(z_k-z_l)$.
With $w_2$ and the final disturbance this gives at least
$1+8D^3+2D^2+D$.

\noindent\textbf{Case 3. Two large components with gap at most two.}
Take $x_1=(a,a,1)^{\mathsf T}$ with $a>3$ one plus the smaller
large input. Use first row $\sigma D\one$, and prescribe
evaluations $-\sigma D,0$ on $x_1$ in rows two and three.
With $w_1=(\sigma,-\sigma,0)^{\mathsf T}$ choose $\sigma$ so the
first two rows of $[x_1,x_2]$ have absolute determinant
$M\ge a[(2a+2)D+2]$. Let $d$ be a normal to the two columns
with $\mx d=1$. Thus $|d_3|=M/B_2$ for the largest absolute
minor $B_2$ of order two. The three signed terms of $d x_1$
sum to zero, so
\[
 \sum_j x_{1,j}|d_j|=2\max_j x_{1,j}|d_j|\le2a .
\]
Consequently $\sum_j x_{1,j}(1-|d_j|)\ge1$. A row $m$ with
$|m_j|\le D(1-|d_j|)$ can attain $m x_1=-\sigma D$, leaving
$m\pm Dd$ feasible in row two. Here $B_1=a$. Divide the
signed cofactors of the last column of a minor attaining $B_2$
by $a$ and extend by zero as in Section~\ref{sec:cofactors}.
This gives $\mx v\le1$, $v x_1=0$, $v x_2=B_2/a$.
Thus row three can be either $\pm Dv$, with evaluation
$\pm D B_2/a$ on $x_2$.
It follows that $D|d x_3|$ can reach
$D^2 M/a+D\on d\ge8D^3+2D^2+D$.

\noindent\textbf{Case 4. All remaining first actions.}
With three large components or two differing by more than two,
the outward choice gives $\on{x_1}>9$. The first step in
Section~\ref{sec:cofactors}, including the other disturbance
in the two-row minor, gives
$M_2/B_1\ge D\on{x_1}+1+1/B_1>9D+1$.
For $M_3=B_3$ the largest absolute cofactor of the last column
is $B_2$, so the
disturbance adds at least $B_2$ to $DM_2 B_2/B_1$. The last row
therefore gives a peak exceeding $1+9D^3+D^2+D$. For $D\ge1$
use $D^3\ge D^2$ to obtain the stated bound.
\end{proof}

In dimension four, sections of the coefficient cube with common
half-differences allow one more step of this construction.
Appendix~\apref{sec:four} proves the following estimate, including
the cases where the first action precludes $x_1=\one$ in every
signed coordinate system.

\begin{proposition}\label{prop:four}
In dimension four, for every $D\ge0$,
\begin{equation}\label{eq:fourbound}
 V_5(D)\ge1+D+D^2+D^3+16D^4.
\end{equation}
\end{proposition}

\begin{proof}[Conclusion of Theorem~\ref{thm:fixed}]
Section~\ref{sec:minors} proves \eqref{eq:polynomial}.
Theorem~\ref{thm:horizon} gives the common limit in
\eqref{eq:fixed} and its algebraicity.
Proposition~\ref{prop:augment} gives its upper bound in
\eqref{eq:fixed}. We have $H_3=4$, $H_4=16$, $H_5=48$.
Indeed sign determinants of order $k$ are divisible by $2^{k-1}$
after subtracting the first row from every other row. Their
moduli are at most $k^{k/2}$ by
Hadamard's inequality. The tensor square of
$\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)$
attains $16$ with minors of order three of modulus four.
In order five $\one\one^{\mathsf T}-2I$ has eigenvalues $3$
and $-2$ with multiplicities one and four. Combining these values
with Theorem~\ref{thm:plane} and Propositions~\ref{prop:three}
and \ref{prop:four} gives
\[
 c_2^*=2,\qquad \gamma_3(D)=8D^3+O(D^2),\qquad16\le c_4^*\le24 .
\]
\end{proof}

Thus the three-transition planar peak extends exactly to all time,
whereas the fixed horizon in Theorem~\ref{thm:horizon} determines
the leading term in every fixed dimension. The exact peak at
arbitrary radii remains open here for $n\ge3$, as does sharpness
of the determinant bound \eqref{eq:sharpupper} for $n\ge4$.

\ifdefined\articleonly\else
  \appendix
\section{Balancing signs at the third transition}\label{sec:parity}

We complete the proof of Theorem~\ref{thm:third} for $n\ge3$.
At a corner, balancing the other $n-1$ coordinates of a sign row
leaves two different possible residuals, according to parity.
With two zero inputs we prove the upper bound for every
possible $x_1$. We then prove the matching lower bound against
arbitrary first actions. Take $D>0$,
since the zero policy and the first disturbance give the result
at $D=0$. Recall $B=(n-1)D(1+nD)$ and put $f(p)=p(1+D-2p)$.
By maximizing the quadratic we get
\[
 \max_{0\le p\le\min(D,1)} f(p)=f(p_*)=
 \begin{cases}
 D-D^2,& D\le1/3,\\
 (1+D)^2/8,&1/3\le D\le3,\\
 D-1,&D\ge3 .
 \end{cases}
\]
In particular $D-D^2\le f(p_*)\le D$.

\subsection{From a corner to an arbitrary first state}
Take the first two controls zero. For a surviving pair $m\pm d$
in row $i$ write
\begin{gather*}
 s_j=|x_{1,j}|,\qquad S=\sum s_j,\qquad q=n-S,\\
 a_j=|d_j|,\qquad p=a_i,\qquad T=\sum_{j\ne i}(D-a_j),
 \qquad r=|d x_1|.
\end{gather*}
All $s_j\le1$. The loss in coordinate $i$ relative to $1+DS$
is at least $\sum a_js_j+r$ by \eqref{eq:pair}. Hence
\begin{align}
 |d x_2|&\le\Big(\sum_j a_j\Big)(1+DS)
           -p\Big(\sum_j a_j s_j+r\Big)\notag\\
 &= B+p(1+D-p)-(n-1)D^2q-p(D-p)(1-s_i)\notag\\
 &\qquad -(1+DS)T+p\sum_{j\ne i}(D-a_j)s_j-pr .
 \label{eq:odd}
\end{align}
At $s_j=1$ for all $j$ and $a_j=D$ for $j\ne i$, the smallest
absolute signed sum is $r_0=D-p$ for even $n$ and $r_0=p$
for odd $n$. Keeping the actual signs, the change from the
corner sum is bounded by $\sum_{j\ne i}(D-a_j s_j)+p(1-s_i)
\le T+Dq$. Hence $1\ge r\ge r_0-T-Dq$.

If $S\ge2$, \eqref{eq:odd} gives
\begin{equation}\label{eq:oddcost}
 |d x_2|\le B+p(1+D-p-r_0)
   -((n-1)D-p)Dq-(1+DS-2p)T .
\end{equation}
The two subtracted terms are nonnegative. For even $n$ the
term after $B$ is $p$. For odd $n$ it is $f(p)$. If also $p>1$,
then $p-1\le T+Dq$, and both coefficients of $T,Dq$ in the
loss are at least $D-1-2p$. The loss thus covers any positive
excess $f(p)-f(1)=(p-1)(D-1-2p)$.

For $S<2$, the terms involving $T$ and the sum in \eqref{eq:odd}
together are nonpositive since $p s_j\le DS$.
Also $(n-1)D^2q\ge2D^2\ge p r_0$. In the odd case with $p>1$
we may use $p(1+D-p)\le D^2$ instead. This proves the required
radius bound. The earlier states have norm at most $1+nD$,
which suffices since $f(p_*)\ge D-D^2$.

\subsection{Allowing an arbitrary first action}
Fix the controller and take the first disturbance outwards.
After signing the coordinates write $x_{1,j}=s_j\ge1$ and now
$S=\sum s_j=n+q$. We preserve two choices of row $i$ and use
$y_{1,j}=\sigma\sgn(d_j)(1+DS)$, $|d_j|=D$, at $j\ne i$.
The signs of the extreme rows and disturbances realize these
observations. Choose the common $\sigma=\pm1$ so that the
contribution of $u_1$ does not decrease the absolute projection.

For $Dq\ge1/(n-1)$ choose $i$ with largest $s_i$. Add the
terms $d_j s_j$ for $j\ne i$ successively with signs opposing
the partial sum. Its modulus never exceeds $Ds_i$, so some
$|d_i|\le D$ gives
$d x_1=0$. Use rows $\pm d$ and $y_{1,i}=0$. This yields
$|d x_2|\ge B+(n-1)D^2q\ge B+D$.

For $Dq<1/(n-1)$ and even $n$, use equal numbers of signs
$\pm D$ so that $|d x_1|\le Dq$. Both rows $\pm d$ explain
$y_{1,i}=\sigma\sgn(d_i)(1-|d x_1|)$. We get
$|d x_2|\ge B+(n-1)D^2q+D(1-Dq)\ge B+D$.

In the remaining odd case balance the signs outside $i$, reversing
them if necessary so $\sum_{j\ne i}d_j s_j=-\delta$ with
$0\le\delta\le Dq$. Put $d_i=b=\min(p_*,1/s_i)$.
Then $|bs_i-\delta|\le1$ and the two rows
$\sigma(D-b)e_i^{\mathsf T}\pm d$ explain
\[
 y_{1,i}=\sigma[(D-b)s_i+1-|bs_i-\delta|].
\]
Hence
\[
 |d x_2|\ge B+(n-1)D^2 q+b[1+(D-2b)s_i]-b\delta .
\]
As a function of $s_i\ge1$, $b[1+(D-2b)s_i]$ starts at
$f(p_*)$, has slope at least $-D^2$ up to $1/p_*$ and equals
$D-1/s_i$ thereafter. It is at least $f(p_*)-D^2q$.
Since $b\delta\le D^2q$ and $n\ge3$, this proves the bound.
In every case the final choice of row and disturbance gives
a peak at least $1+|d x_2|$ by \eqref{eq:pair}.

\section{When a coefficient update needs correction}\label{sec:interval}

We prove Lemma~\ref{lem:interval}. For the preceding state $z^-$,
the current state $z$ and the uncorrected successor $x$, recall
the three scales in Section~\ref{sec:coef},
\[
 (m,n)=D(|z^-_i|,|z^-_j|),\quad (s,t)=(|z_i|,|z_j|),\quad
 (U,V)=(|x_i|,|x_j|)/D .
\]
At $z$ the normalized radii in row $i$ are $f,e$ in order $i,j$,
and in row $j$ they are $G,H$ in order $j,i$. A subscript zero
refers to the radii at $z^-$. The new radii of row $i$ are $a,b$.
We must either prove
$aU+bV\le2+2q_D$ or show that all three correction tests hold
and the excess is at most $a/5$. In the estimate from
\eqref{eq:clip} we keep the actual support $r$ of the other row
about its box center. Replacing it by $Gt+Hs$ too early loses
the information in the preceding observation.

For $q_D+r\ge2at$ the bound is nondecreasing in $b$, so we
can eliminate this variable. The opposite inequality requires
a second estimate, signed according to the previous regressor.
Each case has a region near equality which we treat analytically.
We give the exact rational subdivision for the rest of each case.

We use $D\le D_+$ and $q_D\ge q$ with $(D_+,q)=(4/3,3/4)$,
except where a tighter enclosure is specified. Put
\[
 T=2+2D_+,\qquad P_+=1+D_+T,\qquad R_+=D_+P_+,\qquad C=2+2q .
\]
By \eqref{eq:invariant}, $s,t\le P_+$, $m,n\le R_+$,
$f_0m+e_0n,G_0n+H_0m\le P_+-1$, and $r\le T$.
For use at successive times define
\begin{equation}\label{eq:decay}
 u(x)=\min\{q,(x-D_+)_+/D_+^2\},\qquad
 w(x)=\min\{q,(x-1)_+/D_+\}.
\end{equation}
By Lemma~\ref{lem:aux} we have $1/e_0\ge f_0+u(m)$ and
$1/e\ge f+w(s)$ when the respective radii are positive.
Indeed if $1/e_0-f_0<q$, then $e_0>1/2$ and
$m\le D_+(1+D_+(1/e_0-f_0))$.
The other case follows from $u(m)\le q$. The same argument
applies in row $j$ to $1/H_0\ge G_0+u(n)$ and $1/H\ge G+w(t)$.

\subsection{Eliminating a radius when \texorpdfstring{$q_D+r\ge2at$}{the other support is large}}\label{sec:eliminate}
In this range we will prove $aU+bV\le2+2q_D$ without correction.
Weighting the two bounds in \eqref{eq:clip} by $a,b$ gives
slopes $q_D+r$ and $q_D+r-2at$ in $b$ at fixed $r$.
We can therefore replace $b$ by $e$, or by
any smaller valid upper bound. Put $g=q+fs$ and $y=et$.
If $y\le g$, replacing $b$ by $e$ and reducing $q_D$ to $q$
in the excess over the target gives the sufficient inequality
\begin{equation}\label{eq:htest}
 a[g+y-2\max(as,y)]+e(q+r)\le C .
\end{equation}
The coefficient of $q_D$ in that excess is $a+e-2\le0$.
If $s\le1$, the first term in \eqref{eq:htest} is at most
$f(g-y)$. Using $r\le s+t$, the excess is at most
\[
 (f+e)s-2-q(2-f-e)+(1-f)(y-fs)\le0 .
\]

For $y\ge g$ it is enough to check
\begin{equation}\label{eq:hbig}
 er-(2-e)(y-fs)\le2,\qquad (e+g/t)(q+r)\le 2C .
\end{equation}
Indeed $t>0$. When $q_D\ge y-fs$, take $b=e$ and reduce $q_D$
to $y-fs$ in the excess to get the first test. Otherwise $U\ge0$
in \eqref{eq:clip} gives $b\le(q_D+fs+y)/(2t)$. Substitution
gives the sufficient bound
\[
 (q_D+fs+y)(q_D+r)/(2t)\le 2+2q_D.
\]
The difference of the two sides is convex in $q_D$ and its
endpoint tests at $y-fs$ and $q$ are \eqref{eq:hbig}.

\noindent\textbf{Loss in the second row.}
Let $M,N>0$ be upper bounds on $m,n$ and put $\ell=s+t-r$.
We have
\begin{equation}\label{eq:highloss}
 \ell\ge\max\left\{0,\ \min(s/M,t/N)(t-1),\
        \frac{s}{2M}\big(s+t-2-2(1-e)N\big)\right\}.
\end{equation}
In fact $\ell\ge(1-H)s+(1-G)t$. By \eqref{eq:previous},
\[
 t-1\le(1-H)m+(1-G)n,\qquad
 s+t-2\le2(1-H)m+2(1-e)n .
\]
These imply \eqref{eq:highloss}.

Suppose $s>1$ and $e\ge1/2$. Put $h=1/e-f$,
$\mu=(s-1)/h$ and $Z=\phi(D_+h)$. Then $h>0$, $\mu\le m$
and $s,m/D\le Z$ by \eqref{eq:aux} and \eqref{eq:hm}.
We also have at least one of
\begin{align}
 \ell&\ge\tfrac12\min(s/M,t/N)(2f\mu+s-2-t),\label{eq:aligned}\\
 a&\le Z/(s\mu). \label{eq:opposite}
\end{align}
To see this, choose signs so that $z$ has components $s,t$ in
order $i,j$. If the preceding regressor has the same signs or
the globally opposite signs, let $p_j^-,p_j$ be the box centers
in row $j$ at $z^-,z$, respectively. Take a row $v$ attaining
the support $r$ at $z$. Choose the sign of
$(l_1,l_2)=\pm(v-p_j)/D$ so that $l_1s+l_2t=r$.
Then $|l_1|\le H$, $|l_2|\le G$. The observation on $z^-$
and the displacement from $p_j^-$ to $p_j$ give
\[
 |l_1m+l_2n|\le1+t+(H_0-H)m+(G_0-G)n
                 \le1+t+(1-H)m+(1-G)n .
\]
Hence $m+n-1-t\le2[(1-l_1)m+(1-l_2)n]$.
Since $\ell=(1-l_1)s+(1-l_2)t$ and
$m+n\ge s-1+2fm$ by \eqref{eq:previous}, this proves
\eqref{eq:aligned}.

In the remaining sign pattern $t>0$, since a zero coordinate permits
the preceding choice of signs. The two endpoints of the new first
projection in row $i$ give a normalized half-difference $(a,c)$
with $|am-cn|\le1$ and $|as+ct|\le q_D$. Thus
$a(tm+sn)\le t+q_D n$. If $q_D\le as$, this gives $am\le1$.
Otherwise $as<1/D$. In either case $as\mu\le Z$, proving
\eqref{eq:opposite}.

\noindent\textbf{The corner $f,e\ge.996$ in \eqref{eq:htest}.}
We may assume $s>1$. Write $F=1-f$, $E=1-e$. Here
\[
 h=F+E/e\le.0081,\qquad s\le Z=1+D_+h\le1.011,\qquad
 \mu\le4/3 .
\]
We may take $M=1.35$, $N=1.37$ since $m\le D_+ Z$ and
$(2e-1)n\le1+m-s$ by \eqref{eq:previous}.
For $t<.75$ the first term in \eqref{eq:htest} is at most
$a(q+(f-a)s)\le q+(s-q)^2/(4s)<.768$.
The second is at most $q+1.011+.75$, as required.

Suppose $t\ge.75$. We seek bounds $r\le C_0+\tau t$.
By \eqref{eq:highloss} and, when available, \eqref{eq:aligned},
we can use the inequality
\begin{equation}\label{eq:combine}
 \ell\ge u_1(s+t-2-2EN)+u_2(t-1)+u_3(2f\mu+s-2-t)
\end{equation}
for $(u_1,u_2,u_3)=(.28,.17,0)$, and also for
$(.28,.11,.025)$ when \eqref{eq:aligned} holds.
Indeed the required fractions of the individual lower bounds on
$\ell$ sum to at most $2u_1 M+u_2 N+2u_3 N/.75<1$, using
$t\ge1$ when $t-1$ is positive. Thus we can take
\begin{align*}
 C_0&=(1-u_1-u_3)s+2u_1+u_2+2u_3+2u_1 EN-2u_3 f\mu,\\
 \tau&=1-u_1-u_2+u_3 .
\end{align*}
The left side of \eqref{eq:htest} is then at most
\begin{equation}\label{eq:affmax}
 e(q+C_0)+\max\{\tau g,\ a(q+(f+\tau-a)s)\}.
\end{equation}
Indeed the piecewise linear bound in $y$ is increasing up to
$y=as$ and affine up to $y=g$. At $y=g$ it gives the first
alternative. Including $e(q+C_0)$, this is less than $C$ by
$g\le1.761$, $C_0\le1.47$ and $\tau\le.635$.
The derivative in $a$ of the quadratic is at least
$q-.45s\ge.29$ up to $a=f$.

With the first set of weights in \eqref{eq:combine}, the second
alternative in \eqref{eq:affmax} including $e(q+C_0)$ exceeds $C$
by at most
\[
 1.27\mu h-1.30F-1.4328E-.29(f-a).
\]
This is nonpositive when $\mu\le1.02$ since $h=F+E/e$.
When $\mu>1.02$ and \eqref{eq:opposite} holds,
\[
 a\le (1+D_+h)/[1.02(1+1.02h)]\le.984 .
\]
The same excess is then negative since $f-a\ge.012$,
$F,E\le.004$ and $\mu\le4/3$.
For $\mu>1.02$ under \eqref{eq:aligned} use the second choice
of weights and $a=f$ in the quadratic. The excess is at most
\[
 1.33\mu h-1.385F-1.331E-.05(f\mu-1).
\]
It decreases with $\mu$ and is negative at $1.02$ since
$(1.33\cdot1.02/.996-1.331)\cdot.004<.05(.996\cdot1.02-1)$.
This proves the corner estimate.

\subsection{Rational checks for the first case}\label{sec:highboxes}
The analytic estimates allow a test in just four variables. The
following subdivision convention applies to both cases. Each box
starts with its original rational endpoints. The tests may tighten
bounds internally. A box closes when its domain of possible strict
violations is empty, the required bound is proved, or we certify
the correction in Section~\ref{sec:lowboxes}. Otherwise we bisect the original
interval of largest weighted width, using the first index in a tie
and testing both closed halves. The initial depth is zero. An
unresolved box of depth greater than $125$ is a failure.

For the first case we tighten bounds, estimate the loss and test
the two ranges of $y$. The variables, starting domain and weights are
\[
 (f,e,s,t)\in[0,1]^2\times[0,P_+]^2,\qquad (6,7,3,2).
\]
In this subsection only, write $f,e,s,t$ for the lower endpoints
and $F,E,S,\bar t$ for the corresponding upper endpoints.
We use tildes to distinguish actual values from endpoints.
The domain is empty if $fs+et>T$.

\noindent\textbf{Step 1. Tighten the upper bounds.}
Decrease $S$ to $\min(S,(T-et)/f)$ if $f>0$ and $\bar t$ to
$\min(\bar t,(T-fs)/e)$ if $e>0$.
Start with $M=N=R_+$. If $2e\ge1$, set
\[
 h=1/e-f,\qquad Z=\phi(D_+h),\qquad S\gets\min(S,Z),\quad M\gets D_+Z .
\]
If $2e<1$ and $2f\ge1$, instead decrease $S$ if possible to
$\phi(D_+(2-f))+R_+(1-2e)$ by Lemma~\ref{lem:aux}.
The domain is empty if $S<s$ or $\bar t<t$. By \eqref{eq:previous} we may
decrease $M$ to $\min(M,(P_+-s)/(2f))$ if $f>0$, and $N$ to
$\min(N,(P_+-s)/(2e))$ if $e>0$.

If $2e\ge1$ and $s>1$, make two passes on $M$. On each pass
the domain is empty if $M\le0$. Otherwise compute $z=h-(s-1)/M$ using
the current $M$. This bounds the true $h_0$ from above by
\eqref{eq:hm}. If $z<0$ the domain is empty. End the pass by replacing
$M$ with $\min(M,D_++D_+^2z)$ if $z<q$, by \eqref{eq:aux},
and leaving it unchanged otherwise.

Whether or not these passes were needed, for $2e>1$ update
$N$ once by
\[
 N\gets\min\{N,(1+M-s)/(2e-1)\}.
\]
This follows from $(2e-1)n\le1+m-s$ in \eqref{eq:previous}
and applies also when $s\le1$. A negative $M$ or $N$ excludes the box.

There is one refinement when $2f\ge1$ and $1/3\le e<1/2$.
Put $x=D_+(1/e-f)$. If
\[
 x\le3,\quad s>\phi(x),\qquad
 s>1+(1-f)M+(1/2-e)N ,
\]
replace $M$ by the smaller of its current bound and
$D_+\phi(D_+(1/(2e)-f))$. In fact the last condition excludes
$e_0\le1/2$ by \eqref{eq:previous}. If $e_0\le2\widetilde e$,
then \eqref{eq:hm} and \eqref{eq:phi} as in Lemma~\ref{lem:aux}
give $s\le\widetilde s\le\phi(D(1/\widetilde e-\widetilde f))
\le\phi(x)$. Hence $e_0>2\widetilde e\ge2e$, and
\eqref{eq:aux} at $z^-$ gives the refinement.
Finally replace $M,N$ by their respective maxima with $10^{-6}$
to keep divisors positive.

\noindent\textbf{Step 2. Bound the loss.}
We first compute a lower bound on $n$ from \eqref{eq:previous},
\[
 j=\max\{0,s-1+\min(0,(2f-1)M),t-1-M\}.
\]
If $2f\ge1$ also take the maximum with
$(s-1+(2f-1)(t-1))/(2f)$, using $n\ge s-1+(2f-1)m$ and
$m+n\ge t-1$. The domain is empty if $j>N$.
With $u=u(j)$ and $w=w(t)$ as in \eqref{eq:decay}, put
\begin{align*}
 Z_0&=M-\min(uj,uM/(1+u)),\qquad \sigma=\min(s/M,t/N),\\
 L&=\max\left\{0,\sigma(t-1),\frac{s(s+t-2-2(1-e)N)}{2M},
                     \min(tw,sw/(1+w))\right\}.
\end{align*}
For the actual magnitudes $\widetilde m,\widetilde n$ these choices
give $G_0\widetilde n+H_0\widetilde m\le\widetilde n+Z_0$
and $\ell\ge\min(tw,sw/(1+w))$.
Indeed, to bound a weighted sum of radii $g,h$ satisfying
$h\le1/\max(1,g+u)$, it suffices to test $g=1-u,1$. The bound
increases up to $1-u$ and is convex thereafter. Apply this once
with $u$ to the earlier row and once with $w$ to the current one.

To use $2G\widetilde n\le1+\widetilde n+Z_0-t$, set $b=N$
if $t-1>Z_0$ and $b=j$ otherwise. If $b>0$, take the maximum
of $L$ and $t(b+t-1-Z_0)/(2b)$. Indeed the minimum of
$1+(t-1-Z_0)/\widetilde n$ on the positive part of $[j,N]$
occurs at that endpoint. In the first case $\widetilde n=0$
is impossible.
Thus $L\le\ell$ using also \eqref{eq:highloss}. Set
\[
 v=\min(T,S+\bar t-L),\qquad g_1=q+FS,\qquad y_0=et,\qquad y_1=E\bar t .
\]
Then $r\le v$.

\noindent\textbf{Step 3. Test \eqref{eq:hbig} and \eqref{eq:htest}.}
If $y_1\ge q+fs$, require both
\[
 Ev-(2-E)\max(q,y_0-FS)\le2,\qquad
 (E+\min(E,g_1/t))(q+v)\le2C ,
\]
using $E$ for the minimum when $t=0$. These suffice for
\eqref{eq:hbig} since $g/t\le e$ there.
An unsuccessful test requires subdivision. Otherwise $y_0>g_1$
excludes the range $y\le g$ of \eqref{eq:htest}. For $S\le1$
or $\min(f,e)\ge.996$, the estimates for $s\le1$ or for the
corner $f,e\ge.996$ in Section~\ref{sec:eliminate} prove
\eqref{eq:htest} on that range. In any of these cases the box closes.

To test \eqref{eq:htest} given a lower bound $L'$ on the loss
and an upper bound $A$ on $a$, use, for $x,y,A\ge0$,
$Q(x,y,A)=\max_{0\le u\le A}u(x-yu)$, evaluated at
$\min(A,x/(2y))$ for $y>0$ and at $A$ otherwise. One sufficient test is
\begin{gather*}
 B=\min\{A(g_1-y_0), Q(g_1,S,A), Q(g_1+y_1,2s,A)\},\\
 B+E\big(q+\min(T,S+\bar t-L')\big)\le C .
\end{gather*}
Before the comparison, if $s>0$ and $g_1\le2y_0+y_1$, take
the minimum of $B$ and $(g_1-y_0)(y_0+y_1)/(2s)$.
The three bounds on the first term use, respectively,
$\max(as,y)\ge y$, $2\max(as,y)\ge as+y$ and
$\max(as,y)\ge as$ with the actual parameter values. For the
middle bound we use $f_{\rm actual}\ge a$.
For the additional bound take the lesser of
$a(g_1-y_0)$ and $a(g_1+y_1-2as)$. The latter is decreasing
from their positive crossing under the stated test.

Alternatively certify the same inequality if
\[
 Fg_1+E(q+S)+(1-F)\min(g_1,y_1)-eL'\le C .
\]
Indeed at the true parameters, bound the first term of
\eqref{eq:htest} by $f(g-y)$ and combine the $y$ terms using
$er\le e(s-\ell)+y$.

First use $(L',A)=(L,F)$. If this fails, $2e\ge1$, $s>1$
and $h>0$, put $\mu=(s-1)/h$. Require success with both
\[
 \left(\max\{L,\sigma(2f\mu+s-2-\bar t)/2\},F\right),\qquad
 \left(L,\min\{F,Z/(s\mu)\}\right)
\]
by \eqref{eq:aligned} and \eqref{eq:opposite}. If neither the
single test nor this pair certifies the box, subdivide.
With the stated weights, exact bisection terminates after
$3\,544\,591$ nodes with $1\,772\,296$ leaves, at maximum depth
$63$ from depth zero. This proves the first case.

\subsection{The change of slope when \texorpdfstring{$q_D+r<2at$}{the other support is small}}
Now $a,t>0$. The upper bound on $aU+bV$ obtained from
\eqref{eq:clip} is largest at $bt=\min(as,et)$.
We use the earlier observation involving $m,n$ to control
this maximum. The two enclosures are
\begin{equation}\label{eq:enclosures}
 (D_+,q,a_-)=
 \begin{cases}
 (1.234,.810,.68),&D\le d,\\
 (4/3,3/4,.64),&d<D\le4/3 .
 \end{cases}
\end{equation}
Use the corresponding $T,P_+,R_+,C$ and functions \eqref{eq:decay}.
Take $p=q$ unless we explicitly use $p=\rho=1/d$ for $D\le d$.
Set
\[
 R=\frac{p+r}{t}<2a,\qquad K=et,\qquad
 W=U-q_D+\frac{btR}{a}.
\]
Since $V\le q_D+r$,
\[
 aU+bV-2-2q_D
 \le a(W+p)-2-2p-(2-a-b)(q_D-p).
\]
Hence a sufficient condition for $aU+bV\le2+2q_D$ is
\begin{equation}\label{eq:lgoal}
 W\le (2+2p)/a-p .
\end{equation}
If $W$ exceeds this bound by at most $.20$, the excess of
$aU+bV$ over its target is at most $a/5$.
In \eqref{eq:clip} the maximum of $-2\max(as,bt)+btR/a$
over $0\le bt\le K$ occurs at $bt=\min(as,K)$. Thus
\begin{equation}\label{eq:lowV}
 W\le K+(1-2a)s+R\min(s,K/a)\le K+s\le t+s .
\end{equation}
Also $W\le fs+et\le T$ since $R<2a$. A violation of
\eqref{eq:lgoal} therefore requires $a>(2+2p)/(p+T)>a_-$.

\noindent\textbf{Information from earlier states.}
Let $L,J$ be any upper bounds for $f_0m+e_0n,G_0n+H_0m$,
respectively. Write $S_0=1+L-2am$ and $Y=1+J$.
By \eqref{eq:previous}, \eqref{eq:decay} and the earlier slab bound
$|fm-en|\le1$ we obtain
\begin{align}
 s&\le S_0,\qquad t\le Y,\notag\\
 K&\le\min\left\{t,T-as,\frac{t(1+m)}n,
 \frac{t(1+L-s)}{2n},\frac{t}{a+u(m)},\frac{t}{a+w(s)}\right\},
 \notag\\
 R&\le\min\left\{2a,\frac{p+T}t,\frac pt+
 \frac{Y-t}{2}\left(\frac1n+\frac{s}{tm}\right)\right\}.
 \label{eq:fivebounds}
\end{align}
Each entry in a minimum is a separate upper bound. In
\eqref{eq:fivebounds} we have $a,t>0$. Omit both bounds on $K$
with divisor $n$ or $2n$ when $n=0$. Use the last bound on
$R$ only when $m,n>0$. Indeed $r\le Gt+Hs$ and
$2\max(Gn,Hm)\le Y-t$ bound the two contributions separately
only then. For the bounds on $K$ we used $e\le e_0$ and
$a\le f\le f_0$.

For a possible violation we have $a>1/2$. Hence for $n>0$
we can use \eqref{eq:signed} with the sign giving $\sigma h=U$.
Since $bt\le K$, it follows that
\begin{equation}\label{eq:older}
 W\le Rs+\frac{t}{2n}(S_0+s)+(R/a-1)_+(K-as)_+ .
\end{equation}
Indeed $btR/a-(bt-as)_+\le Rs+(R/a-1)_+(K-as)_+$.
When $z_i z_j m'n'<0$ we can again subtract $(2a-1)s$.

\noindent\textbf{Joint bounds for $L,J$.}
Denote by $M',N'$ the magnitudes one state earlier than $m,n$,
again multiplied by $D$. By \eqref{eq:previous} at that transition,
the induction hypothesis, and $f_0\ge a$,
\begin{align*}
 m+n&\le2D+2D(1-a)M'+2D(1-G_0)N',\\
 m&\le R_+-2DaM',\qquad n\le R_+-2DG_0N'.
\end{align*}
Thus, writing
\[
 \xi=\big(m+n-2D_+-(1-a)(R_+-m)/a\big)_+,
\]
we have $G_0\xi\le(1-G_0)(R_+-n)$. Hence $G_0\le g_0$, where
$g_0=(R_+-n)/(R_+-n+\xi)$ if $\xi>0$ and $g_0=1$ otherwise.
Define
\begin{equation}\label{eq:bsupp}
 B(X,Y',l,g,v)=\min\left\{P_+-1,
 \max_{l\le z\le g}\left(zX+\frac{Y'}{\max(1,z+v)}\right)\right\}.
\end{equation}
For nonnegative data it suffices to evaluate at $g$ and
$\max(l,\min(g,1-v))$, by monotonicity up to $1-v$ and convexity
afterwards. Taking $z=f_0$ and $z=G_0$ in the respective maxima
justifies the choices
\begin{equation}\label{eq:Lj}
 L=B(m,n,a,1,u(m)),\qquad J=B(n,m,0,g_0,u(n)).
\end{equation}

\subsection{The point of equality in the second case}
At $D=d$ the first upper bound in \eqref{eq:lowV} and the
bound in \eqref{eq:older} agree
at the state in the proof of Proposition~\ref{prop:cbad}, where
\[
 m=n=d,\qquad a=e=1,\qquad t=1+2d,\qquad
 s=c=\frac{(2d-1)t}{1+4d},\qquad r=0 .
\]
With $L=2d$ and $p=\rho$ we have $S_0=1$, $K=t$, $R=\rho/t$.
The two bounds equal $Rs+t-s$ since $2d(t-s)=t(1+s)$.
A fixed rational
enlargement of $d$ would lose equality there. In this subsection
we take $D\le d$ and keep $p=\rho$ exactly. We prove \eqref{eq:lgoal} throughout the region
\begin{equation}\label{eq:local}
 1.20\le m,n\le1.25,\qquad a\ge.98,\qquad t\ge3.3.
\end{equation}
In this region we may use
\begin{gather*}
 L=m+n-.77(m-d)_+,\quad J=m+n-.77(n-d)_+,\\
 \kappa=1-.6\big(m-d-1.6(1-a)\big)_+,\qquad K\le\kappa t .
\end{gather*}
Indeed in the estimate for $1/e_0$ one may use
$v=(m-d)_+/d^2<.012$ in place of $u(m)$, and similarly for
$1/H_0$. When $m>d$ the loss from $m+n$ in the first row is at
least $v\min\{m,n/(1+v)\}\ge.77(m-d)$, by evaluating at $1-v$
and $1$ in \eqref{eq:bsupp} with the full interval $[0,1]$.
The second row has the interchanged bound. Also
$e\le1/\max(1,a+v)\le\kappa$, since $d^2<1.6$ and
$.6\cdot1.6(1+.012)<1$.
We have
\[
 3.4\le Y\le3.5,\qquad .93\le S_0\le1.10,\qquad .989\le\kappa\le1 .
\]

For $0\le s\le1.1$ and $3.3\le t\le Y$ write
\[
 A(s,t)=\frac{\rho s}t+\frac{(Y-t)s}2
        \left(\frac1n+\frac{s}{tm}\right).
\]
By \eqref{eq:fivebounds}, $R\le.36<a$ and $Rs\le A(s,t)$.
For convenience we add $(1-a)s\ge0$ to the bound in
\eqref{eq:older}. Together with \eqref{eq:lowV} this gives
\begin{equation}\label{eq:env}
 W\le A(s,t)+\min\left\{\kappa t+(1-2a)s,\
             (1-a)s+\frac{t}{2n}(S_0+s)\right\}.
\end{equation}
Since $.810<\rho<.812$, we have $0\le A_s\le.39$ and
$|A_t|\le.71$. In particular
\[
 -A_t=\rho s/t^2+s/(2n)+Ys^2/(2mt^2).
\]
Thus after adding $A$, the first expression in the minimum
decreases in $s$ and the second increases. The maximum of the right
side on the enlarged $s$-interval occurs at their crossing
\[
 s_*=\frac{(2n\kappa-S_0)t}{2an+t}\in(0,1).
\]
Here $ds_*/dt=(2n\kappa-S_0)2an/(2an+t)^2\in[0,.13]$. The derivative of the common value
including $A$ is at least $\kappa-.71-.13>0$. We may set $t=Y$
in this upper bound.

Put $\mathcal U=2n\kappa-S_0$ and
$\beta=((2a-1)Y-\rho)/(2an+Y)$. The excess over the right side
of \eqref{eq:lgoal} is therefore at most
\[
 F(m,n,a,\kappa)=\kappa Y-\beta\mathcal U-(2+2\rho)/a+\rho .
\]
To locate its maximum we first vary $\kappa$ independently.
On \eqref{eq:local},
\begin{align*}
 .408&\le\beta\le.468,\qquad
 .085\le\beta_Y=\frac{(2a-1)2an+\rho}{(2an+Y)^2}\le.101,\\
 \beta_a&=\frac{2(Y^2+nY+n\rho)}{(2an+Y)^2}\le1.07 .
\end{align*}
It follows that $F_\kappa=Y-2n\beta\ge2.2$.
At $\kappa=1$, $1.30\le\mathcal U\le1.57$, so
\[
 F_a\ge3.62-2.5\cdot.468-1.57\cdot1.07>.75 .
\]
At $\kappa=1$ the partial derivative with respect to $m$ is
\[
 F_m=1-\mathcal U\beta_Y-
 \begin{cases}
  \beta(2a-1),&m<d,\\
  \beta(2a-.23),&m>d.
 \end{cases}
\]
It is positive for $m<d$ and at most $.20$ for $m>d$. Consequently
\begin{align*}
 F(m,n,a,\kappa)
 &\le F(d,n,1,1)+.20(m-d)_+-.75(1-a)-2.2(1-\kappa)\\
 &\le F(d,n,1,1)
\end{align*}
by the choice of $\kappa$.

Finally, at $m=d$, $a=\kappa=1$, we have $\mathcal U=n+d-1$ and
\[
 \frac{d}{dn}F(d,n,1,1)=
 Y'(1-\mathcal U\beta_Y)-\beta\left(1-\frac{2\mathcal U}{2n+Y}\right).
\]
This is positive for $n<d$, where $Y'=1$. For $n>d$ it is negative
since $Y'=.23$, $\beta\ge.442$, $1.466\le\mathcal U\le1.484$
and $2n+Y\ge5.932$. Thus
\[
 F(m,n,a,\kappa)\le F(d,d,1,1)
   =\frac{2(2d^3-d^2-d-1)}{d(1+4d)}=0 .
\]
This proves \eqref{eq:lgoal} on \eqref{eq:local}, including the
algebraic endpoint.

\subsection{Rational checks for the second case}\label{sec:lowboxes}
For each enclosure \eqref{eq:enclosures} we bound the region
of a possible violation, test the bounds on $W$ and, if needed,
verify the correction. Take $p=q$ and use the closed bisection
rule at the start of Section~\ref{sec:highboxes}, with
\[
 (m,n,s,t,a)\in[0,R_+]^2\times[0,P_+]^2\times[a_-,1],\qquad
 (4,4,3,4,25).
\]
Write $m,n,s,t,a$ for lower endpoints, $M,N,S,\bar t,A$ for upper
endpoints. For $D\le d$ the local argument already proves the
bound on every box contained in \eqref{eq:local}.

\noindent\textbf{Step 1. Bound the domain of a violation.}
Evaluate $\xi,g_0$ at $m,n,a$. This gives a lower bound on $\xi$
and an upper bound on $g_0$. Use
\[
 L=B(M,N,a,1,u(m)),\qquad J=B(N,M,0,g_0,u(n)).
\]
These are upper bounds by \eqref{eq:Lj}, since we have increased
the arguments weighting the radii, decreased the respective losses,
and enlarged the maximizing intervals. With $b_*=C/A-q$ set
\[
 I=1+L-2am,\qquad S\gets\min(S,I),\qquad \bar t\gets\min(\bar t,1+J).
\]
The domain of a strict violation is empty if $s>S$, $t>\bar t$
or $S+\bar t\le b_*$. Otherwise by
\eqref{eq:lowV} raise $s$ to $\max(s,b_*-\bar t)$ and $t$ to
$\max(t,b_*-S)$.

\noindent\textbf{Step 2. Test the bounds on $W$.}
For the upper bounds on $K,R$ from \eqref{eq:fivebounds}, we
include a candidate in a minimum only if all its denominators
are positive. With that convention put
\begin{align*}
 k&=\min\left\{\bar t,T-as,\frac{\bar t}{a+u(m)},\frac{\bar t}{a+w(s)},
             \frac{\bar t(1+M)}{n},\frac{\bar t(1+L-s)}{2n}\right\},\\
 r_*&=\min\left\{2A,\frac{q+T}{t},\frac qt+
               \frac{1+J-t}2\left(\frac1n+\frac{S}{tm}\right)\right\}.
\end{align*}
Thus the last two bounds in $k$ require $n>0$. The second
bound in $r_*$ requires $t>0$, and the entire third bound
requires $t,m,n>0$. For instance, when $m=0$ a bound on
$Hm$ gives no control of the contribution $Hs$ to $r$.

With $c_*=2a-1-r_*$, the required bound follows if any of
\[
 k+S,\qquad k-\min(c_*s,c_*S),\qquad
 k+(1-2a)s+r_*k/a
\]
is at most $b_*$, by \eqref{eq:lowV}. If the box is still
unresolved and $n=0$, subdivide it now. For $n>0$ put
\[
 h=\bar tI/(2n),\qquad l=r_*+\bar t/(2n),\qquad
 E=(r_*/a-1)_+(k-as)_+ .
\]
By \eqref{eq:older} it suffices that $lS+h+E\le b_*$. If $c_*>0$,
then $r_*<2a-1\le a$ and $E=0$. For the true coordinate
$\sigma\in[s,S]$ we have $W\le k-c_*\sigma$ and
$W\le l\sigma+h$. Thus the bound also follows in this case if
\[
 lk+c_*h\le(l+c_*)b_* .
\]

\noindent\textbf{Step 3. Check the correction.}
This entire step applies only to the enclosure $d<D\le4/3$
with lower endpoint $n>0$. In the other enclosure subdivide
any unresolved box. Write $B_0=lS+h+E$. Let $B_1$ be the least of
$B_0$, $k-\min(c_*s,c_*S)$ and, when $c_*>0$, $(lk+c_*h)/(l+c_*)$.
Thus $W\le B_1$. This step can finish the box only when
\begin{gather*}
 B_1\le b_*+.20,\quad m,s>0,\quad S\le1.4,\quad
 t\ge3,\quad \bar t\le4,\quad mt\ge SN,\\
 1+J-t\le.32\min(m,n),\qquad r_*\le a,\qquad B_0-(2a-1)s\le b_* .
\end{gather*}
Indeed the excess is then at most $a_{\rm actual}/5$, the radii
$G,H$ of row $j$ are at most $.16$ by \eqref{eq:previous}, and
the improvement in \eqref{eq:older} excludes negative sign product
for a violation. The other tests give the remaining conditions of
\eqref{eq:orientation}. Finally, with $Q(x,y,A)=
\max_{0\le u\le A}u(x-yu)$ as in Step~3 of
Section~\ref{sec:highboxes}, require
\[
 J'=.20+\frac{(1+L-s)\bar t}{2n}\le4.466,\qquad
 Q(.812+J'+.53S,mt/N,1)\le3.5 .
\]
These imply \eqref{eq:rangej} and \eqref{eq:trigger}. If all tests
of Step~3 pass, the correction suffices and we close the box.

Subdivide every remaining box. The respective counts for
\eqref{eq:enclosures} are
\[
 \begin{array}{c|rrr}
 &\text{nodes}&\text{leaves}&\text{maximum depth}\\ \hline
 D\le d &1\,148\,575&574\,288&80\\
 d<D\le4/3&680\,445&340\,223&50
 \end{array}
\]
Each column counts rational leaves by the first test that closes
the box. The rows correspond to Section~\ref{sec:highboxes} and
the two enclosures in \eqref{eq:enclosures}.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Case & Empty & Proved & Local & Correction\\
\midrule
$q_D+r\ge2at$ & 28\,234 & 1\,743\,761 & 301 & 0\\
$q_D+r<2at,\ D\le d$ & 74\,740 & 496\,190 & 3\,358 & 0\\
$q_D+r<2at,\ d<D\le4/3$ & 38\,048 & 264\,146 & 0 & 38\,029\\
\bottomrule
\end{tabular}
\end{center}
\emph{Empty} means that the domain cuts exclude a strict violation.
For example, $S+\bar t\le b_*$ may still allow feasible states.
\emph{Local} counts the corner estimate for $f,e\ge.996$ in
Section~\ref{sec:highboxes} and the estimate on \eqref{eq:local}
for $D\le d$. \emph{Proved} counts the remaining tests for the
uncorrected bound, including $S\le1$ in Section~\ref{sec:highboxes}.
These counts depend on the subdivision and give no probabilities
for trajectories.

Only the last enclosure uses \emph{Correction}. On each such leaf,
Step~3 bounds the excess and certifies the correction whenever it
is needed. A particular trajectory in the box may already satisfy
the uncorrected bound. This proves Lemma~\ref{lem:interval}.

\section{Controlling the radius after a scalar action}\label{sec:scalars}

We prove Lemma~\ref{lem:scalar} for the gain in
Construction~\ref{con:large}. We first bound the effect of using
the ratio on the largest component of the preceding state, clipped
to $[-1,1]$. The gain in \eqref{eq:gain} lies on the closed
segment between zero and this signed ratio. We reduce any
violation on that segment to a violation at zero, then treat
the two signs of the projection $s=dx$ separately.

\subsection{The clipped ratio}\label{sec:clipped}
We use \eqref{eq:scale}--\eqref{eq:L} but order the coordinates so
$|z_1|=\mx z\ge1$. Either row $i$ can be the one with two possible
values. For $d=(a,b)\ge0$, write $\beta=b$ if $i=1$ and $\beta=a$
if $i=2$. In row $i$ the entries have bounds $1-a,1-b$ and
$|w_i|\le1-|r|$, where $r=dz$. The other row has unit bounds.
We retain $s=dx$, $g=dHx$ and $L$ from \eqref{eq:L}. The same
determinant estimates with the rows interchanged give
\begin{equation}\label{eq:lossdet}
 |L|\le 2-2ab|r|-2(1-a)(1-b)(1-|r|).
\end{equation}
We may sign the axes and reverse the order of the pair so that
$z_1=Z\ge1$ and $d\ge0$. Set $p=1/Z$, $k=z_2/Z$,
$\theta=X/Z=h+mk+pw_1$ and $c=2-\beta$.

\begin{lemma}\label{lem:pivot}
Under these bounds, if $|s|\le1/2$ then
\[
 |g-\operatorname{clip}(\theta)s|\le2+c|s|.
\]
\end{lemma}
\begin{proof}
Write $\lambda=\operatorname{clip}(\theta)$. A violation would
require $s\ne0$ and $|h+f-\lambda|>c$ by \eqref{eq:L}.
Negating $H,x,w$ together negates $\lambda,s$ and preserves $g$.
We may thus assume $\tau=h+f-\lambda-c>0$. Then $\theta<1$ and
for $\epsilon=\sgn s$ a violation requires
\begin{equation}\label{eq:pivbad}
 2<-\epsilon L+\tau|s|\le-\epsilon L+\tau/2 .
\end{equation}

Suppose first that $a\le b$ and $|\theta|\le1$. We may assume
$b>0$. For $F=f+am/b$ we have
\[
 g-\theta s=F s-\theta(F r+d w).
\]
For $i=1$, $|F|\le1+a(1-b)/b\le c$ and
$|F r+d w|\le a+b+(1+a(1-b)/b-a)|r|\le2$.
For $i=2$, $|F|\le1-b+a/b\le c$ and
$|F r+d w|\le a+b+(1-2b+a/b)|r|\le2$.
This proves the bound in both rows.

\noindent\textbf{Case 1. Row one with $a\le b$ and $\theta\le-1$.}
For $s>0$, consider $g+(1-c)s$ as a function of $h$ at fixed
$z,m,e,f,w,d$. It is convex, with quadratic coefficient $aZ$.
We maximize it on the interval given by $|h|\le1-a$, $s\ge0$
and $\theta\le-1$, dropping the upper bound on $s$.
At $s=0$ use \eqref{eq:lossdet}. At $\theta=-1$ we have
$|g+s|=|Fs+Fr+d w|\le c|s|+2$ for arbitrary $s$.
At $h=1-a$ we have
$\theta\ge1-a-(1-b)-1\ge-1$. Thus only $h=-(1-a)$ remains.
For a violation at this endpoint we need
$\tau=f+a+b-2>0$. Hence $b\ge1/2$, $f>0$ and $\tau\le a$.
The derivative in $e$ is
\[
 bX+Z\big(am+b(f+1-c)\big)\le Z(a-b)(1-b)\le0.
\]
At the least admissible $e$ either $s=0$ or $e=-1$. In the latter
case $s>0$ implies $Y=-Z+fz_2+w_2>0$, so $0<Y\le z_2$.
Thus $s\le r-2aZ\le r$ and $\tau s\le 2ab r$, which is
incompatible with a violation by \eqref{eq:lossdet}.

For $s<0$ we have $-b<h\le1-b-|r|$, since $\tau>0$ and
$\theta\le-1$. Consequently $w_1<0$ and $f>1-b-h\ge0$.
With $u=|r|$,
\[
 L\le u(|h|+1-b)+b(1-u)+b|h|+a(1-b).
\]
If $h\ge0$ this is at most $b(3-2b)+(2-4b)u-u^2\le9/8$
by maximizing in $u\in[0,1]$. Also $\tau\le h+b\le1$.
If $h\le0$, we add $(b-|h|)/2\ge\tau/2$ to the bound on $L$
and check the two endpoints in $u$ at fixed $h$.
At $u=1$ the sum is
$1-b/2+(1/2+b)|h|+a(1-b)$. For $a+b\le1$ use
$|h|\le b$ and $a\le1-b$ to obtain $2-2b+2b^2\le2$.
For $a+b\ge1$ use $|h|\le1-a$. The result decreases with $a$
since $b\ge1/2$, so the bound at $a=1-b$ suffices.
At $u=0$ the sum is
$3b/2+(b-1/2)|h|+a(1-b)$. It is at most $5b/2-b^2$
for $b\le1/2$ and $5b/2-1/2+a(3/2-2b)$ for $b\ge1/2$.
Both are at most two, contradicting \eqref{eq:pivbad}.

\noindent\textbf{Case 2. The remaining rows and signs.}
We give a finite polynomial verification. Put
\[
 \tau_0=f-c-mk-pw_1,\qquad y=ps=a\theta+b(e+kf+pw_2),
 \qquad u=|r|.
\]
For $\theta\le1$, $\tau_0\ge\tau$. The table gives an increment
$J$ for which we verify
\begin{equation}\label{eq:pivtest}
 2+\epsilon L-(\tau_0+J)/2\ge0 .
\end{equation}
The last three columns count initial tetrahedra, terminal
tetrahedra over all endpoint choices, and maximum bisection depth.
\[
\begin{array}{ccc|l|rrr}
 i&\epsilon&\text{order}&J&\text{initial}&\text{terminal}&\text{depth}\\ \hline
 1&+&a\ge b& y/2&5&320&0\\
 1&-&a\ge b& 0&5&320&0\\
 2&+&a\le b& y&13&837&2\\
 2&+&a\ge b& y&5&320&0\\
 2&-&a\ge b& b(1-u)(1+\theta)/2&5&320&0\\
 2&-&a\le b&-\one_{\{k\ge0\}}(1-b)y&17&1088&0
\end{array}
\]
Each increment is nonnegative for the indicated sign except
possibly for $i=2$, $\epsilon=-1$, $a\ge b$, where $\tau_0+J$ is a convex
combination of $\tau_0$ and $h+f+1-c$, both at least $\tau$.
For $i=2$, $\epsilon=-1$, $a\le b$ only $\theta\le-1$ remains.
In this case
$h>b-a\ge0$ by $\tau>0$, so $mk<0$ and $w_1<0$.

It suffices to treat generic $a,b,u\in(0,1)$, $a\ne b$,
$0<p<1$ and $|k|<1$. Indeed one may first shrink $H,w,d$
by a common factor approaching one from below, then perturb
$a,b,p,k$ by arbitrarily little. The inequalities on the entries,
noises and projections then hold strictly and the clipped action
is continuous. The discarded zero vector $d$ gives $g=s=0$.

For fixed $a,b,u$ and $r=\pm u$, the test \eqref{eq:pivtest}
is separately affine in the four entries of $H$ and the two
noises. We check their $2^6$ endpoint choices, using
$h\in[b-a,1]$, $mk\le0$ and $w_1\in[-1,0]$ when
$i=2$, $\epsilon=-1$, $a\le b$.
For each choice the test is affine in $(p,k)$ along
$a+bk=rp$. The endpoints on $[0,1]\times[-1,1]$ are among
\[
 (0,-a/b),\quad (1,(r-a)/b),\quad ((a+bk)/r,k)\quad(k=\pm1).
\]
For $i=2$, $\epsilon=-1$, $a\le b$ we also split at $k=0$, using $(a/r,0)$ with
both one-sided formulas. Each endpoint is retained on its
polytope in the unit $(a,b,u)$ cube, given by the indicated
order and membership in the rectangle, with the corresponding
sign of $k$ when split.

We triangulate each full-dimensional polytope by coning from its
first vertex to all facets not containing that vertex, recursively
on the facets. Vertices are represented by primitive integer
homogeneous coordinates with positive last entry, sorted
lexicographically. Multiplication by $4b$ at $p=0,1$ and by $4u$
at the other endpoints gives polynomials of degree at most four.
Homogenize to degree four in the coordinates $(a,b,u,1)$
and substitute a nonnegative linear combination of the four
homogeneous vertices. Nonnegative coefficients prove the test
on the closed tetrahedron. Otherwise bisect the longest edge
in ordinary Euclidean coordinates, taking the first pair of
vertex indices in a tie. Replace each endpoint in turn by the
midpoint, leaving the other indices in place. All coefficients
are nonnegative on the terminal tetrahedra reported in the table.
This proves \eqref{eq:pivtest}, contradicting \eqref{eq:pivbad}.
\end{proof}

\subsection{Reduction to zero gain}
We now put the ambiguous row first, as in \eqref{eq:aim}.
Lemma~\ref{lem:zero} covers $\mx z\le1$ and
Lemma~\ref{lem:pivot} covers $\delta\ge1$ for $\mx z>1$.
In the remaining cases $M=\mx z>1$, $\delta<1$, and the
chosen gain lies between zero and the clipped ratio on the
largest coordinate. By Lemma~\ref{lem:pivot}, a strict violation
of \eqref{eq:aim} implies a violation in the same direction at
zero. We work under this assumption.

As before we can choose $d=(a,b)\ge0$ and $z_1=z_0\ge0$.
Since $q\le1/2$, we have $|s|\le1/2$.
By \eqref{eq:defect} applied at zero and by negating $H,x,w$
together, we may assume
\begin{equation}\label{eq:tau}
 c=2-b,\quad E=1-b,\quad 0<\tau=h+f-c\le b-a,
 \quad h>E,\quad f>E+a .
\end{equation}
Here $\lambda$ changes sign under the same negation, so the signed
violation is preserved. By \eqref{eq:L} the sign of the violation
is that of $s\ne0$. Also $z_0>1$ by Lemma~\ref{lem:zero}.
Put $A_0=a/b$ and $U=a+b$. Eliminating $Y$ gives
\begin{equation}\label{eq:bx}
 g=B X+(f+A_0m)s,\qquad B=be+a(h-f)-aA_0m.
\end{equation}
Since $|h-f|\le b$, $|B|\le U$ and $|f+A_0m|\le c$.
Consequently $U|X|>2$. In fact $X=v>0$ since
$X\ge E(z_0-|z_2|)-1\ge-1-E$ and $U(1+E)<2$.
Thus $B$ has the sign of $s$.

If $z_2=t\ge0$, then $az_0+bt\le1$ and
$v\le1+(1-2a)z_0+(1-2b)t$.
For $U\le1$ we have $\min(z_0,t)\le1/U$ and
$v\le2+2(1-U)\min(z_0,t)\le2/U$.
For $U\ge1$ we have $v\le1+\max(0,3-2U)$, using $a\ge U-1$
and $|z_0-t|<1$. Again $U v\le2$. Hence $z_2=-t<0$, and
\begin{equation}\label{eq:jt}
 r=az_0-bt,\qquad \rho=|r|,\quad J=\max(az_0,bt),
 \qquad v\le1+z_0+t-2J .
\end{equation}

We record the two ranges needed in the rest of the proof.
When $M\le2$,
\begin{equation}\label{eq:short}
 2/U<v\le2(2-U)+w_1,\qquad U>1/2,\quad w_1>0 .
\end{equation}
Indeed $U(5-2U)>2$ and $U(2-U)\le1$.
When $M>2$, the failure of \eqref{eq:capx} gives
$\mx x>z_0+t-1$. We claim that
\begin{equation}\label{eq:long}
 J\le1 \qquad (M>2).
\end{equation}
Otherwise \eqref{eq:jt} gives $|Y|>z_0+t-1$. Put $p=1/M$ and
$k=\min(z_0,t)/M\ge1-p$. Since $b|Y|\le av+q$ and $q\le p$,
\[
 (b-a)(1+k-p)+2a(pJ-p)<p^2.
\]
Thus $b-a<p^2$, $b>p$ and $a>p-p^2\ge p/2$. Also $pJ\ge a$,
so
\[
 b\le a+p^2-2a(a-p)_+\le3/4.
\]
For $a\ge p$ use $2a+1/4-2a^2\le3/4$.
Now $2ab\ge p^2$ and $2(1-a)(1-b)\ge1/8$ both exceed
$(b-a)p$, contrary to \eqref{eq:defect} and \eqref{eq:lossdet}
at zero. This proves \eqref{eq:long}.

\subsection{Positive projection}\label{sec:positive}
For $s>0$ we exclude the violation at zero in both ranges.
Use \eqref{eq:tau} to parametrize
\[
 h=E+(b-a)H_0,\qquad f=1-(b-a)F_0,\qquad
 0\le F_0\le H_0\le1 .
\]
Put $P_0=e-A_0(c-h)$ and $Q_0=c-f-A_0m\ge0$.
Then $B=b(P_0+A_0Q_0)>0$. Substituting $z_2=(r-az_0)/b$ gives
\begin{equation}\label{eq:expansion}
 g-cs=\tau B z_0+(P_0m-Q_0 f)r+bP_0 w_1-bQ_0 w_2 .
\end{equation}
Since $z_0-t\le1$, we have $-1\le r\le a$ and
$(b-a)z_0\le b-r$. The following upper bounds $W$ on
$(b-a)z_0$ use $z_0\le2$ or $bt\le1$, respectively,
\[
 W=\begin{cases}
 \min\{b-r,2(b-a)\},&M\le2,\\
 \min\{b-r,(1-A_0)(1+r)/A_0\},&M>2,\ A_0>0,\\
 b-r,&M>2,\ A_0=0.
 \end{cases}
\]
It suffices by \eqref{eq:expansion} to verify
\begin{equation}\label{eq:positive}
 2-(H_0-F_0)BW-(P_0m-Q_0f)r-b|P_0|(1-|r|)-bQ_0\ge0.
\end{equation}
At each endpoint in $r$ we may first increase $W$ since $B>0$.
We verify each resulting test on the full rectangle in $e,m$,
allowing either sign of $B$. The left side is separately concave
in $e,m$, so it suffices to use $e=\pm1$, $m=\pm E$. At these
extremes $|P_0|=eP_0$ since $0\le A_0(c-h)\le1$.

The expression is piecewise affine in $r$. For $M\le2$ take
$r=-1,0,a,2a-b$ and substitute $A_0=(j+\xi)/2$ for
$j=0,1$. These two intervals resolve the sign of $2a-b$.
For $M>2$ the four pairs $(r,W)$ to check are
\[
 (-1,0),\quad (0,b),\quad (a,b-a),\quad (r_*,b-r_*),
 \qquad r_*=A_0(1+b)-1 .
\]
The second pair can overestimate $W$, which is sufficient before
dropping $B>0$. When $A_0=0$ the fourth pair covers the required
endpoint $r=-1$. In the first three tests set $A_0=\xi$.
At $r_*$ use $A_0=\xi/(1+b)$ and $A_0=(1+b\xi)/(1+b)$ to
resolve the sign, multiplying \eqref{eq:positive} by $(1+b)^3$.

The finite coefficient test uses $F_0=H_0 R$
and the four variables $\xi,b,H_0,R$ in the unit cube. For each
variable of degree $n$, replace it by $X/(X+Y)$ for a fresh pair
of nonnegative variables and multiply by $(X+Y)^n$. Thus each
power $j$ contributes $X^j(X+Y)^{n-j}$. All coefficients are
nonnegative in the $32$ and $20$ respective polynomials.
This proves \eqref{eq:positive} and excludes $s>0$.

\subsection{Negative projection}
Suppose $s=-l<0$. We have $x=(v,-w_*)^{\mathsf T}$, where
$w_*=(av+l)/b>0$. In particular $\lambda\ge0$.
By \eqref{eq:L}, a violation gives
\begin{equation}\label{eq:kbad}
 0\le K=2-L<(\tau-\lambda)l\le(b-a)l .
\end{equation}
Since $B<0$, \eqref{eq:bx} gives $af-be>a(h-A_0m)\ge0$
and $bh-am>0$.

We first show $z_0>t$ in both ranges. If $r<0$, use
$w_1\le1-\rho$, $w_2\le1$ and $\det H\ge hf-E$ to obtain
\begin{align}
 L&\le U(1-\rho)+b(1-a)+aE+(E-hf)\rho,\notag\\
 K&\ge 2(1-a)E(1-\rho)+C_0\rho,\qquad
 C_0=2ab+1-a+hf .\label{eq:c0}
\end{align}
Here $C_0\ge1+ab+E^2\ge1$ by \eqref{eq:tau}, and
$C_0\ge2-U$ since $hf\ge h+f-1>E$.
If $t\ge z_0$ then $r<0$ and $\rho\ge(b-a)z_0$, contradicting
\eqref{eq:kbad}. Thus $z_0>t$ and the scalar ratio uses the
first coordinate.

\noindent\textbf{Case 1. $M\le2$.}
Let $\omega=1-\rho-w_1\ge0$. Since $w_1>0$ by \eqref{eq:short},
we can replace $U(1-\rho)$ by $U w_1$ in the upper bound on
$L$ in \eqref{eq:c0}. For $r\ge0$ we instead use
$\det H\le 1-a+E$. Consequently
\begin{equation}\label{eq:omega}
 K\ge U\omega+2(1-a)E(1-\rho)+
 \begin{cases}2ab\rho,&r\ge0,\\ C_0\rho,&r<0.\end{cases}
\end{equation}
We have $\lambda<\tau\le1$. By \eqref{eq:gain},
$v=h z_0-mt+w_1$ and $\tau\le h-E$,
\begin{equation}\label{eq:gainlower}
 z_0(\tau-\lambda)
 \le -E(z_0-t)-w_1+(1-z_0+t)\frac{v}{\min(v,w_*)}.
\end{equation}
Also $b(1-z_0+t)\le a-r$ since $z_0>1$.
For $w_*\ge v$ the right side of \eqref{eq:gainlower} is
at most $\omega+\rho-(z_0-t)$, and for $w_*<v$ it is at most
\[
 \omega+\rho-\frac{rv+l}{av+l}.
\]
If $r\ge0$, both bounds are at most $\omega$, using
$r\le z_0-t$ and $\rho\le1$. Then
$z_0K<\omega l\le U\omega$, contrary to \eqref{eq:omega}.

If $r<0$, then $l>K\ge\rho$ and
\[
 z_0(\tau-\lambda)
 \le\omega+\rho+\max\left(0,\frac{\rho v-l}{av+l}\right).
\]
A vanishing positive part would give
$z_0K<(\omega+\rho)l\le U\omega+C_0\rho$.
Otherwise, since $v\le(2-U)z_0+1-\rho$,
\begin{align*}
 z_0 K &<\omega l+\rho l+\rho v-l
 \le\omega l+\rho(v-1+\rho)\\
 &\le z_0(U\omega+C_0\rho).
\end{align*}
Both alternatives contradict \eqref{eq:omega}.

\noindent\textbf{Case 2. $M>2$.}
Now $\lambda=0$. Write $p=1/z_0\le1/2$, $k=t/z_0$
and $W=1-\rho$. By \eqref{eq:long}, $a\le p$.
Since $z_0-t\le1$,
\[
 r\le b-(b-a)z_0\le2a-b.
\]
Thus $\rho\le1/2$ for $r\ge0$, and for $r<0$ this follows from
\eqref{eq:c0} and \eqref{eq:kbad}. We have $s\ge-q\ge-p$.
Adding $W(ps+p^2)\ge0$ to $L+\tau p$ cancels the term in
$be$ when $w_1$ is increased to $W$. Indeed the coefficients of
$w_1,w_2$ are positive. Using $a-bk=rp$ and increasing $w_2$
to one gives
\begin{align*}
 2&<L+\tau p+W(ps+p^2)\\
 &\le(hf-me)r+Wfrp+(b+Wa)h-am(1+Wk)\\
 &\qquad+Wp(aW+b+p)+(b-a)p .
\end{align*}
Using $p\le1/2$, $k\le1$ and $0<h\le1-a$, $0<f\le1$,
the right side is at most
\begin{align*}
 T_0={}&(b+Wa)(1-a)+a(1-b)(1+W)\\
 &+\tfrac12\big(W(aW+b+1/2)+b-a\big)+(1-b)\rho
\end{align*}
for $r<0$, and at most $T_1=T_0+(1-a+W/2)\rho$ for $r\ge0$.
Both expressions are nondecreasing in $b$ since
$4-6a+(2a-3)\rho\ge0$ for $a,\rho\in[0,1/2]$.

When $r\ge0$, substitute $b=2a-\rho$ and $d_0=1-2a$.
The resulting gap is
\[
 2-T_1=\tfrac14(7-3\rho)d_0^2+
 \rho\big(1-3\rho/4-(1/2+\rho/4)d_0\big)\ge0.
\]
When $r<0$ and $2a+\rho\le1$, substitute $b=2a+\rho$
and $d_0=1-2a-\rho$. This gives
\[
 2-T_0=\tfrac14(7-3\rho)d_0^2+
 \rho\big(1-\rho/2+(1/2-3\rho/4)d_0\big)\ge0 .
\]
Finally, if $r<0$ and $2a+\rho\ge1$, at $b=1$ we obtain
$T_0=(3-2a-\rho)(3+2a-2a\rho)/4\le2$.
This excludes the last violation and proves Lemma~\ref{lem:scalar}.

\section{The prediction following a switch for \texorpdfstring{$D\ge2$}{D at least two}}\label{sec:sections}

At an immediate switch in Lemma~\ref{lem:sections} both rows
use only the most recent observation. At a delayed switch each
row uses it alone unless its prediction radius is too large.
To control the next prediction we estimate how far a surviving
pair lies from both endpoints of the one-observation interval.
We work with normalized rows as in \eqref{eq:oneobs}. A translation
of a row set cancels from the centered prediction. The four domains
below distinguish the two immediate tests and the two choices
at a delayed switch.

\subsection{A sufficient inequality}
As in Section~\ref{sec:continue} put $q=1/D$, $T=2+2D$ and
$C=DT=P(D)-1$. Write $R_j=\rad(B_j(Z,V)V)$ and let
$m_j=\midpt(E_j V)$.
Take two rows $f\pm d$ in $E_i$ still consistent with the next
state $W$, and any row in the other set consistent with $W$.
Put $a=|d_1|$, $b=|d_2|$, $\alpha=|d_i|$, $s=dV$ and
$F=|fV-m_i|$. We have $|s|\le q$, and
\[
 |W_i|\le D F+1-D|s|,\qquad
 |W_j|\le D R_j+1\quad (j\ne i).
\]
The first estimate follows by averaging the rows and using the
two disturbance bounds. Thus $|Dd W|\le C$ follows if
\begin{equation}\label{eq:firstloss}
 aR_1+bR_2-\alpha(R_i-F+|s|)\le 2+(2-a-b)q .
\end{equation}

Suppose that $fV$ is at distance at least $D_0$ from both
endpoints of $B_i(Z,V)V$. If $E_i=B_i(Z,V)$, then
$F\le R_i-D_0$. For a smaller set the endpoint on the far side
of $fV$ from $m_i$ is at least $|s|$ from $fV$, since
$fV\pm s\in E_i V$. The other endpoint is at most $2R_i-D_0$
away. Hence $2F\le2R_i-D_0-|s|$.
Take $\nu=1$ if $E_i=B_i(Z,V)$ and $\nu=2$ for the latter
estimate when $E_i\subsetneq B_i(Z,V)$. Then $\nu=2$ requires $R_i>T$.
By \eqref{eq:firstloss} it suffices to prove
\begin{equation}\label{eq:target}
 \nu\big(2+(2-a-b)q-aR_1-bR_2\big)
     +\alpha\big(D_0+(2\nu-1)|s|\big)\ge0 .
\end{equation}

\subsection{Support and loss at the two endpoints}
After a signed permutation write
\[
 p=1/\mx Z,\quad pZ=(1,k)^{\mathsf T},\quad
 pV=(x,\epsilon y)^{\mathsf T},
\]
where $0\le k\le1$, $x,y\ge0$ and $\epsilon\in\{1,-1\}$.
We may also reverse $V$ and both row sets, which preserves
\eqref{eq:firstloss}. Here $\mx Z>0$ and $p\le1$.
Indeed \eqref{eq:sum} implies $\mx Z>D/2\ge1$.
First suppose $k>0$. Write $L=1+k+p$,
$c_j=(L-|pV_j|)/2$ and $w=(1,k,p)$. A row $\ell$ explaining
$V_j$ can be represented by
\[
 P=(\ell_1,k\ell_2,p\xi),\qquad |P_r|\le w_r,\qquad
 \sum_rP_r=pV_j,
\]
where $\xi$ is its disturbance. Thus $p\ell V=\theta P^{\mathsf T}$
for $\theta=(x,\epsilon y/k,0)$. Order the three ratios
$\theta_H\ge\theta_M\ge\theta_L$, using $H,M,L$ as indices
only in subscripts of this calculation. For $pV_j\ge0$ and
$c=c_j$, an upper endpoint uses
\[
 P_H=2\min(w_H,L-c)-w_H,\qquad
 P_L=w_L-2\min(w_L,c).
\]
Indeed we start at $-w$ and allocate $2(L-c)$ to the coordinates
in descending order of their ratios up to the allowed maxima.
Moving any available mass to a larger ratio increases the
objective. The lower endpoint uses the reverse order.
A negative observation interchanges the endpoints up to sign.
Consequently with $B_r(c)=\min(w_r,L-w_r,c)$ we have
\begin{equation}\label{eq:ordered}
 pR_j=B_H(c_j)(\theta_H-\theta_M)+B_L(c_j)(\theta_M-\theta_L).
\end{equation}

We orient the pair so $d=(e a,-b)$, $e=\pm1$, and introduce
\begin{equation}\label{eq:rowsigns}
 u=kb,\quad v=p|dZ|,\quad ea=u+\sigma v,\qquad
 (\sigma,e)\in\{(+,+),(-,+),(-,-)\}.
\end{equation}
These choices exhaust the possibilities since $u\ge0$.
The absolute half-differences of the three weighted coordinates
are $(d'_1,d'_2,d'_3)=(a,u,v)$. Their signed sum is zero, so
their maximum $h$ equals half their sum. Therefore $h\le c_i$.
The center of the pair lies in the same section with weights
$w_r-d'_r$, total weight $L-2h$ and $c_i$ replaced by $c_i-h$.
For $pV_i\ge0$ take $(C'_H,C'_L)=(L-c_i,c_i)$ at the upper
endpoint and $(c_i,L-c_i)$ at the lower endpoint. For $pV_i<0$
negate $P$ and interchange the endpoints. With $C'=C'_r$ for
$r=H,L$, the loss in that extreme coordinate is
\begin{multline}\label{eq:coordinate}
 2\big(\min(w_r,C')-\min(w_r-d'_r,C'-h)\big)-d'_r\\
 =d'_r+2\big(h-d'_r-(C'-w_r)_+\big)_+ .
\end{multline}
The middle ratio multiplies the unchanged observation. Thus the
sum of the two losses times their respective ratio differences,
divided by $p$, bounds the distance from the endpoint from below.

Put $\eta=|kx-\epsilon y|/p$, and take $\tau$ so that
$p\eta=\tau(kx-\epsilon y)$. Formula \eqref{eq:ordered} gives
\begin{equation}\label{eq:radius}
 R_j=N(c_j)x+\mu(c_j)\eta .
\end{equation}
Table~\ref{tab:orders} gives the coefficients in \eqref{eq:radius}
for each order, independently of the plant row $i$.
Ties allow either order. The entries use
$J_{m,l}(c)=\min\{1,(1-l)/m,(c-l)_+/m\}$.

\begin{table}[htbp]
\caption{Orders of the ratios in \eqref{eq:ordered}}\label{tab:orders}
\centering
$\displaystyle
\begin{array}{cclcll}
 \text{order}&\epsilon&\text{condition}&\tau&N(c)&\mu(c)\\ \hline
 0&+& y\ge kx &-& J_{p,0}(c)&J_{k,0}(c)\\
 1&+& y\le kx &+& J_{p,0}(c)&J_{k,p}(c)\\
 2&-& \text{all} &+&J_{p,k}(c)&J_{k,0}(c)
\end{array}$
\end{table}

For example, in order 1 the high and low indices are 1 and 3.
The coefficient of $\eta$ is $(B_1(c)-B_3(c))/k$.

Let $K=0$ when $\sigma=+$ or the order is 0, and otherwise
put $K=\min\{u,v,(L-c_i-1)_+\}$. For either endpoint we may use
\begin{equation}\label{eq:shrink}
 D_0=(v/p)x+(b-2K/k)\eta .
\end{equation}
In order 2 we may also use
\begin{equation}\label{eq:shrinkalt}
 D_0=((v-2K)/p)x+b\eta .
\end{equation}
Indeed in order 0, indices 2 and 3 lose at least $u,v$,
respectively. For orders 1 and 2, index 1 is high.
When $\sigma=+$ it loses at least $a=u+v$. When $\sigma=-$
we have $h-a=\min(u,v)$, so \eqref{eq:coordinate} gives loss
at least $a+2(h-a-K)=u+v-2K$.
Using loss at least $v$ for index 3 in order 1 proves
\eqref{eq:shrink}. In order 2 the low index 2 loses at least $u$.
This gives \eqref{eq:shrinkalt}, hence also \eqref{eq:shrink}
since $\eta\ge kx/p$.

\subsection{Four domains for the polynomial inequalities}
We give the finite verification of \eqref{eq:target}. The
calculation uses linear inequalities for many of the constraints,
retaining two nonlinear identities in the estimates. Throughout
we take
\begin{equation}\label{eq:base}
 0<p,k\le1,\quad 0\le u\le k,\quad 0\le v\le p,\quad
 0\le a=e(u+\sigma v)\le1 .
\end{equation}
The response variables $x,y$ range from zero to $X_*,Y_*$
respectively. The upper endpoint for the coordinate of row $i$
is $L-2h$, the other is $L$. We impose the following additional
conditions.
\begin{enumerate}
\item For \eqref{eq:capx} we take $\nu=1$, $p\le1/2$,
$k+p\ge1$, $0\le q\le1/2$. We cap both upper endpoints by
$L-2p$, splitting at $h=p$.
\item For \eqref{eq:sum} we take $\nu=1$ and $p/2\le q\le1/2$.
Here $p\ge q$ in the actual problem. From
\[
 2L-2h\ge x+y>2p+2p/q\ge2p+2
\]
we obtain $p/2\le q$, $k\ge h$, $1+k-h\ge2p$.
We impose the latter two inequalities in \eqref{eq:base}
and raise the lower endpoints of $x,y$ to
$2+2p-Y_*,2+2p-X_*$, respectively.
\item For $\mx Z\ge D$ and $E_i=B_i(Z,V)$ we take $\nu=1$ and
$p\le q\le1/2$.
\item For $\mx Z\ge D$ and $R_i>T$ we take $\nu=2$ and
$p\le q\le1/2$. We will also use the restriction $R_i>T$.
\end{enumerate}

In domain 4, for $\sigma=+$ and order 0 of Table~\ref{tab:orders},
$R_i\le x+(y-kx)/p$ gives
\[
 2p/q<p(R_i-2)\le1+(k-p)(1-x).
\]
If $k\le p$ the upper bound is at most
$1+(p-k)(k+p)\le5/4$. Otherwise it is at most $1+k-p\le2-p$,
so $p\le2/5$. For $w=k-p$ we use the bounds in Table~\ref{tab:split}.

\begin{table}[htbp]
\caption{Domain 4 with $\sigma=+$ and order 0}\label{tab:split}
\centering
$\displaystyle
\begin{array}{c|cc}
 &\text{upper bound on }p&\text{lower bound on }q\\ \hline
 w\ge3/4&1/4&p\\
 1/2\le w\le3/4&2/5&8p/7\\
 1/4\le w\le1/2&3/8&4p/3\\
 w\le1/4&5/16&8p/5
\end{array}$
\end{table}

To express \eqref{eq:target} as a polynomial we keep $s$ as
a variable with $|s|\le q$. By \eqref{eq:rowsigns},
\begin{equation}\label{eq:transfer}
 A_1=pa\eta=e\tau(kps-\sigma v\epsilon y),\qquad
 A_2=pb\eta=\tau(ps-\sigma v x),\qquad
 ps=eax-\epsilon b y .
\end{equation}
For $n_j=2pN(c_j)$, $l_j=2k\mu(c_j)$ we use
\begin{align}
 2kp(aR_1+bR_2)&=(ka n_1+u n_2)x+l_1A_1+l_2A_2,\notag\\
 2kp\alpha D_0&=2k\alpha(v-d_x)x+2(u-d_\eta)A_i ,
 \label{eq:replace}
\end{align}
where $(d_x,d_\eta)=(0,2K)$ for \eqref{eq:shrink} and
$(2K,0)$ for \eqref{eq:shrinkalt}. Here $k\alpha$ equals $ka$ or $u$ according to $i$. Let $F_0$ be the left side of \eqref{eq:target}
multiplied by $2kp$ with the substitutions
\eqref{eq:transfer}--\eqref{eq:replace}. We verify
\begin{equation}\label{eq:polycert}
 F_0+\lambda_0 G_0+\lambda_1 G_1\ge0,\qquad
 G_0=2p(ekax-\epsilon u y-kps),
 \qquad \lambda_0\in\R,\quad\lambda_1\ge0 .
\end{equation}
Since $G_0=0$, it suffices to use any $G_1$ nonpositive
at the data in question. First try $G_1=0$. Domain 2 also
allows, in order,
\[
 2+2p-x-y,\qquad J=2p-q(x+y-2p),\qquad kpJ .
\]
In domain 4, outside the case in Table~\ref{tab:split}, we also allow
\begin{equation}\label{eq:wide}
 2kp^2 b(2+4/p-2q/p^2-R_i),\qquad 2kpb(6-R_i).
\end{equation}
Indeed $T=2+2/q\ge6$ and $1/q\ge2/p-q/p^2$.
For \eqref{eq:wide} use $2kpbR_i=u n_i x+l_iA_2$.
The two expressions are then polynomials on each piece.

\subsection{Interpolation and verification}\label{sec:interpolate}
For each orientation in \eqref{eq:rowsigns}, order in
Table~\ref{tab:orders} and choice of $i$, the polynomials
in \eqref{eq:polycert} are affine in $q,s$ on each sign of $s$.
For $q$ use the two endpoints specified for the domain, using
Table~\ref{tab:split} when applicable. For $s$
use $0,q,-q$, retaining only the permitted signs. In order 0 with
$\sigma=-$ we have $s\le0$, and in order 1 with $\sigma=+$ we
have $s\ge0$ by \eqref{eq:transfer}. If $e\ne\epsilon$ we use
$es\ge0$. No ordering restriction between $x$ and $y$ is needed
in the polynomial tests once these choices have been made.

For orders 1 and 2 we first split the base in \eqref{eq:base}
at $k+p=1$. For either response variable the breakpoints of
$n_j,l_j$ in the three orders lie in the following lists,
respectively,
\[
 (L-2k,L-2p),\qquad(L-2p,1-k-p,L-2),\qquad
 (L-2k,1-k-p,L-2).
\]
For the variable of row $i$ when $K$ can be nonzero add
$2-L,2-L+2\min(u,v)$, using $\min(u,v)=v$ for $e=+$
and $u$ for $e=-$ in this case.
Adjoin the endpoints of the response interval. For each possible
adjacent pair in the interval, impose the linear conditions that
order the pair and place each remaining breakpoint on one side
or the other of it. This gives intervals for $x,y$ with affine
endpoints on polytopes in $(p,k,u,v)$. On each interval,
$n_j,l_j,2K$ are affine. Ties are covered by closed cells.
Equivalently these are subdivisions of the full-dimensional
domains before the ordering restrictions on the responses.
All boundary values follow by continuity within the closed pieces.
For instance, in domain 1 with $\sigma=e=-1$ we have $h=v\le p$,
so the part with $h=p$ is included on the $h\le p$ side.

Triangulate each base polytope as in Section~\ref{sec:clipped}.
One can form the vertices by successive half-space cuts of the
unit four-cube, retaining the vertices on the allowed side and
intersecting the cutting plane with each crossing edge. For the
edges use pairs of vertices whose common active planes have rank
three. As a check one may integrate the product of the two response
interval lengths over the base before and after subdivision. On
a four-simplex of volume $V_0$ with lengths $f_j,g_j$ at the five
vertices this integral is
\[
 V_0\big((\textstyle\sum_j f_j)(\sum_j g_j)+\sum_j f_jg_j\big)/30 .
\]
The sums agree in every domain.

For each base simplex take both $y$ endpoints. The polynomials
are affine in $y$ and at most quadratic in $x$. Interpolate
$x=(1-t)x_-+t x_+$, using the coefficients in
$(1-t)^2,2t(1-t),t^2$. These are the values at the two
endpoints and the middle coefficient
$2f(1/2)-(f(0)+f(1))/2$ for a polynomial $f(t)$.
Each coefficient is of degree at most four in $(p,k,u,v)$.
As in Section~\ref{sec:clipped}, homogenize to degree four
and expand in the five homogeneous vertices. A single pair of
rational multipliers in \eqref{eq:polycert} must give nonnegative
coefficients for all endpoint choices and all monomials on that
simplex. The test is a system of linear inequalities in two
unknowns. For fixed $\lambda_1$ compare the lower and upper
bounds on $\lambda_0$ and retain inequalities independent of
$\lambda_0$. The resulting bounds on $\lambda_1$ are linear.
Take the least feasible nonnegative $\lambda_1$ when one exists.
For $\lambda_0$ use the largest lower bound if present, otherwise
the smallest upper bound, or zero if neither exists. We substitute
both multipliers back into every coefficient and check all signs
after clearing the positive denominators. This proves
\eqref{eq:polycert} on the whole piece.

We try \eqref{eq:shrink} first and also \eqref{eq:shrinkalt}
in order 2 when $\sigma=-$. For each loss we try $G_1=0$
before the other choices of $G_1$ allowed in that domain.
Different simplices may require different losses or multipliers.
If all tests fail, we bisect a base edge and test both children.
In domains 2--4 we take the longest edge as in
Section~\ref{sec:clipped}.

In domain 1 the only choice is $G_1=0$. We choose an edge using
the first conflict between coefficients in the last test.
For reproducibility, scan coefficients in the order
of the $y$ endpoints, the two endpoint coefficients in $x$
followed by the middle one, the signs $0,+,-$ of $s$ as
permitted, then the $q$ endpoints. Within each polynomial use
lexicographic order on exponents starting from the last vertex.
Retain the first occurrence of each tight bound. When the current
lower bound exceeds the upper bound, subtract the exponent vector
giving the upper bound from that giving the lower one. Bisect
the edge joining a maximum and a minimum of the difference.
For each extremum choose the least vertex index attaining it,
counting from the first vertex, even though the monomial scan
starts comparison at the last. For identical exponent vectors
or a negative constant constraint take the first two vertices
with positive exponents in increasing index order, reverting
to the longest edge if there is only one.

Summing over $i$, $(\sigma,e)$ and the three orders gives the
following counts. The last column records the number of terminal
simplices on which the second multiplier is positive.
\[
\begin{array}{c|rrrr}
 \text{domain}&\text{initial}&\text{terminal}&
       \text{max. depth}&\lambda_1>0\\ \hline
 1&894&910&3&0\\
 2&462&547&7&35\\
 3&1710&1854&7&0\\
 4&2394&2533&6&63
\end{array}
\]
All terminal simplices pass. This proves \eqref{eq:target} for
$k>0$.

\subsection{A zero regressor coordinate}
Only domains 3 and 4 can have $k=0$. Here the second coefficient
in each row is free. The exact radius and a lower
bound on the loss are
\[
 R_j=x\min(1,c_j/p)+y/p,\qquad
 D_0=|dZ|x+by/p .
\]
Indeed the interval of the first coefficient is
$[-1,1]\cap[pV_j-p,pV_j+p]$. Passing to a pair center moves
both ends in by $a=p|dZ|$ in row $i$. We justify
\eqref{eq:target} with these formulas by a limit of the proven
inequalities. Keep $p,q$ fixed and let $k$ decrease to zero
from above, multiplying both $d$ and $V$ by $1-\sqrt{k}$.
Then $|dZ|\le1$, $|s|\le q$ and the response bounds hold for
small $k$ since the changes due to the new regressor coordinate
are $O(k)$. In \eqref{eq:radius}, $c_j\ge k$ for small $k$.
If $y>0$ the order is 0 or 2 and $\mu(c_j)=1$.
If $y=0$ then $\eta\to0$. In both cases the radii converge to
the indicated values, so a strict $R_i>T$ persists. Either
loss used in the polynomial tests is at most $(v/p)x+b\eta$.
Replacing it by this upper bound only increases the left side
of \eqref{eq:target}, and the new expression converges to the
one required. This proves Lemma~\ref{lem:sections}.

\section{Two successive predictions with a small preceding state}
\label{sec:terminal}

We prove Lemmas~\ref{lem:terminal} and \ref{lem:departure}.
The estimate for $x_{t+2}$ in Lemma~\ref{lem:terminal} compares
the center of a surviving pair with the midpoint used at the
switch. For $x_{j+3}$ we also need the location of the following
observation in its interval. Near an endpoint, any two rows
explaining the observation have nearly equal evaluations at the
preceding state. This restricts their evaluations in other
directions through a two-dimensional determinant. We derive the two
inequalities first, then give the integer enclosures that verify
them on their full domains.

\subsection{Support of a box cut by one observation}
We divide rows by $D$. Here $q=1/D\in[1/2,3/4]$ for
Lemma~\ref{lem:terminal} and $q\in[1/4,1/2]$ for
Lemma~\ref{lem:departure}. As in Appendix~\ref{sec:sections},
$T=2+2D=2+2/q$. Write $[L,Z]=L_1Z_2-L_2Z_1$ for columns $L,Z$ and put
\[
 U_L(C;A,B,e)=
  \max\{fL: |f_1|\le A,\ |f_2|\le B,\ |fZ-C|\le e\}.
\]
The dependence on $Z$ is implicit. For nonnegative caps and a
nonempty feasible set put $c_1=A$, $c_2=B$. The support is
\begin{equation}\label{eq:measured}
 \min\left\{ A|L_1|+B|L_2|,\ 
 \min_{i:Z_i\ne0}
 \frac{C L_i\sgn Z_i+e|L_i|+c_{3-i}|[L,Z]|}{|Z_i|}
 \right\},
\end{equation}
where an empty inner minimum is $+\infty$. Indeed, by linear programming duality the
maximum is the minimum over $\lambda\in\R$ of
\[
 A|L_1-\lambda Z_1|+B|L_2-\lambda Z_2|+C\lambda+e|\lambda|.
\]
This follows by using the difference $\lambda$ of the two slab
multipliers and minimizing their sum for fixed difference. The
piecewise affine function is bounded below. Its minimum occurs
at $0$ or at one of the ratios $L_i/Z_i$.

By interchanging coordinates and signing the axes we can treat
the ambiguity in the first row with normalized pair $p\pm d$,
$d=(a,-b)$, $0\le a,b\le1$. Suppose first that the preceding
action at $Z/D$ was zero with observation $V$, and let $g=|dZ|$.
Then $p$ has caps $1-a,1-b$ and $|pZ-V_1|\le1-g$.
Write $z=|Z_1|$, $h=|Z_2|$, $v=|V_1|$, $w=|V_2|$. In particular
\begin{equation}\label{eq:firstV}
 v\le1+(1-a)z+(1-b)h-g,\qquad w\le1+z+h .
\end{equation}
For $\epsilon=\pm1$ define
\begin{align*}
 H_\epsilon(L)&=U_L(\epsilon v;1,1,1),&
 J_\epsilon(L)&=U_L(\epsilon w;1,1,1),\\
 U_\epsilon(L)&=U_L(\epsilon v;1-a,1-b,1-g),&
 R(L)&=(H_+(L)+H_-(L))/2,\\
 S(L)&=(J_+(L)+J_-(L))/2.
\end{align*}
We also put
\begin{align*}
 B_0(L)&=\max_{\epsilon=\pm1}
 \left(U_\epsilon(L)+\frac{H_{-\epsilon}(L)-H_\epsilon(L)}2\right).
\end{align*}
Here $R(L),S(L)$ are the radii of $B_i(Z,V)L$ for the two
rows in \eqref{eq:oneobs}. The deviation of $pL$ from
the midpoint of $B_1L$ is at most $B_0(L)$. This uses both
endpoints of $B_1L$, with the signs interchanged for $V_1<0$.
For any $u\in B_1$ and any $l,k\in B_2$ we also have
\begin{equation}\label{eq:measuredpair}
 |(p-u)L|/2\le B_1'(L):=
 \tfrac12\max_{\epsilon=\pm1}\{U_\epsilon(L)+H_{-\epsilon}(L)\},
 \qquad |(l-k)L|/2\le S(L).
\end{equation}
These bounds are invariant under reversing $L$ or $Z$, because
they use both signs of the center.

\subsection{The second successor}\label{sec:second}
For Lemma~\ref{lem:terminal} let $Z=D x_{t-1}$, $V=x_t$
at the switch. Take the pair
$p\pm d$ and a second row $l$ still possible at $x_{t+1}$.
Write $m_i$ for the two prediction midpoints at $V$ in normalized
units. Set
\[
 r=|dV|\le q,\qquad F=|pV-m_1|,\qquad G=|lV-m_2|.
\]
We have $x_{t+1}=D(pV-m_1,lV-m_2)^{\mathsf T}+\xi$ with
$|\xi_1|\le1-Dr$ and $|\xi_2|\le1$. To bound the prediction
radius at $x_{t+1}$ by $P(D)-1$ it suffices to prove
\begin{equation}\label{eq:mixedgoal}
 a(F-r)+bG\le2+(2-a-b)q .
\end{equation}
In fact the upper bound on $|D d x_{t+1}|/D^2$ also includes
$q(a+b)$. The action there is functional centering if the next
restart has not already occurred.

The selected sets lie in the respective $B_i$. Reflection of
$pV,lV$ about $m_1,m_2$ gives rows $u,k$ in the selected sets
with $F=|(p-u)V|/2$ and $G=|(l-k)V|/2$. Thus
\begin{align}
 F&\le\min\{R(V)-r,B_1'(V),U_V(0;1-a/2,1-b/2,1-g/2)\},
 \notag\\
 G&\le S(V)\le U_V(0;1,1,1).\label{eq:mixedbounds}
\end{align}
For the first term use the two surviving evaluations $pV\pm r$.
For the last term in the first line, $(p-u)/2$ satisfies the
indicated caps since $p\pm d,u\in B_1$.
If the first row uses $B_1$ itself, also $F\le B_0(V)$.

We use an additional estimate near $a=0$, $b=1$.
Put $\epsilon=1-b$ and suppose $b>0$. Then $bh\le az+g$ and
$bw\le av+r$. From $b|[V,Z]|\le rz+gv$,
\eqref{eq:measured} and \eqref{eq:firstV} we get
\[
 bG-r\le\min\{a+b,(b+g)/z\}\,v,\qquad
 v\le(1-a+\epsilon a/b)z+1-g+\epsilon g/b .
\]
At $z=0$ we use $a+b$ for the minimum.
The product of the minimum and the last affine bound is
nondecreasing up to $z=(b+g)/(a+b)$ and nonincreasing thereafter.
At this point it equals
\[
 2-2\epsilon(1-g)+a(-2g+2\epsilon+2\epsilon g/b).
\]
Using $(1-a)r\le(1-a)q$ it suffices for \eqref{eq:mixedgoal} that
\begin{equation}\label{eq:axialmixed}
 a(F-2g+2\epsilon+2\epsilon g/b)
 \le\epsilon(q+2(1-g)).
\end{equation}

For the subdivision put $M=\mx Z$. We have $M\le6$, since
every state where \eqref{eq:wait} holds has norm at most three.
Indeed the last alternative in \eqref{eq:wait} gives that bound
from the preceding zero action and $\mx Z\le1$ at that test.
The three regions for \eqref{eq:mixedgoal} are as follows.
\[
\begin{array}{cl}
 \text{Region}&\text{Conditions}\\ \hline
 1&1\le M\le6,\quad\mx V\ge5/4,\quad\on V\ge2,\quad F\le B_0(V)\\
 2&1\le M\le6,\quad\mx V\ge5/4,\quad\on V\ge2,\quad R(V)\ge T\\
 3&M\le1,\quad\on V\ge T
\end{array}
\]
All three regions use \eqref{eq:mixedbounds}. They cover the switch
by \eqref{eq:wait}, \eqref{eq:selection} and $1+q/2\ge5/4$.
Only in region 1 do we use $F\le B_0(V)$, since there we treat
the first row with $B_1$ itself. In regions 2 and 3 that row
may retain more observations than the second.

\subsection{The third and later successors}
Take $j\ge t$ and write
\[
 Z=D x_{j-1},\qquad V=x_j,\qquad X=x_{j+1}/D,\qquad y=x_{j+2}.
\]
We assume that the restart, if any, occurs no earlier than $x_{j+3}$.
If $\mx Z\ge3/(2-q)$, then Proposition~\ref{prop:reflect}
at $j$ gives $\mx{x_{j+3}}\le P(D)$. Indeed all selected sets
retain the observation on $Z/D$, and
$3D^2/\mx Z+3D\le P(D)-1$. Hence we may assume $\mx Z\le3/(2-q)\le12/5$.
We check three domains for Lemma~\ref{lem:terminal} and a fourth for
Lemma~\ref{lem:departure}.
\begin{enumerate}
\item At $j=t$ and $\mx Z\le1$ use $\on V\ge T$, $\mx V\ge1+q/2$.
\item At $j=t$ and $1\le\mx Z\le D$ use $\on V\ge2$, $\mx V\ge1+q/2$.
\item In the remaining cases of Lemma~\ref{lem:terminal} use $D\le\mx Z\le3/(2-q)$, $\mx V\ge1$.
Indeed if $j>t$ then $x_{j-1}$ lies outside the unit square.
\item At an immediate switch with $D\ge2$ and $M\le2$ under
\eqref{eq:sum}, take $j=t$ and use $\on V\ge T$, $\mx V\ge1+q/2$.
Here $1/4\le q\le1/2$.
\end{enumerate}
In all four domains $\mx X\ge q$. In domains 1, 2 and 4,
$\mx{Z/D}\le1$ implies $R(V),S(V)\le T$ by the three-transition
upper bound \eqref{eq:third}, applied with $x_1=Z/D$, $x_2=V$.
Thus both rows use exactly the most recent observation at the switch.

Let $\mathcal A_i$ be the normalized row sets used to center
at $V$, and let $\mathcal A_i'$ denote those used at $DX$.
By \eqref{eq:updates} each $\mathcal A_i'$ is contained in the
intersection of $\mathcal A_i$ with the observation strip on $V$.
Take $p\pm d\in\mathcal A_1'$ and $l\in\mathcal A_2'$ still
possible after observing $y$. Write $m_i=\midpt(\mathcal A_i' X)$.
Choose $u\in\mathcal A_1'$ minimizing $uX$ if $pX\ge m_1$ and
maximizing it otherwise. Choose $k\in\mathcal A_2'$ in the same
way for $l$. Put
\begin{gather*}
 E_1=(p-u)/2,\quad E_2=(l-k)/2,\quad F=|E_1X|,\quad G=|E_2X|,\\
 g=|dZ|\le1,\quad r=|dV|\le q,\quad s=|dX|\le q^2.
\end{gather*}
If $pX\ge m_1$, the upper endpoint is at least $pX+s$ and
the lower one is $uX$. Thus $pX-m_1\le F-s/2$. Interchanging
the endpoints gives the other sign. With $e=(pX-m_1,lX-m_2)^{\mathsf T}$
we obtain
\[
 |e_1|\le F-s/2,\qquad |e_2|\le G,\qquad
 y=D^2 e+\xi,\quad |\xi_1|\le1-D^2s,\quad|\xi_2|\le1.
\]
Here the factor $D^2$ comes from both $x_{j+1}=DX$ and the
normalization of the rows. Consequently
\[
 \frac{|D d y|}{D^2}\le
 \frac{a(F-s/2)+bG}{q}+q(a+b)-\frac{as}{q}.
\]
To bound $\mx{x_{j+3}}$ by $P(D)$ after centering at $y$,
it therefore suffices to prove
\begin{equation}\label{eq:terminalgoal}
 a(F-3s/2)+bG\le q\big(2+(2-a-b)q\big).
\end{equation}

For either of the two preceding observations consider a centered
interval of evaluations of radius at most $U$, with observation
$c$ and noise radius $\eta$. The surviving centered evaluations
belong to $[-U,U]\cap[c-\eta,c+\eta]$. Their half-differences
have modulus at most
\begin{equation}\label{eq:terminalwidth}
 \min\{\eta,(U+\eta-|c|)/2\}.
\end{equation}
Suppose the centered evaluations $p_0\pm r_0$, $r_0\ge0$, survive.
Let $\sigma=\sgn c$ with $\sgn0=1$, and let $f_0$ minimize the
signed evaluation before the observation. Then
$\sigma p_0\ge |c|-\eta+r_0$, and $-\sigma f_0\ge \sigma p_0+r_0$
by symmetry of the centered interval. Every surviving $u_0$
satisfies $\sigma u_0\ge |c|-\eta$. Hence
\begin{equation}\label{eq:terminaldirection}
 \sigma(p_0-f_0)/2\ge |c|-\eta+3r_0/2,\qquad
 \sigma(u_0-f_0)/2\ge |c|-\eta+r_0 .
\end{equation}

Write $A=1-a/2$ and $B=1-b/2$. For $j>t$ we apply
\eqref{eq:terminaldirection} to the pair in the first row at $Z$.
The half-difference between $p$ and the minimizing row has
component bounds $A,B$, so
\begin{equation}\label{eq:terminalV}
 v\le1+Az+Bh-3g/2,\qquad w\le1+z+h.
\end{equation}
For $j=t$ this holds as well by \eqref{eq:firstV} and $az+bh\ge g$.
The rows at $V$ give three families of half-differences.
\[
 \mathcal D_i=(\mathcal A_i-\mathcal A_i)/2\quad(i=1,2),\qquad
 \mathcal D_*=\{\pm(p-f)/2:f\in\mathcal A_1\}.
\]
The pair $p\pm d$ is fixed throughout these estimates. In
particular $p\in\mathcal A'_1$ by convexity. By
\eqref{eq:terminalwidth},
\[
 \mathcal D_i\subseteq C_i=\{f:\mx f\le1,\ |fZ|\le M_i\},
 \qquad M_i=\min\{1,(1+z+h-|V_i|)/2\}.
\]
For zero input we may center on the full box before the
observation on $Z$. In particular $d\in\mathcal D_1$ gives
$g\le M_1$. Since $(p\pm d-f)/2\in C_1$ for $f\in\mathcal A_1$,
we also have
\[
 \mathcal D_*\subseteq C_*=
 \{f: |f_1|\le A,\ |f_2|\le B,\ |fZ|\le M_1-g/2\}.
\]
Write $h_i(L)=\max_{f\in C_i}|fL|$ for $i=1,2,*$.
The normalized prediction radius at $V$ is
$R_i=\max_{f\in\mathcal D_i}|fV|\le h_i(V)$ for $i=1,2$.
In domains 1, 2 and 4 we have
$R_1=R(V)$, $R_2=S(V)$. The centered observation on $V$ is $X$
with noise radius $q$. By \eqref{eq:terminalwidth} we have
\begin{align}
 |X_1|&\le q+R_1-2r,\qquad |X_2|\le q+R_2,\notag\\
 H_i&=\min\{q,(q+R_i-|X_i|)/2\},\quad r\le H_1,\notag\\
 |E_1V|&\le H_1-r/2,\qquad |E_2V|\le H_2 .
 \label{eq:terminalX}
\end{align}
For the last line use $E_1\pm d/2$ and $E_2$ as half-differences.
In domains 1, 2 and 4,
\begin{equation}\label{eq:terminalbias}
 |X_1|\le q-r+B_0(V),\qquad F\le B_1'(X),\qquad G\le S(X)
\end{equation}
by the single observation at $Z$ and \eqref{eq:measuredpair}.
More generally, for $L=V,X$, \eqref{eq:measuredpair} and the
two interval radii give
\[
 |fL|\le W_i(L)\quad(f\in\mathcal D_i),\qquad
 (W_1,W_2,W_*)=(R,S,B_1')
\]
in these three domains.

In all domains apply \eqref{eq:terminaldirection} at $V$.
With $\sigma=\sgn X_1$ let $f$ minimize $\sigma fV$ over
$\mathcal A_1$. Both the pair and $u$ survive the observation on
$V$, so
\begin{equation}\label{eq:terminalpair}
 \begin{aligned}
 \omega&=\sigma(p-f)/2\in\mathcal D_*, & \omega V&\ge |X_1|-q+3r/2,\\
 \omega'&=\sigma(u-f)/2\in\mathcal D_1, & \omega'V&\ge |X_1|-q+r .
 \end{aligned}
\end{equation}
Hence $F=|(\omega-\omega')X|$. For $G$ use the same construction
with $l,k$ and a minimizing second row, taking $\sgn X_2$ and
$r=0$. Both vectors then belong to $\mathcal D_2$ and their
evaluations at $V$ are at least $|X_2|-q$.

For \eqref{eq:terminalpair} we need an upper bound on
$\epsilon fX$, $\epsilon=\pm1$, given $fV\ge\lambda$,
$|f_i|\le c_i$ and $|fZ|\le m$. One such bound is $U_X(0;c_1,c_2,m)$.
For each of the triples
\[
 (N,J,c)=(X_1,V_1,c_2),\quad (X_2,V_2,c_1),\quad
 ([X,Z],[V,Z],m)
\]
with $J\ne0$ and $\epsilon N/J\le0$, take the minimum with
\begin{equation}\label{eq:terminaldual}
 \frac{c|[X,V]|-\lambda|N|}{|J|}.
\end{equation}
Indeed the multiplier of $fV$ after elimination is
$\epsilon N/J$ and the remaining functional has the indicated
absolute bound. Add the signed estimates for $\omega$ and $\omega'$
with signs $\epsilon,-\epsilon$ and maximize over $\epsilon$.
This gives an additional upper bound for $F$, and likewise for $G$.

To obtain $W_i(L)$ in domain 3 we apply
\eqref{eq:terminaldirection} one observation earlier, on $Z$.
At $j=t$ the preceding input is zero, so we may start from the
full normalized box. At $j>t$ we start from the sets used to
center at $Z/D$. In either case every row in $\mathcal A_i$
survived that observation. Let $f_0$ minimize the first-row
evaluation on $Z$ signed by $\tau=\sgn V_1$ in the starting set.
For $u_0\in\mathcal A_1$ put $\delta(u_0)=\tau(u_0-f_0)/2$.
By \eqref{eq:terminaldirection} the following bounds hold.
\begin{equation}\label{eq:olderpair}
\begin{array}{c|cc}
 &\text{coordinate caps}&\text{lower bound on evaluation at }Z\\ \hline
 \delta(u_0)&1,1&v-1+g\\
 \delta(p)&A,B&v-1+3g/2
\end{array}
\end{equation}
For $L=V,X$ bound each signed evaluation of these two types
by its box support and the two coordinate choices in
\eqref{eq:terminaldual} with $(L,Z)$ in place of $(X,V)$.
For $u_0,u_1\in\mathcal A_1$ we have
$\delta(u_0)-\delta(u_1)=\tau(u_0-u_1)/2$. Thus the sum of the two
oppositely signed bounds from the first line of
\eqref{eq:olderpair} bounds $|fL|$ for every $f\in\mathcal D_1$.
Use this sum for $W_1(L)$. For $W_*(L)$ use the second line
for $\delta(p)$ and the first for $\delta(u_1)$, taking the larger sum
over the two sign choices. For $W_2(L)$ use two first-line
bounds in row two, with $w$ in place of $v$ and $g=0$.

Thus in every domain, for $i=1,2,*$ and $L=V,X$,
\begin{equation}\label{eq:actual}
 f\in\mathcal D_i\quad\Longrightarrow\quad
 |fL|\le\beta_i(L):=\min\{h_i(L),W_i(L)\}.
\end{equation}
The distinction is which rows we may vary. For each fixed history
and pair $p\pm d$, the quantifiers in \eqref{eq:actual} are as follows.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Object & Range or bound\\
\midrule
$\mathcal D_1,\mathcal D_2$ & $(u-f)/2$ for $u,f\in\mathcal A_i$ in the same row $i$\\
$\mathcal D_*$ & $\pm(p-f)/2$ for $f\in\mathcal A_1$, with $p$ fixed\\
$C_i$ & All vectors satisfying the caps and the strip on $Z$\\
$h_i(L)$ & Maximum of $|fL|$ over all $f\in C_i$\\
$W_i(L)$ & Bound on $|fL|$ from the rows giving $f\in\mathcal D_i$\\
$\beta_i(L)$ & Smaller of the two bounds, valid for every $f\in\mathcal D_i$\\
\bottomrule
\end{tabular}
\end{center}
Indeed $\mathcal D_i\subseteq C_i$, but a maximizer in $C_i$ need
not come from the selected rows. Thus $R_i\le\beta_i(V)$ for
$i=1,2$. Applying \eqref{eq:actual} to the particular
$\omega\in\mathcal D_*$ in \eqref{eq:terminalpair} gives
\begin{equation}\label{eq:actualX}
 |X_1|\le q-3r/2+\omega V
 \le q-3r/2+|\omega V|
 \le q-3r/2+\beta_*(V).
\end{equation}
Here both bounds apply to $|\omega V|$ even when
$h_*(V)>W_*(V)$. On $X$ we have $F\le\beta_*(X)$ and
$G\le\beta_2(X)$ since $E_1\in\mathcal D_*$ and
$E_2\in\mathcal D_2$. For the two signed terms of $F$ we may
also start \eqref{eq:terminaldual} at $\beta_*(X),\beta_1(X)$,
respectively, by the memberships in \eqref{eq:terminalpair}.
For $G$ both starting bounds are $\beta_2(X)$.

Finally \eqref{eq:terminalX} gives separate bounds on $E_1V,E_2V$.
We use \eqref{eq:measured} with center zero and $V$ in place of
$Z$, with caps $A,B$ for $E_1$ and $1,1$ for $E_2$. When
$[V,Z]\ne0$, expansion of $X$ in the basis $V,Z$ also gives
\begin{equation}\label{eq:bothslabs}
 |fX|\le\frac{|[X,Z]|\,h_0+|[X,V]|\,m}{|[V,Z]|}
 \qquad (|fV|\le h_0,\ |fZ|\le m).
\end{equation}

\noindent\textbf{Nine projection examples.}
The two bounds in \eqref{eq:actual} can occur in either order.
For each history we give the domain of \eqref{eq:terminalgoal},
the state $V$ and the evaluation from \eqref{eq:terminalpair}.
The names identify the exact data in \texttt{histories.txt},
including the two fixed plants with first rows $D(p\pm d)$,
the disturbances and the actions.
\begin{center}
\small
\begin{tabular}{@{}lccrrrr@{}}
\toprule
History & Domain & $D$ & $V^{\mathsf T}$ & $\omega V$ & $h_*(V)$ & $W_*(V)$\\
\midrule
interior & 2 & $7/4$ & $(5/2,-3/2)$ & $9/8$ & $31/8$ & $15/8$\\
endpoint & 2 & $2$ & $(3,-2)$ & $11/8$ & $155/32$ & $75/32$\\
collinear & 2 & $7/4$ & $(5/2,5/2)$ & $5/8$ & $75/64$ & $75/64$\\
low & 1 & $3/2$ & $(21/8,5/2)$ & $41/128$ & $151/256$ & $125/256$\\
switch & 3 & $3/2$ & $(5/2,2)$ & $13/16$ & $95/64$ & $199/64$\\
active & 3 & $3/2$ & $(3,-3)$ & $3/2$ & $63/16$ & $183/64$\\
later & 3 & $3/2$ & $(17/16,-43/16)$ & $449/384$ & $2689/1152$ & $12607/2304$\\
departure & 4 & $5/2$ & $(4,7/2)$ & $15/32$ & $379/320$ & $251/320$\\
unequal & 3 & $3/2$ & $(1,-5)$ & $121/72$ & $377/64$ & $749/64$\\
\bottomrule
\end{tabular}
\end{center}
In \emph{interior}, $W_*(V)=15/8<31/8=h_*(V)$.
In \emph{switch} and \emph{unequal}, $h_*(V)<W_*(V)$.
In \emph{unequal}, $x_1=(-1,1/2)^{\mathsf T}$ and
$x_2=(4/3,4/3)^{\mathsf T}$ precede $V=x_3$.
The radii from the last observation alone are $6,0$ and $T=5$.
Thus \eqref{eq:selection} keeps the longer history only in row one,
giving radii $23/9,0$. The second row is a singleton and
\[
 W_2(V)=0<6=h_2(V),\qquad W_2(X)=0<5/36=h_2(X).
\]
The bounds in \eqref{eq:actual} apply separately to these two
choices of observations.

At $D=2$ both constructions apply. For \emph{endpoint} we use
Construction~\ref{con:intermediate}. Starting with
$x_1=(1,1)^{\mathsf T}$, it switches at $V=x_2$ and takes
$u_2=(-1,1/2)^{\mathsf T}$. The online controller defaults to
Construction~\ref{con:large} at $D=2$. On the same prefix it
delays the switch and takes $u_2=0$ since $M=2$ and the two
ratios have opposite signs.

\subsection{Integer subdivisions}\label{sec:integer}
We give the finite verifications of \eqref{eq:mixedgoal} and
\eqref{eq:terminalgoal}. The support bounds are invariant under reversing
any one of $Z,V,X$. In \eqref{eq:terminalpair} a reversal of
$V$ can be accompanied by reversing $\omega,\omega'$. We may thus take
the first entries nonnegative and enumerate both signs of each
second entry. This symmetry of the estimates requires no change of
plant between observations.

Use closed intervals for magnitudes in the order
\[
 (z,h,v,w,a,b)\qquad\text{or}\qquad
 (z,h,v,w,|X_1|,|X_2|,a,b,q)
\]
for \eqref{eq:mixedgoal} or \eqref{eq:terminalgoal}, respectively.
Start $a,b$ in $[0,1]$. For $q$ use $[1/2,3/4]$, except for
domain 4 where we use $[1/4,1/2]$. In \eqref{eq:mixedgoal}
the $q$ interval is never bisected.
The initial magnitude intervals for $Z,V,X$ start at zero.
For regions 1--3 of Section~\ref{sec:second} use $K=6,6,1$,
respectively. For the four domains of
\eqref{eq:terminalgoal} use $K=1,2,12/5,2$.

Use mesh $1/N$ with $N=10^6$ for \eqref{eq:mixedgoal} and
$N=2^{20}$ for \eqref{eq:terminalgoal}. Subscripts $-,+$ denote
lower and upper endpoints. The initial upper numerators for
each component of $Z,V,X$, in order, are
\[
 Z_*=\lceil NK\rceil,\qquad V_*=N+2Z_*,
 \qquad X_*=2V_*+Nq_+
\]
with $X_*$ needed only for \eqref{eq:terminalgoal}.
We keep integer numerators and round outwards to the mesh after
division. For determinants in
\eqref{eq:mixedgoal} we keep the products on the finer mesh
$1/N^2$. For \eqref{eq:terminalgoal} we round each product
outwards to mesh $1/N$ before subtracting. All computations
for \eqref{eq:mixedgoal} use arbitrary precision integers. For
\eqref{eq:terminalgoal} we use signed 64-bit integers with a
check for overflow. A failed arithmetic check terminates the
verification. We discard empty cells and retain contracted
intervals for the subdivisions.

The following operations are in order, using the most recent
endpoints in each update. At a node we make one forward pass.
An earlier bound remains in use even if a later update would
permit us to sharpen it. A child starts a fresh pass on its
inherited intervals.
\begin{enumerate}
\item For $\max(v,w)\ge c$ use
$v_+<c\Rightarrow w_-\gets\max(w_-,c)$.
For $v+w\ge c$ use $w_-\gets\max(w_-,c-v_+)$.
Apply both rules also with $v,w$ interchanged and use the
same operations on the other pairs of magnitudes.
For \eqref{eq:mixedgoal} impose the conditions on $M,\mx V,\on V$
in Section~\ref{sec:second}, using $\on V\ge14/3$ in region 3.
In domains 1 and 4 of \eqref{eq:terminalgoal}
use $\on V\ge2+2/q_+$. In region 3 of \eqref{eq:mixedgoal}
and domains 1 and 4 of \eqref{eq:terminalgoal} also use
$q\ge2/(v_++w_+-2)$ whenever the sum condition is possible.
In domain 2 impose $1\le M\le1/q_-$, then
$q\le1/\max(z_-,h_-)$ when defined, and $\on V\ge2$.
In domains 1, 2 and 4 impose $\mx V\ge1+q_-/2$ and then
$q\le2(\max(v_+,w_+)-1)$. In the third domain we use
\[
 q\ge\max\left\{\frac1{\max(z_+,h_+)},
                  2-\frac3{\max(z_-,h_-)}\right\},
 \qquad \frac1{q_+}\le M\le\frac3{2-q_+},
\]
omitting the second fraction if $\max(z_-,h_-)=0$.
If $\max(z_+,h_+)=0$, the domain is empty since $M\ge1/q>0$.
We test this before division. Also require
$\mx V\ge1$ there. In all four domains impose $\mx X\ge q_-$.
\item In order $Z,V,X$ use the constraints
$|a u-\tau b l|\le C$ for component magnitudes $u,l$,
second sign $\tau$ and $C=1,q_+,\lceil N q_+^2\rceil/N$,
respectively, omitting $X$ for \eqref{eq:mixedgoal}.
When $\tau=1$ intersect the interval of $u$ with
\[
 [(b_-l_--C)/a_+,\ (b_+l_++C)/a_-].
\]
When $\tau=-1$ use only the upper bound $(C-b_-l_-)/a_-$.
Omit each one-sided bound whose divisor is zero. Update $l,a,b$
successively by the same rule with the two products or their
factors exchanged.
\item Compute $g_-$ as the minimum of $|au-\tau b l|$ over the
current component and coefficient intervals for $Z$, rounded
down once. Thus $\tau=-1$ gives a sum of nonnegative products. In \eqref{eq:mixedgoal} also compute $g_+$,
$r_-,r_+$ now and intersect the intervals with $[0,1],[0,q_+]$
respectively. Decrease $v_+,w_+$ using \eqref{eq:firstV},
or \eqref{eq:terminalV} in domain 3 of \eqref{eq:terminalgoal}.
For that domain round the caps $A,B$ up, their weighted sum
up and the subtracted $3g_-/2$ down, separately.
For columns $Y,L$ with $|dY|\le r_Y$ and $|dL|\le r_L$,
elimination of one coordinate gives
\begin{equation}\label{eq:detcuts}
\begin{aligned}
 a|[Y,L]|&\le r_Y|L_2|+r_L|Y_2|,\\
 b|[Y,L]|&\le r_Y|L_1|+r_L|Y_1|.
\end{aligned}
\end{equation}
To tighten a determinant interval use each positive lower
endpoint of $a,b$ as divisor and the upper endpoints on the
right. Intersect the signed interval with the symmetric interval
so obtained, or apply the cap directly to the absolute value.

For \eqref{eq:mixedgoal} retain the bounds on $g,r$ from before
the decrease of $v_+,w_+$. Raise $q_-$ to at least $r_-$ and
tighten $|[V,Z]|$ by \eqref{eq:detcuts} with
$(Y,L,r_Y,r_L)=(V,Z,r_+,g_+)$. In all three regions use
\[
 \overline R=\min\left\{\overline{U_V(0;1,1,1)},
                       (\overline{H_+(V)}+\overline{H_-(V)})/2\right\}
\]
as an upper bound on $R(V)$, evaluating the upper bounds by
\eqref{eq:measured}. Only in region 2 discard the cell if
$3\overline R<14$ and otherwise impose $q\ge2/(\overline R-2)$,
since there $R(V)\ge T$.
\item For \eqref{eq:terminalgoal} compute upper bounds
$\overline M_i$ on $M_i$ and then $r_-$ using the decreased
$v_+,w_+$. Tighten $[V,Z]$ by \eqref{eq:detcuts} with
$(V,Z,q_+,\overline M_1)$. Compute upper bounds on $\beta_i(V)$
by \eqref{eq:actual}. Use \eqref{eq:measured} for $h_i(V)$.
For $W_i(V)$ use $R(V),S(V),B_1'(V)$ for $i=1,2,*$ in
domains 1, 2 and 4, and the signed estimates from
\eqref{eq:olderpair} in domain 3.
Use $\overline\beta_1(V),\overline\beta_2(V)$ for $R_1,R_2$
in \eqref{eq:terminalX}. Since $|\omega V|\le\beta_*(V)$,
we impose by \eqref{eq:actualX}
\[
 |X_1|\le q_+-3r_-/2+\overline\beta_*(V).
\]
Intersect the magnitude intervals with all these bounds and
include \eqref{eq:terminalbias} where applicable.
Compute upper bounds $\overline H_i$ on $H_i$, then $s_-$ as for
$g_-$. Check $g\le M_1$, $r\le H_1$, $s\le q_+^2$ with outward
rounding. Tighten $[X,Z]$ and $[X,V]$ by \eqref{eq:detcuts} with
\[
 (X,Z,\lceil Nq_+^2\rceil/N,\overline M_1),\qquad
 (X,V,\lceil Nq_+^2\rceil/N,\overline H_1),
\]
respectively. Use the saved interval for $[V,Z]$ throughout.
\end{enumerate}

For the bounds $\overline F,\overline G$ below, take minima
successively, testing for acceptance after each stage.
Use upper endpoints for all caps in \eqref{eq:measured}. Only
the full unit caps require lower support bounds. Choose denominator
endpoints according to the numerator sign and keep the numerator
exact until division. For \eqref{eq:mixedgoal} let $L_0$ be
the negative of the upper box support, and for
\eqref{eq:terminalgoal} put $L_0=-50$.

For a denominator interval $[0,\delta]$ in \eqref{eq:measured}, omit
the entire fraction when bounding the minimum from above.
For a lower bound in \eqref{eq:terminalgoal} omit the fraction
as well if $\delta=0$. In all other cases with lower endpoint zero,
replace the fraction in the lower estimate by zero for a
nonnegative numerator interval and by $L_0$ otherwise.
Take the maximum of the resulting lower support bound and $L_0$.
In \eqref{eq:terminalgoal} apply the same floor to upper bounds
from \eqref{eq:measured} and \eqref{eq:terminaldual}.
This is valid since the box supports there are less than $25$
in modulus on nonempty sets.
When computing both $U_\pm(V)$, discard the cell if the two
upper bounds have negative sum, since the pair is then impossible.
For \eqref{eq:terminaldual} require the sign condition throughout
the cell. Round the lower bound on $\lambda$ down, using
\eqref{eq:terminalpair} at $V$ or \eqref{eq:olderpair} at $Z$.

For \eqref{eq:mixedgoal} start with the centered slab bounds
in \eqref{eq:mixedbounds} and include $\overline R-r_-$ for
$\overline F$ in all three regions of Section~\ref{sec:second}.
Next include $S(V)$ for $\overline G$, then $B_1'(V)$ for
$\overline F$. Only in region 1 also include $B_0(V)$.

For \eqref{eq:terminalgoal} use the following stages.
\begin{enumerate}
\item On $X$ use the absolute supports of $C_*,C_2$, respectively,
together with the caps on $E_1V,E_2V$ in \eqref{eq:terminalX}
applied separately by \eqref{eq:measured}.
\item Compute $\overline\beta_i(X)$ as in step~4 of the forward
pass, keeping the same observation on $Z$. By \eqref{eq:actual}
we may include $\overline\beta_*(X)$ for $\overline F$ and
$\overline\beta_2(X)$ for $\overline G$. If $|[V,Z]|$ has
positive lower bound, include \eqref{eq:bothslabs} with
$(h_0,m)=(\overline H_1-r_-/2,\overline M_1-g_-/2)$ for $E_1$
and $(\overline H_2,\overline M_2)$ for $E_2$.
\item Apply \eqref{eq:terminaldual} to each of the two signed
terms for $G$, starting both at $\overline\beta_2(X)$. Test for
acceptance. For $F$, start the estimates of $\epsilon\omega X$
and $-\epsilon\omega'X$ at $\overline\beta_*(X)$ and
$\overline\beta_1(X)$, respectively. Take the larger of the
sums over the two signs and test again.
\end{enumerate}
In these steps round a subtracted half or three-halves multiple
down before subtracting. Round a half-sum of upper bounds up.
For \eqref{eq:mixedgoal} and \eqref{eq:terminalgoal} the
respective acceptance tests are
\begin{align*}
 a_+(\overline F-r_-)+b_+\overline G
     &\le2+q_-(2-a_+-b_+),\\
 a_+(\overline F-3s_-/2)+b_+\overline G
     &\le q_-\big(2+q_-(2-a_+-b_+)\big).
\end{align*}
We may substitute $a_+$ at the true $q$, since $F+q-r\ge0$
in the first test and $F+q^2-3s/2\ge0$ in the second by
$F\ge s/2$ and $q^2\ge s$. We then decrease $q$ on the right.
For \eqref{eq:terminalgoal} alone we round the right side down
to mesh $1/N^2$ and discard cells with $2\overline F<s_-$ or
$\overline G<0$, since $F\ge s/2$ and $G\ge0$.
For \eqref{eq:mixedgoal} we also accept when
$b_->0$ and \eqref{eq:axialmixed} holds by interval bounds.
Use $2(1-b_-)(b_-+g_+)/b_-$ rounded up for the last two terms
in parentheses there, and choose the endpoint of $a$ according
to the sign of the resulting upper bound.

For \eqref{eq:terminalgoal} we further restrict an undecided
cell to points where a strict violation is possible. With
$\rho=\lfloor Nq_-^2\rfloor/N$ and $C=2q_-+2\rho$, a violation
requires
\[
 a(F-3s/2+\rho)+b(G+\rho)>C,
\]
since $a+b\le2$. Let $f_0$ be $\overline F-3s_-/2+\rho$
rounded up and $g_0=\overline G+\rho>0$ since $\overline G\ge0$
and $q_-\ge1/4$. Thus we may impose
\[
 a\ge (C-b_+g_0)/f_0\quad(f_0>0),\qquad
 b\ge (C-a_+\max(f_0,0))/g_0 .
\]
If $a_->0$, we also have
\[
 s\le 2\big(a_+(\overline F+\rho)+b_+g_0-C\big)/(3a_-).
\]
Use the newly raised $a_-$ here. Repeat the projection cuts
once in the order $X,V,Z$, using the smaller of this last
upper bound (when available) and $\lceil Nq_+^2\rceil/N$ for
$s$, then the saved upper bounds on $H_1,M_1$ for $r,g$.
The resulting intervals go directly to bisection. Neither
supports nor acceptance tests are recomputed at this node.

Finally we bisect the first interval of largest weighted length
in the contracted cell. The weights are $(4,4,3,3,8,8)$ and
$(3,3,5,5,5,5,6,6,12)$, respectively. We round the midpoint down to
the mesh and include it in both children. A cut at an endpoint
or a cell still needing a cut at depth $120$ or $144$, respectively,
is a failure.

\noindent\textbf{A signed example.}
In domain 3 of \eqref{eq:terminalgoal} take second signs
$(+,-,-)$ for $(Z,V,X)$. With $N=2^{20}$, rounding $12/5$
first gives
\[
 (Z_*,V_*,X_*)=(2\,516\,583,6\,081\,742,12\,949\,916).
\]
At the root $g_-=r_-=s_-=0$. The upper bounds on $M_i,R_i,H_i$
are $1,2V_*/N,3/4$, respectively. Both $\overline F$ and
$\overline G$ are $2X_*/N$, since the component denominators
and $|[V,Z]|$ can vanish. The second
acceptance test would require $4X_*/N\le1$. No cut changes
the root, and $|X_1|,|X_2|$ tie for the largest weighted length.

Split $|X_1|$ at $6\,474\,958/N$. In the upper child
$s=a|X_1|+b|X_2|$ and the first pass gives
\[
 Na_+\le\left\lceil589\,824\,N/6\,474\,958\right\rceil=95\,519
\]
since $Nq_+^2=589\,824$. The same upper bounds on $F,G$ still
fail the test. We split $|X_2|$ next. Always following the upper
child, the successive coordinates split from depth zero are
$|X_1|,|X_2|,|X_1|,|X_2|,v,w,|X_2|$. At depth seven the first
stage suffices. Multiplication of the two sides of the rounded
test by $2N^2$ gives
\[
 2\,670\,504\,804\,988\le3\,260\,714\,844\,160 .
\]

\noindent\textbf{Counting the full subdivisions.}
One can check the two children in any order, keeping their
absolute depths from the signed root at depth zero. The depth
of a root's tree is its largest leaf depth. The cumulative depth
is the maximum of these depths through the current root, starting
afresh in each region or domain. For example, in domain 3 the tree
for $(+,+,-)$ has depth $49$ after one of depth $63$, so the
cumulative depth is $63$. Starting at one signed root, a partial traversal
with $l$ finished leaves and $s$ splits has $1+s-l$ untested
nodes on its frontier. Assigning each such node once partitions
the remaining tree into independent subtrees.
At completion the number of leaves must exceed the number of splits
by one per root. Summing leaves over signs and taking the maximum
depths gives
\[
\begin{array}{crr|crr}
 \multicolumn{3}{c|}{\eqref{eq:mixedgoal}}&
 \multicolumn{3}{c}{\eqref{eq:terminalgoal}}\\
 \text{Region}&\text{Leaves}&\text{Depth}&
 \text{Domain}&\text{Leaves}&\text{Depth}\\ \hline
 1&31\,359\,767&88&1&27\,771&21\\
 2&3\,170\,240&45&2&867\,813\,380&70\\
 3&162&11&3&2\,610\,396\,285&63\\
  &&&4&141\,383&36
\end{array}
\]
Every leaf is empty or accepted. Thus both inequalities hold on
their complete domains. The first three domains give
Lemma~\ref{lem:terminal}, and domain 4 gives Lemma~\ref{lem:departure}.

\section{Successive sections of the four-dimensional cube}
\label{sec:four}

We prove Proposition~\ref{prop:four}. At each of the first two
regressors we must move the state far enough for the next
transition while keeping two candidates $m\pm d$ for a single
row indistinguishable through $x_4$. Several rows will share a
common set of possible half-differences. This freedom lets us
choose which row will contain the pair after seeing the third
regressor.

\subsection{The last two transitions}
For $D=0$ the first disturbance suffices. Fix a controller and
take $D>0$, $q=1/D$, $\tau=q^2$. In signed coordinates we
will take $s=x_1$ positive. Let $B=A/D$, $U=u_1/D$ and write
\[
\begin{aligned}
 z &= x_2/D   = Bs+U+q w_1,\\
 v &= x_3/D^2 = Bz+u_2/D^2+\tau w_2,\\
 y &= Bv+u_3/D^3,\qquad x_4=D^3 y+w_3 .
\end{aligned}
\]
Each normalized input is fixed once the preceding states are fixed.
We seek a pair $m\pm d$ in one row of $B$ such that
\begin{equation}\label{eq:fourgoal}
 d s=d z=d v=0,\qquad \on d\ge1,\qquad |d y|\ge16+q+\tau .
\end{equation}
Once $d$ annihilates $s,z,v$, the signs of $w_3$ can give
$D|d x_4|=D^4|d y|+D\on d$. The final choice of row and disturbance
gives a peak of at least $1+D|d x_4|$ by the argument following
\eqref{eq:pair}.
This proves \eqref{eq:fourbound} whenever \eqref{eq:fourgoal} holds.
After a diagonal change of coordinates we will sometimes estimate
$|dy|+q^3\on d$ directly.

Suppose we fix the evaluations of each row on $s,z$. In the
rows indexed by $I$ suppose the possible half-differences contain
a common compact symmetric set $W$. Put $L(v)=\max_{p\in W}|p v|$.
For $d\in W$ with $d v=0$ reserve a row $i\in I$ for $m\pm d$.
In each other row $j\in I$ the interval of values of $y_j$ has length
at least $2L(v)$. By independence of the rows we can achieve
\begin{equation}\label{eq:fourwidth}
 |d y|\ge L(v)\sum_{j\in I\setminus\{i\}}|d_j|.
\end{equation}
Thus we can reserve the row with the smallest $|d_i|$ in $I$.
The following observation allows nonzero evaluations without
reducing the available half-differences.

\begin{lemma}\label{lem:offcenter}
Let $Q=-Q$ be a polytope and $\ell$ a linear functional.
If $c=\min\{|\ell(p)|:p\text{ a vertex of }Q\}$, then
$Q_t=\{p\in Q:\ell(p)=t\}$ satisfies
$(Q_t-Q_t)/2=Q_0$ for $|t|\le c$.
\end{lemma}
\begin{proof}
One inclusion follows from symmetry and convexity, and these also
give equality for $t=0$. If $c>0$, every vertex of $Q_0$ lies on
an edge joining opposite sides of the central hyperplane. Indeed
a face of dimension at least two meeting the hyperplane in its
relative interior would give a segment through that point.
On the edge the points at levels $t$ and $-t$ have the vertex
as their midpoint. Negating the point at level $-t$ gives the required
half-difference. Convexity gives the assertion on all of $Q_0$.
\end{proof}

\subsection{A large minor or a common square}
Most constructions use one row, say $k$, equal to $\sigma\one$,
$\sigma=\pm1$, and prescribe zero on $s$ for the others.
Here and below coordinate vectors in expressions for rows denote
their transposes.
With $S=\on s$ and $w_1=\sigma e_k$ this gives
\begin{equation}\label{eq:fourhigh}
 z=U+\sigma(S+q)e_k .
\end{equation}
We call the evaluation of a row on $z$ its response. For a response
of magnitude $R$ we may add $\tau$ in the same direction to the
corresponding entry of $v$ through $w_2$.

Let $B_2$ be the largest absolute minor of order two of $[s,z]$.
Suppose the minor on $k,j$ has modulus $M>0$ and, for some
$i\ne j,k$, the three absolute minors on $k,j,i$ sum to at least
$B_2$. Write $K_0=\max_{\mx{p}\le1,\, p s=0}|p z|$. We can attain
\begin{equation}\label{eq:fourgrow}
 |d y|\ge M K_0/B_2+\tau,\qquad
 K_0\ge B_2/\mx{s},\qquad \mx d=1.
\end{equation}
Indeed choose a maximizing row in position $i$ and take the other
two unassigned rows zero on $z$. The row sign and the signs of
$w_2$ give a minor of $[s,z,v]$ on $k,j,i$ of modulus at least
$M K_0+\tau B_2$ by expansion on the last column. Take a normal
$d$ to these three columns with $\mx d=1$, and reserve row $j$
for $\pm d$. In the remaining row outside $k,j,i$ we can use
the signed cofactors of the last column of $[s,z,v]$ at a maximal
minor of order three, divided by $B_2$ and extended by zero.
These annihilate $s,z$ and evaluate to $\pm B_3/B_2$ on $v$,
where $B_3$ is that maximal modulus. The entry of $d$ in this
row has modulus at least $(M K_0+\tau B_2)/B_3$, giving
\eqref{eq:fourgrow}. The bound on $K_0$ follows by cofactors too.

In particular take $s_j=\mx{s}$ and put $F_i=U_i-s_i U_j/s_j$.
If
\begin{equation}\label{eq:fourpair}
 S+\max_i|F_i|\ge16,
\end{equation}
use a maximizing $k\ne j$ and $\sigma=\sgn F_k$.
Then $M=s_j(S+q+|F_k|)$. Choose $i$ outside the pair maximizing
$|F_i|$. Every minor involving $k$ is bounded in modulus by
$M+s_j|F_i|$, by subtracting $(U_j/s_j)s$ from $z$.
Every other minor has modulus at most $2s_j|F_i|$.
Since the minor on $j,i$ has modulus $s_j|F_i|$, the sum
condition holds. Since $M K_0/B_2\ge M/s_j\ge16+q$,
\eqref{eq:fourgrow} proves \eqref{eq:fourgoal}.

For smaller minors we will often vary three rows inside a
parallelepiped of rows vanishing on $s$. More generally suppose
the rows can range over
$\{p+tQ:p\in F,\ |t|\le1\}$ with $F=-F$ and $K=|Qz|>0$.
Put $J=\max_{p\in F}|p z|$. For each response $c$ with
$|c|\le K-J$, choose $t=(c-p z)/(Q z)$. The section has
half-differences containing
\begin{equation}\label{eq:subtract}
 W=\{p-((p z)/(Q z))Q:p\in F\}.
\end{equation}

Suppose $F$ is the square generated by $Q_l,Q_m$ with coefficients
in $[-1,1]$, where $l,m$ are two of the three indices outside $k$.
On coordinates $l,m$ let $Q_l,Q_m$ be the coordinate vectors and
$Q$ vanish. We claim that
\begin{equation}\label{eq:square}
 |d y|\ge 2K+\tau,\qquad \on d\ge1
\end{equation}
if $K>J$ or a maximal minor of order two uses $k$.
For $K\le J$ in the latter case use \eqref{eq:fourgrow} with
$M=B_2$ and $K_0\ge K+J$. Otherwise put
$r_i=Q_i-((Q_i z)/(Q z))Q$ for $i=l,m$. With all three
responses outside $k$ zero and $w_2=0$, order $l,m$ so
$|r_l v|\ge|r_m v|$. Give these two rows responses of
magnitudes $K+J,K-J$ with signs agreeing with the respective
evaluations, adding $\tau$ with the same signs in $v$.
The larger response is attainable on the original parallelepiped.
The new $v$ satisfies
\[
 |r_l v|\ge |r_m v|,\qquad L(v)=|r_l v|+|r_m v|\ge2K+2\tau.
\]
The row outside $k,l,m$ and row $m$ retain $W$.
Reserve the former for $d=r_m-((r_m v)/(r_l v))r_l$, so $d_m=1$.
Equation~\eqref{eq:fourwidth} proves \eqref{eq:square}.

\subsection{Balanced signs after a diagonal change of coordinates}\label{sec:balanced}
For $s=(b_0,a,a,a)^{\mathsf T}$ with $b_0=a\ge1$ or
$3<a<b_0<a+2$, we use balanced signs. The argument for
\eqref{eq:square} requires the square generated by $Q_l,Q_m$
and either $K>J$ or a maximal minor of order two using $k$.
Here we can dispense with both requirements. The first case
includes $s=\one$.
Put $T=\diag(a/b_0,1,1,1)$, so $Ts=a\one$. Choose $\sigma=\pm1$
and order $k,l,m,r$ so that $\sigma TU$ is decreasing with successive
gaps $g,h,f\ge0$ and $g\ge f$. Reversing order and sign interchanges
the outer gaps. Use \eqref{eq:fourhigh} and put
\[
 \rho=\min_{i\ne k}T_{ii},\quad Z=Tz,\quad V=Tv/\rho,\quad
 P_0=T_{kk}(S+q),\quad P=P_0+g .
\]
Thus the gaps of $\sigma Z$ are $P,h,f$.

In rows $i\ne k$ use coefficient vectors $pT$ with
$\mx p\le1$, $p\one=0$. The six vertices of this section in $p$
are the balanced sign vectors, since at least three entries of a
vertex are signs. The moduli of their evaluations on $Z$ are
\[
 K=P+2h+f,\qquad P+f,\qquad C=P-f\ge P_0 .
\]
A response $\lambda$ in the coordinates of $V_i$ is implemented by
$pZ=\rho\lambda/T_{ii}$. We can also add $\pm\tau$ in $V_i$ by
taking $w_{2,i}=\pm\rho/T_{ii}$. Thus responses up to $K$ in modulus
are available. By Lemma~\ref{lem:offcenter} every response of modulus
at most $C$ retains the half-differences
\[
 W=\{p:\mx p\le1,\ p\one=p Z=0\}
\]
in these $p$ coordinates.

We will find $d'\in W$, $\mx{d'}=1$, $d' V=0$. If row $i$ retains
$W$, it can hold the pair with half-difference $d=d'T$. Write
$L(V)=\max_{p\in W}|pV|$. In each other row $j$ retaining $W$ the
radius in $y_j$ is at least $\rho L(V)$, and $T_{jj}\ge\rho$.
As in \eqref{eq:fourwidth}, it suffices to prove
\begin{equation}\label{eq:balanced}
 L(V)\sum_{j\ne i,\ j\text{ retaining }W}|d'_j|\ge 4P_0+2\tau ,
\end{equation}
since then $|d y|\ge \rho^2(4P_0+2\tau)$. For $T=I$ this gives
\eqref{eq:fourgoal}. Otherwise $S>12$, $a/b_0>3/5$ and
$\rho^2 T_{kk}\ge 9/25$, as only one coordinate is rescaled.
Also $\on{d'}\ge2$ by the zero sum, so $\on d\ge1+a/b_0>8/5$.
Consequently
\[
 |d y|+q^3\on d\ge(432+36q+18q^2+40q^3)/25
              \ge16+q+q^2+q^3 ,
\]
using $11-7q+15q^2>0$. This suffices after adding $w_3$.

To prove \eqref{eq:balanced} put $A_m=h/P$, $A_r=(h+f)/P=B_0$.
For $p\one=pZ=0$ we have
\begin{align*}
 p_k&=A_m p_m+A_r p_r,\qquad p_l=-p_k-p_m-p_r,\\
 pV&=p_m L_m+p_r L_r,\qquad L_i=V_i+A_i V_k-(1+A_i)V_l .
\end{align*}
Here $|p_k|\le\max(|p_l|,|p_m|,|p_r|)$. Indeed if $p_k$ has
opposite sign to $p_m+p_r$, use $p_k=A_m(p_m+p_r)+(f/P)p_r$.
In particular $(p_m,p_r)=(1,-1)$ gives a member of $W$.

\noindent\textbf{Case 1. $K+C\ge4P_0$.}
Start with responses zero in rows $l,m,r$ and $w_2=0$.
Choose $j\in\{m,r\}$ maximizing $|L_j|$, let $i$ be the other
index and put $\epsilon=\sgn L_j$. In rows $j,i$ change the
responses to $\epsilon K,-\epsilon C$ and add the corresponding
noise terms $\epsilon\tau,-\epsilon\tau$. Thus
\[
 |L_j|\ge |L_i|,\qquad L(V)\ge |L_j-L_i|\ge K+C+2\tau .
\]
Take $d'\in W$ with $d'V=0$, $\mx{d'}=1$. Then
$|d'_j|\le|d'_i|$, so one of $i,l$ has coefficient of modulus one.
Both retain $W$. Reserving the other gives \eqref{eq:balanced}.

\noindent\textbf{Case 2. $K+C<4P_0$.}
Then $g+h<P_0$, so $B_0\le1$ and $2B_0\le1+A_m$ by $f\le g$.
Use responses $\pm C$ in all three rows $l,m,r$, adding $\pm\tau$
with matching signs. Write $C'=C+\tau$. Starting from zero
responses and no noise outside $k$, first choose the sign in row
$l$ so that $|L_r|\ge(1+B_0)C'$. Order the other two as $j,i$
by decreasing $|L_j|,|L_i|$ and put $\epsilon=\sgn L_j$.
Use signs $\epsilon,-\epsilon$ in rows $j,i$. For the resulting
$V$ put $X=\epsilon L_j$, $Y=\epsilon L_i$. Thus
\begin{equation}\label{eq:balancegap}
 X\ge(2+B_0)C',\qquad |Y|\le X,\qquad X-Y\ge2C'.
\end{equation}
Let $t=Y/X$, $b=A_j$, $c=A_i$, $R=1+c-(1+b)t$ and
$N=\max(1,|R|)$. Take
\[
 (d'_i,d'_j,d'_l)=(1,-t,-R)/N,\qquad
 d'_k=A_m d'_m+A_r d'_r .
\]
Then $d'_k+d'_l+d'_i+d'_j=0$ and $d'V=0$ since $Y=tX$.
As $|t|\le1$ and $|d'_k|\le\max(|d'_l|,|d'_i|,|d'_j|)$,
we have $\mx{d'}=1$ and $d'\in W$.
Reserve the row with smallest absolute coefficient among $i,j,l$.
Write $M$ for the sum of the other two absolute coefficients.
We will obtain $M L(V)\ge4C'$, changing the sign in row $i$
if necessary. We use
\begin{equation}\label{eq:balancetest}
 L(V)\ge\max\{X-Y,\ X-bY/(1+c),\ Y-cX/(1+b)\}.
\end{equation}
For the middle term use $p_j=1$, $p_i=-b/(1+c)$, $p_l=-1$.
Interchanging $i,j$ gives the last term.

If $t<0$, then $1\le R\le(1+B_0)(1-t)$. Thus
\[
 M L(V)/C'\ge (2+B_0)(1-t+1/(1+B_0))\ge4 .
\]
If $t\ge0$ and $R\ge1$, we have $R\le1+c$ and
\[
 1-\frac{bt}{1+c}=\frac{1+bR/(1+c)}{1+b}
       \ge \frac{1+B_0 R/(1+B_0)}{1+B_0}.
\]
For $p_0=B_0/(1+B_0)$ this yields
\[
 M L(V)/C'\ge(2-p_0)(1+p_0R)(1+1/R)\ge4 .
\]
Indeed the expression is concave in $p_0$ on $[1-1/R,1/2]$.
At the left endpoint it is $(1+R)^2/R$, and at the right endpoint
it is at least $(3/2)(1+1/\sqrt2)^2$.

It remains to consider $t\ge0$, $-1\le R\le1$. Here $M\ge1+\max(t,R)$.
For $b\le1/3$ use
\[
 (1+R)(1-bt/(1+c))\ge(2-(1+b)t)(1-bt)\ge2(1-t)
\]
and \eqref{eq:balancegap}. For $b>1/3$ we are done unless
$(1+\max(t,R))(1-bt/(1+c))X<4C'$. In this event reverse the sign
of the response and noise in row $i$. This preserves $X$ and gives
$Y'=Y+2C'$. Since $2b\le1+c$, the new ratio satisfies
\[
 1\ge t'=Y'/X>
 t+\tfrac12(1-t/2)\big[1+\max\{t,1-3t/2+c(1-t/2)\}\big].
\]
Using $t$ in the maximum gives $t<1/2$. The other term gives
\[
 t'>1-t/4+3t^2/8+9c/32\ge23/24+9c/32 .
\]
Thus $c<4/27$ and $t'-c/(1+b)>23/24-15c/32>8/9$.
Recompute $d'$ and the reserved row with $t'$ in place of $t$.
We still have $|1+c-(1+b)t'|\le1$, so $M\ge1+t'$.
By the last term in \eqref{eq:balancetest},
$M L(V)/C'>(47/24)(8/9)(7/3)>4$. This proves \eqref{eq:balanced}.

\subsection{First actions that exclude a corner}
It remains to choose an attainable $s$ for every first input.
By a signed permutation we may assume $u_0$ is nonnegative and decreasing.
Call an entry large if it exceeds two. We may take $s_i=1$ for
all other entries and initially $s_i=u_{0,i}+1$ for the large ones.
If $S\ge16$, use \eqref{eq:fourpair}. Otherwise, when the large
entries differ by at most two, we may reduce them in $s$ to the
smallest of their chosen values by changing $w_0$. For four large
entries, if the difference exceeds two, the second largest and
smallest must still differ by less than two since $S<16$.
We may reduce the largest by two and equalize the other three
at the smallest value $a>3$. The reduced largest value is less
than $a+2$, again since $S<16$. Thus zero large entries give
$s=\one$ and four give either $b_0=a>3$ or $3<a<b_0<a+2$
in Section~\ref{sec:balanced}. For the remaining cases use
$S,U$ at the chosen $s$. We may assume \eqref{eq:fourpair}
fails for every $j$ with $s_j=\mx s$.

\noindent\textbf{Case 1. One large entry, or two with gap greater than two.}
We have $s=(a,b,1,1)^{\mathsf T}$ with $a>3$ and either $b=1$
or $3<b<a-2$. As $a\ge b+2$, the rows vanishing on $s$ fill
the parallelepiped with generators
\[
 Q_i=e_i-(s_i/a)e_1,\qquad i=2,3,4
\]
and coefficients in $[-1,1]$. Choose $k$ with $s_k=1$ maximizing
$p=|Q_k U|$ among those indices. Use \eqref{eq:fourhigh} with
$\sigma=\sgn(Q_k U)$. Take $Q=Q_k$ and the other two generators
for $F$ in \eqref{eq:subtract}, so $K=S+q+p$. For $b=1$, the
minor on $1,k$ has modulus $aK=B_2$, since $|Q_i z|\le K$ for
all $i$ and the last three components of $z$ differ by at most $2K$.
For $b>3$, $S>10$ and $|Q_2 U|<16-S$ give $J\le p+16-S<K$.
Thus if $S+p\ge8$, \eqref{eq:square} suffices.

Otherwise $b=1$, $p<2$ and $J\le2p$, so $K-J\ge4+q$.
We can keep the same square in all three rows outside $k$.
In rows $l,m$ take responses of magnitude $K-J$ with signs that
increase the magnitudes of $r_l v,r_m v$ respectively, adding
$\tau$ with matching signs. These two choices are independent,
and row one can have response zero. Label the resulting magnitudes
$X\ge Y\ge K-J+\tau$. Order $l,m$ so $X=|r_l v|$.
Use $d=r_m-((r_m v)/(r_l v))r_l$, reserving row one. By \eqref{eq:fourwidth},
\[
 |d y|\ge(X+Y)(1+Y/X)\ge4Y ,
\]
which proves \eqref{eq:fourgoal}.

\noindent\textbf{Case 2. Two large entries differing by at most two.}
Here $s=(a,a,1,1)^{\mathsf T}$, $a>3$. Put $X=|U_1-U_2|$ and
\[
 b=1-1/a,\qquad Q=b(e_1-e_2),\qquad
 Q_i=e_i-(e_1+e_2)/(2a)\quad(i=3,4).
\]
All combinations of $Q,Q_3,Q_4$ with coefficients of modulus at
most one vanish on $s$ and lie in the cube.
If $X\ge4$ choose $k=1$ in \eqref{eq:fourhigh} with
$\sigma=\sgn(Q U)$. Then $K=b(S+q+X)\ge8+2q/3$.
A maximal minor uses $k$, since the minor on $1,2$ has modulus
$a(S+q+X)$ and those avoiding $k$ have moduli at most $a(16-S)$
by failure of \eqref{eq:fourpair} at $j=2$. Thus \eqref{eq:square}
applies.

If $X<4$ choose $k$ from $3,4$ maximizing $|Q_k U|$ and use
$\sigma=\sgn(Q_k U)$. Write $l$ for the other index. In
\eqref{eq:subtract} use $Q_k$ in place of $Q$, with $Q,Q_l$
generating the square. Responses of modulus at most
\[
 R=|Q_k z|-|Q_l U|-bX\ge2a+2+q-4b\ge16/3+q
\]
retain the square generated by
$r=Q-((Q z)/(Q_k z))Q_k$ and $p=Q_l-((Q_l z)/(Q_k z))Q_k$.
Take opposite responses of modulus $R$ in rows one and two,
adding $\tau$ with the same signs, to obtain $|r v|\ge2b(R+\tau)$
in one orientation. The same magnitude in row $l$ with suitable
sign gives $|p v|\ge R+\tau$ without changing $r v$.
Write $H=R+\tau$, $Y=|p v|\ge H$, $Z=|r v|\ge2bH$.
Thus $L(v)\ge Y+Z$. In \eqref{eq:fourwidth} reserve the row with
smallest absolute coefficient among $1,2,l$. If $Y\le Z$ take
$d=p-((p v)/(r v))r$, so $|d_l|=1$ and $|d_1-d_2|=2bY/Z$.
Consequently
\[
 |d y|\ge(Y+Z)(1+bY/Z)\ge(1+2b)(3/2)H .
\]
The product increases in $Y$ and, for $Y\le Z$, in $Z$.
If $Y>Z$ take $d=r-((r v)/(p v))p$. Then $|d_1-d_2|=2b$ and
$|d y|\ge2b(Y+Z)\ge8b^2H$. Both bounds are at least $7H/2$,
as required.

\noindent\textbf{Case 3. Three equal large entries in $s$.}
Here $s_1=s_2=s_3=a>3$, $s_4=1$. With the input $U$ fixed, put
\[
 \mu=\midpt[\min_{j\le3}U_j,\max_{j\le3}U_j],\qquad
 c_i=\operatorname{clip}(\mu-U_i),\quad z_i=U_i+c_i\quad(i\le3).
\]
The spread of $z_1,z_2,z_3$ is at most $(14-S)_+$
by failure of \eqref{eq:fourpair}. Put
\[
 E=\frac{e_1+e_2+e_3}{S-1},\qquad Q=e_4-E,\qquad
 b=1-2/(S-1)\ge7/9.
\]
Take row four equal to $\sigma\one$ and $w_1=\sigma e_4$, choosing
$\sigma$ so $K=|Qz|\ge S+q$. In row $i\le3$ use
\[
 c_i E+p+tQ,\qquad |t|\le1,\quad
 p_4=0,\quad p\one=0,\quad\mx p\le b .
\]
These rows belong to the cube and evaluate to $c_i$ on $s$.
Here $J=\max|p z|$ is $b$ times the spread of $z_1,z_2,z_3$. Thus
\[
 R=K-J\ge S+q-b(14-S)_+\ge62/9+q
\]
by $S>10$ and monotonicity in $S$.
By \eqref{eq:subtract}, allowing for the translation $c_i E$,
we can vary $v_i$ independently over intervals of radius
$R+\tau$ while retaining the same $W$ in the first three rows.

Write $\widehat v=v-((Qv)/(Qz))z$. Choose $j\le3$ minimizing
$z_j/(Qz)$, and write $l,m$ for the other two indices.
For $p_*=2e_j-e_l-e_m$ we have $p_* z/(Qz)\le0$.
Thus in $p_*\widehat v$ the coefficients of $v_1,v_2,v_3$
are those of $p_*$ plus the same nonpositive number
$p_* z/((S-1)Qz)$. Their absolute sum is at least four.
We can therefore choose
$|p_*\widehat v|\ge4(R+\tau)$.

Order the first three entries of $\widehat v$ by decreasing value
with successive gaps $G_1,G_2$. Then $L(v)=b(G_1+G_2)$ since
each half-difference in \eqref{eq:subtract} evaluates to $p\widehat v$.
In this order choose
\[
 (p_i)_{i\le3}=b(-G_2,G_1+G_2,-G_1)/(G_1+G_2).
\]
The corresponding $d$ annihilates $v$. Its first three entries
differ from those of $p$ by a common shift, so their spread is
$b(1+\max(G_1,G_2)/(G_1+G_2))\ge3b/2>1$. The two largest moduli
among the first three entries have sum at least this spread. By \eqref{eq:fourwidth},
\[
 |d y|\ge b^2(G_1+G_2+\max(G_1,G_2))
        \ge b^2|p_*\widehat v|\ge4b^2(R+\tau)>16+q+\tau .
\]

\noindent\textbf{Case 4. Three large entries with spread exceeding two.}
Here $s_1-s_3>2$, $s_1\ge s_2\ge s_3>3$, $s_4=1$ and $12<S<16$.
Let $X=16-S$. First consider
\[
 J_0=\max\{|p U|:\ p_4=0,\ p s=0,\ \mx p\le1\}.
\]
If $J_0\ge X$, choose a maximizing vertex. At least two of its
first three coordinates have modulus one. Take $k\in\{2,3\}$
with $|p_k|=1$ and use \eqref{eq:fourhigh} with the sign giving
$K_0\ge |p z|=S+q+J_0\ge16+q$. After subtracting $(U_1/s_1)s$
from $z$, the first entry is zero and all entries outside $k$
have modulus less than $X$, by failure of \eqref{eq:fourpair}.
The minor on $1,k$ has modulus at least $s_1(S+q-X)>2s_1 X$,
so a largest minor uses $k$. Apply \eqref{eq:fourgrow} with
$M=B_2$.

Suppose $J_0<X$. Put $E=(e_1+e_2+e_3)/(S-1)$, $Q=e_4-E$,
$b=1-1/(S-1)$ and
\[
 F=\{p:p_4=0,\ p s=0,\ \mx p\le b\}.
\]
The rows $p+tQ$ with $p\in F$ and $|t|\le1$ lie in the cube
and vanish on $s$. Use $k=4$ in \eqref{eq:fourhigh} with
$\sigma=\sgn(Q U)$, so $K=|Q z|\ge S+q$. Responses of modulus
$R=K-bX>8+q$ retain the set $W$ of half-differences in
\eqref{eq:subtract}.
With opposite responses of modulus $R$ in rows three and two,
adding $\tau$ with matching signs, and zero in row one, we obtain
\[
 L(v)\ge b(1+s_3/s_2)(R+\tau)
\]
for one orientation. Indeed take $p=b(e_3-(s_3/s_2)e_2)$, whose
difference between these entries is unchanged by subtracting a
multiple of $Q$.

By dimension choose $p\in F$ with $\mx p=b$ such that the
corresponding $d$ in \eqref{eq:subtract} annihilates $v$.
An entry of $p$ of modulus $b$ requires an opposite sign of
magnitude at least $b s_3/(S-1-s_3)$ by $p s=0$.
Thus the spread of the first three entries of $d$ is at least
$b(1+s_3/(S-1-s_3))>1$. By \eqref{eq:fourwidth},
\[
 |d y|\ge b^2(1+s_3/s_2)(1+s_3/(S-1-s_3))(R+\tau).
\]
For $S$ in $[12,13]$, $[13,14]$, $[14,16]$ respectively, use
$s_3/s_2\ge3/4,3/5,1/2$ since $s_2<S-9$ and $2s_2<S-4$.
Also $s_3/(S-1-s_3)\ge3/(S-4)$. Bounding $b^2$ and $S$ from
below and $bX$ from above by separate endpoint bounds gives
$17500/1089$, $16093/900$, $252/13$, respectively, for the
constant term. Each exceeds sixteen and the coefficient of
$q+\tau$ is at least one. This proves \eqref{eq:fourgoal} and
Proposition~\ref{prop:four}.\qed\par

\section{A Gaussian estimate for fixed matrix completions}
\label{sec:dimension}

We prove Proposition~\ref{prop:gauss}. The component of $x_s$
orthogonal to the earlier states is the part on which we can
still prescribe a new matrix image. Within a group of consecutive
steps we keep track of the set of possible completions by its
Gaussian measure. Ratios of successive measures then telescope.

\subsection{Gaussian measure on a matrix subspace}
The lower bound will use standard Gaussian measure in orthonormal
coordinates on each subspace, including unit mass at zero in
dimension zero. We need to estimate the cost of an entry bound and
of prescribing the image of a new direction. The estimates will
serve only to choose deterministic matrix entries.

\begin{lemma}\label{lem:mass}
For an $m$-dimensional linear subspace $U\subset\R^N$, the standard
Gaussian measure in $U$ assigns mass at least $e^{-m/17}$ to
$U\cap[-2,2]^N$.
\end{lemma}
\begin{proof}
The $i$th ambient coordinate has variance $p_i$, the corresponding
diagonal entry of the orthogonal projection onto $U$.
Thus $0\le p_i\le1$ and $\sum_i p_i=m$. For $p_i>0$, put
$t=2/\sqrt{p_i}$. The probability of violating the $i$th slab
is bounded by
\[
 \sqrt{2/\pi}\,e^{-t^2/2}/t\le p_i/18 .
\]
To see this, integrate the Gaussian tail with the factor $s/t\ge1$
for $s\ge t$, and use the decrease of $t e^{-t^2/2}$ on
$[2,\infty)$ and $e^{-2}/\sqrt{2\pi}<1/18$.
The slab therefore has probability at least
$1-p_i/18\ge e^{-p_i/17}$, also for $p_i=0$.

For any preceding collection of slabs, condition on the $i$th
coordinate with $p_i>0$. In orthonormal coordinates adapted to
this linear functional, the conditional probability of the preceding
slabs is even by symmetry and log-concave by Pr\'ekopa's marginal
theorem \cite[Theorem~6]{Prekopa}. This theorem says that integration
in a subset of the variables preserves log-concavity for a nonnegative
log-concave integrand. Here the integrand is a Gaussian density in
the remaining variables times the indicator of a convex set.
The conditional probability is therefore nonincreasing in the
absolute coordinate. Its covariance with the indicator of the
new slab is nonnegative, since for two nonincreasing functions
$g,h$ and independent copies $X,X'$ the product
$(g(X)-g(X'))(h(X)-h(X'))$ is nonnegative. Multiplication of
the individual bounds proves the lemma.
\end{proof}

Our second estimate lets us choose a large projected image while
retaining enough Gaussian measure for the remaining choices.

\begin{lemma}\label{lem:slice}
Let $F\subset U\oplus W$ be compact with positive standard Gaussian
measure $V$, where $U,W$ are Euclidean spaces. Write $f(q)$ for
the Gaussian measure in $W$ of the section at $q\in U$.
Let $P$ be an orthogonal projection of rank $l$ on $U$, $b\in U$,
and $p$ a positive even integer with $p\le l-2$. There is $q$
with $f(q)>0$ and
\begin{equation}\label{eq:slice}
 \eu{P(q+b)}\ge\sqrt{l/e}\,(V/f(q))^{1/p}.
\end{equation}
\end{lemma}
\begin{proof}
Let $g$ be standard Gaussian in $U$. The probability that
$\eu{P(g+b)}$ is below any given radius is maximal at $P b=0$.
Indeed in the range of $P$ choose one axis along the shift and
condition on the other coordinates. The one-dimensional Gaussian
mass of an interval of fixed length is largest when centered at zero.
Consequently, for $j=p/2$,
\[
 \mathbb E\,\eu{P(g+b)}^{-p}\le
 \mathbb E\,\eu{Pg}^{-p}
 =\prod_{i=1}^j (l-2i)^{-1}\le(e/l)^j .
\]
The equality follows by $j$ integrations by parts in the radial
integrals with weight $r^{l-1}e^{-r^2/2}$. For the final inequality,
$l\ge2(j+1)$ gives
\[
 \prod_{i=1}^j(1-2i/l)\ge j!/(j+1)^j\ge e^{-j}
\]
by $\log(j!)\ge j\log j-j+1$ and $j\log(1+1/j)\le1$.
Now $V=\mathbb E f(g)$ is at most the maximum of
$f(q)\eu{P(q+b)}^p$ times the negative moment. The maximum exists
by compactness and upper semicontinuity of $f$ (integrate the
bounded indicators of the sections). This proves \eqref{eq:slice}.
\end{proof}

\subsection{Successively prescribing orthogonal directions}
We use a sequence of matrix increments. Restricting both their
domain of action and their range to the remaining subspace will
keep the dimension in Lemma~\ref{lem:mass} small.

\begin{proof}[Proof of Proposition~\ref{prop:gauss}]
For $D=0$ the result follows from $V_1=1$.
Suppose $D>0$ and fix the controller. Choose $w_0$ so
$\eu{x_1}\ge\sqrt n$. Set $S_s=\spanof(x_1,\ldots,x_s)$,
$S_0=\{0\}$, and let $P_s$ be orthogonal projection onto $S_s^\perp$.
Write $r_s=\eu{P_{s-1}x_s}$ and $v_s=P_{s-1}x_s/r_s$.
We keep these residuals positive through $s=n$. We first
analyze a group of steps, then bound its cost and sum the losses
over the groups and the remaining directions.

\noindent\textbf{Step 1. A group of transitions.}
At the start of a group, say at $s=t$, let $U=S_{t-1}^\perp$
and $m=\dim U\ge16$. Put $h=\lceil m/2\rceil$, $k=m-h$ and
let $p$ be the largest even integer at most $k-2$.
Allocate the matrix increment
\[
 (hD/(2n))B,\qquad B=P_{t-1}B P_{t-1},\quad |B_{ij}|\le2
\]
to steps $t,\ldots,t+h-1$. The allowable $B$ form a compact set
in the $m^2$-dimensional space of operators on $U$ with its
Frobenius inner product. Its Gaussian mass is at least
$e^{-m^2/17}$ by Lemma~\ref{lem:mass} in the ambient matrix space.

At step $s$ we have already specified the action of $B$ on
$v_t,\ldots,v_{s-1}$. The remaining choices form a compact set
of operators from $S_{s-1}^\perp$ to $U$ of positive Gaussian
measure $V_s$. Decomposition along $v_s$ identifies this space
isometrically with the orthogonal sum of a copy of $U$, for the
image $q=Bv_s$, and the space of operators from $S_s^\perp$ to $U$.
Let $A_{<t}$ be the sum of the completed matrix increments from
earlier groups, zero for the first group, and put $\lambda=hD/(2n)$.
The vector $x_s-r_sv_s$ lies in $S_{s-1}$, where $B$ is known
since it vanishes on $S_{t-1}$. Thus the vector
\[
 b=\frac{P_{t-1}\big(A_{<t}x_s+u_s+
                   \lambda B(x_s-r_sv_s)\big)}{\lambda r_s}
   \in U
\]
is fixed before choosing $q$. With $w_s=0$ and $P_sP_{t-1}=P_s$,
\[
 P_s x_{s+1}
 =P_s\big(A_{<t}x_s+u_s+\lambda Bx_s\big)
 =\lambda r_s P_s(q+b).
\]
All future groups vanish on $x_s$. On $U$ the rank of $P_s$
is $n-s\ge k$.
By Lemma~\ref{lem:slice} we can choose $q$ with remaining mass
$V_{s+1}>0$ and
\[
 r_{s+1}\ge a_s r_s,\qquad
 a_s=\frac{hD}{2n}\sqrt{(n-s)/e}
                    (V_s/V_{s+1})^{1/p}.
\]
The choice uses only a Gaussian integral with the history fixed.
No integration of the controller is involved.

\noindent\textbf{Step 2. Cost of one group.}
Complete $B$ with any remaining choice at the end of the group.
The product of mass ratios to the power $1/p$ is at least
$\exp(-m^2/(17p))$, since $V_{t+h}\le1$.
Relative to the factors $D\sqrt{n-s}$ the loss is
\[
 -\log\prod_{s=t}^{t+h-1}\frac{a_s}{D\sqrt{n-s}}
 \le h\log(n/h)+h(\log2+1/2)+m^2/(17p).
\]
Here $k\ge8$, $k\le h\le k+1$, $p\ge k-3\ge5k/8$ and
$m^2/(hk)\le4+1/72$. Consequently
\begin{equation}\label{eq:cost}
 \log2+1/2 +m^2/(17ph) < 3-2\log2 .
\end{equation}

\noindent\textbf{Step 3. The last directions.}
Repeat Step~1 while $m\ge16$. For each of the remaining steps
$s<n$ use the increment $(D/n)\xi v_s^{\mathsf T}$ with
$\xi\in\{-1,1\}^n$. Averaging over independent signs shows that
some choice gives $r_{s+1}\ge(D/n)r_s\sqrt{n-s}$, since the
mean squared projected length of $\xi$ is $\tr P_s=n-s$ and the
cross term has mean zero. At $s=n$ allocate $D/n$ times
$\pm v_n^{\mathsf T}$ to one row and zero to the others. Its sign
and the last disturbance secure a peak at least $1+(D/n)r_n$.
Every later increment annihilates all previously used regressors.
The allocations sum to the available entry bound, so the completed
matrix gives exactly this history.

For the singleton steps put $a_s=(D/n)\sqrt{n-s}$ for $s<n$
and $a_n=D/n$ for the final projection. With $m$ directions
remaining, their share of the entry bound is $mD/n$. Define
\[
 L_m=-\log\left(\frac{a_n}{mD/n}
             \prod_{s=n-m+1}^{n-1}
                  \frac{a_s}{(mD/n)\sqrt{n-s}}\right)
\]
at the beginning of each remaining group or singleton tail.
We prove $L_m\le3m$. For $1\le m<16$ we have $L_m=m\log m$.
For a split into $h,k$, changing the reference allocation from
$mD/n$ to $hD/n$ and $kD/n$ gives, by Step~2 and \eqref{eq:cost},
\[
 L_m\le h\log(m/h)+k\log(m/k)+(3-2\log2)h+L_k.
\]
The first two terms sum to at most $m\log2$. By induction
$L_k\le3k$, and $2h\ge m$ gives $L_m\le3m$.
Thus $\prod_{s=1}^n a_s\ge e^{-3n}D^n\sqrt{(n-1)!}$.
Finally the product of the initial $\sqrt n$
and the $\sqrt{n-s}$ factors is $\sqrt{n!}$, proving \eqref{eq:gauss}.
\end{proof}

\section{Finite approximations at arbitrary uncertainty radii}
\label{sec:accuracy}

Theorem~\ref{thm:selector} gives an optimal action by an infinite
intersection. For a quantitative approximation we can truncate
the history or discretize the states and actions. Both arguments
use slack in the disturbance bound and preserve a single fixed
matrix.

\subsection{Reusing a finite history}
To prove \eqref{eq:modulus} we scale down the true state. The resulting
disturbance margin absorbs the mismatch when we return to a nearby
state in the finite policy.

\begin{proposition}\label{prop:stack}
For integers $m\ge1$ and $T\ge m^n$,
\[
 V_T^{-1}-2nD/m\le\gamma_n(D)^{-1}\le V_T^{-1}.
\]
\end{proposition}
\begin{proof}
Let $L=V_T$ and $\epsilon=2nD L/m$. The upper bound follows from
restriction to $T$ steps, and if $\epsilon\ge1$ the lower bound is
immediate. Otherwise partition $[-L,L]^n$ into $m^n$ equal cells
with fixed boundary conventions. Work with scaled states
$\xi_t=(1-\epsilon)x_t$. Keep a finite history for an optimal
$T$-step policy, starting with zero. Its entries occupy distinct
cells. At each step take the action $a$ of this policy at the
retained history, and use $u_t=a/(1-\epsilon)$ on the true system.

Let $v$ be the last retained state. Our rule ensures that it is
in the same cell as $\xi_t$, so
\[
 \xi_{t+1}=Av+a+(1-\epsilon)w_t+A(\xi_t-v),
 \qquad \mx{A(\xi_t-v)}\le 2nD L/m.
\]
This is a valid extension with the very same $A$. The retained
history has at most $m^n$ states, so the action is available and
$\mx{\xi_{t+1}}\le L$. If its cell is new, append $\xi_{t+1}$.
Otherwise truncate the history at the previous entry in that cell,
keeping that entry. Every retained prefix is still feasible, proving
the induction. Hence $\gamma_n(D)\le L/(1-\epsilon)$.
\end{proof}

\subsection{A lattice game and its finite truncation}
We discretize the states and actions and retain the full box
$[-D,D]^{n\times n}$ of real matrices. On any feasible finite
history, a matrix in the final posterior explains every lattice
observation on that history.

\begin{theorem}\label{thm:grid}
Let $D\ge0$, $h>0$, $r=1+(1+nD)h/2$ and $c=r+h/2$. Consider the game
with states and actions in $h\mathbb Z^n$, the same prior, and
disturbance bound $r$. Thus an observed lattice successor is
allowed precisely when it leaves a nonempty posterior with slab
half-width $r$. Its all-time value $W_h$ satisfies
\begin{equation}\label{eq:grid}
 W_h/c\le\gamma_n(D)\le W_h+h/2 .
\end{equation}
For rational $D,h$ a finite algorithm using rational operations
computes $W_h$ and an attaining lattice policy.
\end{theorem}
\begin{proof}
The continuous game with disturbance bound $c$ has value
$c\gamma_n(D)$ by scaling. On lattice histories round the actions
of its optimal controller to the nearest lattice points, keeping
the continuous controller's own actions for its internal history.
Any lattice transition with disturbance bound $r$ then gives a
valid continuous transition, since the action discrepancy is at
most $h/2$. This proves $W_h\le c\gamma_n(D)$.

Conversely apply a lattice controller to the nearest lattice states
$\widehat x_t$ of a continuous trajectory. Then
\[
 \widehat x_{t+1}=A\widehat x_t+u_t+
   w_t+(\widehat x_{t+1}-x_{t+1})+A(x_t-\widehat x_t).
\]
The last three terms together have norm at most $r$ and the actual
peak exceeds the lattice bound by at most $h/2$.

For finiteness, choose $B$ to be the first multiple of $h$ at least
$c\poly_n(D)$. The preceding comparison gives a winning policy at
cap $B$. Inside this box discard actions of norm above
$(1+nD)B+r$, since they necessarily leave the box, and a lattice
successor always exists by rounding for any feasible matrix.
For the remaining actions only finitely many lattice successors
are possible, including those outside the box, which count as
failures. Hence only finitely many different slabs can occur, and
the possible row sets are intersections of subsets of this finite
list with the prior. For any candidate cap at most $B$, start
with all information states inside it. Repeatedly remove every
state for which each allowed action has some feasible successor
outside the remaining set. The procedure stops on a finite set.
At every surviving state one action keeps all successors in
the surviving set. At each removed state the adversary can force
a violation in finitely many steps, by induction on removal time.
The posterior sets along that play are nested, so one plant
realizes the whole violation.
When $D,h$ are rational, all feasibility tests use rational linear
inequalities. Trying the multiples of $h$ up to $B$ gives the
least winning cap and an attaining policy.
\end{proof}

Since $W_h/c\le\poly_n(D)$, the interval in \eqref{eq:grid} has
length at most $h/2+(c-1)\poly_n(D)$. Thus the two finite
constructions quantify the approximation error even where a closed
formula for $\gamma_n(D)$ is unavailable.

\fi
\par\noindent\textbf{Computer-assisted proof.}
Parts of the planar upper bound use exhaustive rational and integer
computations in Appendices~\apref{sec:interval}--\apref{sec:terminal}.
The proofs and computations have not been formally verified.

\noindent\textbf{Use of AI.} OpenAI Codex (GPT-6.3 Astra) was used
extensively to assist in developing and checking mathematical arguments,
searching the literature, preparing and revising the manuscript, and
preparing and running reproducible computational materials. The
mathematical conclusions are based on the arguments presented in the
paper. The author takes responsibility for the manuscript.

\end{document}